\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Fourth-order periods and exceptional Iwasawa branches in Apéry-like towers},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vp}{v_p}

\newcommand{\hito}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\setlist{nosep,leftmargin=6mm}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Fourth-order periods and exceptional branches]{Fourth-order periods and exceptional Iwasawa branches in Apéry-like towers}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\begin{abstract}
When a zero digit is appended to the index of the triangular sporadic
sequence $(\zeta)$, the cubic correction involves only the current
term. We evaluate the first possible contribution of its
predecessor. For every prime $p\ge5$ its degree-four coefficient
is $\delta_p=(27\chi/2)L_p(4,\psi\omega_p^{-3})$, where $\psi$ is the
quadratic character of conductor three, $\chi=\psi(p)$ and
$\omega_p$ is the Teichm\"uller character. We evaluate it through a Coleman tetralogarithm
and give an integral congruence valid also at five. A uniform expansion
at both ends of a shifted product separates the contributions of the
fourth and fifth degrees and gives the two quintic residues. Among
primes from five through twenty million the quartic coefficient is a
nonunit precisely at $185641$ and $1646149$. At each of these primes
we determine exactly which seeds attain the predicted valuations
at every height and prove that the associated weight function has a
unique simple zero on the integral disc. Other conductors give examples with two distinct integral zeros.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}

Suppose a recurrence satisfies a cubic supercongruence. The first
three base-$p$ digits of agreement tell us how accurately a term predicts its
successor in the tower. How far must we go before the recurrence
remembers the \emph{other} term in its state? This question singles
out the fourth degree in the example below. It also gives a way to
distinguish an exceptional prime of the recurrence from an exceptional
choice of seed.

The starting point is the distinction between a digit congruence and its first surviving error. Gessel \cite{Ges} and Straub \cite{Straub} give the digit perspective. The representations in \cite{Gor} and the refinements studied by Liu and Mao \cite{Liu,Mao} put the scalar errors in context. To trace a coefficient through arbitrarily many levels we need compatible normalizations at two ends of the argument. At the geometric end we use the theory of $p$-adic polylogarithms \cite{Coleman,Fur,BF}. At the arithmetic end we use the interpolation of Kubota and Leopoldt \cite{KL} in the finite-sum convention compared below with \cite{Zhao}.

Consider the integer sequence $A(0)=1$, $A(1)=3$ satisfying
\[
 (n+1)^3A(n+1)=(2n+1)(9n(n+1)+3)A(n)+27n^3A(n-1).
\]
We use the label $(\zeta)$ throughout and specify the recurrence because names for the sporadic sequences vary. Its first terms are $1,3,27,309,4059$ \cite{triOEIS}. Writing the current term first and its predecessor second,
the state at $n=1$ is $(3,1)$, and at $n=2$ it is $(27,3)$.
Their determinant is $-18$, a unit at every prime under consideration.
Thus the two seeds supply genuinely different directions in which an
arithmetic correction can be observed.

Write $X_n=(A(n),A(n-1))^{\mathsf t}$. For every prime $p\ge5$ there is an analytic matrix $T$ such that $X_{pn}=T(n)X_n$. We give the full construction in Theorem~\ref{tr:main}. To fix the scale write $e_1^{\mathsf t}T(y)=R(py)$ and $R(z)=\sum R_i z^i$, as an identity at zero. The first nonconstant coefficient is allowed at $i=3$.
The cubic coefficient of the predecessor vanishes identically.
Degree four therefore gives the first possible contribution of
that coordinate. A statement about that degree must distinguish
vanishing modulo $p$ from exact vanishing in $\mathbb Q_p$. Let $\chi=(p/3)$ be the Legendre symbol, let $\xi$ solve $\xi^2-\xi+1=0$ in an unramified extension of $\mathbb Q_p$ and let $\psi$ be the nontrivial Dirichlet character of conductor three. We normalize $v_p(p)=1$ and take $\log p=0$ for Coleman integration. Write $\omega_p$ for the Teichm\"uller character.

If $R_i=(a_i,b_i)$, the contribution of degree $i$ to the first
coordinate at $y=n$ is
\[
 (pn)^i\big(a_i A(n)+b_i A(n-1)\big).
\]
This formula identifies three possible sources of an extra power of
$p$. A coefficient may vanish modulo $p$, a seed may annihilate its
contribution, or two degrees may contribute at the same valuation
and cancel. The first theorem identifies the coefficient common to
all seeds. The estimates in Sections~\ref{fi:sec} and
\ref{fi:separate} decide when it can be seen in a shifted product.

\begin{introtheorem}
The cubic and quartic coefficients are
\[
 R_3=(-4\mathfrak l_p/3,0),\quad R_4=(0,\delta_p),\qquad
 \mathfrak l_p=\lim_{h\to\infty}\frac1{2p^h}
     \sum_{\substack{1\le j<p^h\\p\nmid j}} j^{-2}.
\]
The fourth coefficient is integral and satisfies
\begin{align*}
 \delta_p&=8(1-2\xi)(\chi-p^{-4})\operatorname{Li}_4(\xi)\\
         &=\frac{27\chi}{2}L_p(4,\psi\omega_p^{-3}).
\end{align*}
In particular, writing a star for omission of multiples of $p$, for all $h\ge1$ we have
\[
 3\delta_p\equiv\chi^{h-1}
 \left(\sum_{1\le j<p^h/3}^{*}j^{-4}
    -27\sum_{1\le j<p^h}^{*}j^{-4}\right)\pmod {p^h}.
\]
\end{introtheorem}

The cubic calculation is in Theorems~\ref{ct:main} and~\ref{cta:main}. Reflection forces the first component in degree four to vanish. Theorem~\ref{pe:main} expresses the remaining component as a weight-four integral. Theorem~\ref{pe:closed} evaluates it and Theorem~\ref{br:KL} gives the final normalization. Keeping the complete sum is necessary at five at the displayed precision.

\begin{introtheorem}
Let $R_5=(\alpha,\beta)$. For $p\ge7$, with $N=\lfloor p/3\rfloor$,
$H_{a,b}(m)=\sum_{1\le i<j\le m}i^{-a}j^{-b}$ and $H=H_{1,4}(p-1)$,
\[
 \alpha\equiv-\frac{2H}{45},\qquad
 \beta\equiv\frac{114H-10H_{1,4}(N)+H_{2,3}(N)}{15}\pmod p .
\]
At five the integral pair is $(5\alpha,5\beta)\equiv(2,3)\bmod5$.
\end{introtheorem}

Theorem~\ref{fi:inverse} obtains both scaled coefficients from four Taylor observations. Theorem~\ref{be6:main} evaluates the residues by finite sums. Theorems~\ref{fi:law} and~\ref{fi:sharp} apply them to a product with two moving endpoints. In particular the condition that the predicted first order is strictly below the remainder is explicit, including when the fourth and fifth terms have equal valuation.

\begin{introtheorem}
Among primes $5\le p\le20\,000\,000$ exactly $185641$ and $1646149$ satisfy $v_p(\delta_p)>0$. For both, $v_p(\delta_p)=1$. The analytic weight function $F_4$ of Section~\ref{br:sec} has $F_4(0)=3\delta_p$ and a unique zero $z_p$ in $\mathbb Z_p$ at each of these two primes. At either one
\[
 v_p(F_4(z))=1+v_p(z-z_p)\quad (z\in\mathbb Z_p).
\]
At all other primes in this range the function is a unit at every integral weight.
\end{introtheorem}

The finite assertion uses the explicit census of Proposition~\ref{scan:main}. The proof in Theorem~\ref{br:zeros} passes from two finite tests to an infinite assertion at each fixed prime. The two primes have different seed behavior. Theorem~\ref{ht:main} determines when the first predicted residue survives, and Corollaries~\ref{ht:uniformhits} and~\ref{ht:fast} describe its conditional distribution. Section~\ref{ex:sec} extends the weight argument to other conductors, allowing several root discs. We give two examples at exponent four and four further examples at conductor three with a different exponent. Theorem~\ref{ex:joint} and Example~\ref{ex:weightnumber} determine when one arithmetic weight realizes prescribed orders at several primes.

\subsection{Previous results and method}
For earlier scalar congruences and the first digit extension see \cite{OSS,Straub}. The arithmetic background is the shifted and logarithmic congruence theory of \cite{PM}. The triangular auxiliary variables and the constructive interpolation problem are related to the Frobenius approach of Blanco G\'omez \cite{BG,BGT}. We include the projection argument to specify the precise transfer whose coefficients we compute. The conventions for $p$-adic iterated integration and for interpolation are those of \cite{Fur,BF,Zhao}, with the choices stated in the proofs. We do not claim novelty for the construction of $p$-adic $L$-functions, simple-root lifting, or a list of primes viewed in isolation. The coefficient identity ties these arithmetic tests to a particular recurrence, including its normalization and the role of both endpoints.
\section*{Proof strategy and dependencies}
The triangular sum occupies a special place in the series because the first off-diagonal term is accessible in two different ways. In a finite calculation the terms on the boundary of the digit square can contribute at exactly the degree one is trying to measure. The cancellation in Sections~\ref{ct:sec} and \ref{cta:sec} is what makes a congruence for the whole response possible. The period calculation instead keeps the degree fixed and allows the precision to increase.
 
The two routes meet when the measure is evaluated at weight four. The order of a zero in the weight variable then requires a derivative calculation, even for a prime at which the first congruence vanishes. \cite{IV} turns the measured height differences into an inverse problem. \cite{VIII} works in characteristic zero and resolves the fifth-order comparison in the normalization used here.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Triangular recurrence}\\[-1pt]Initial pair};
\node[box] (n2) at (1,0) {\textbf{Projection}\\[-1pt]Section~\ref{tr:sec}};
\node[box] (n3) at (2,0) {\textbf{Fourth-order integral}\\[-1pt]Section~\ref{pe:sec}};
\node[box] (n4) at (0,1) {\textbf{Edge cancellation}\\[-1pt]Sections~\ref{ct:sec}, \ref{cta:sec}};
\node[R] (n5) at (1,1) {\textbf{Two endpoints}\\[-1pt]Sections~\ref{fi:sec}, \ref{fi:separate}, \ref{be6:sec}};
\node[R] (n6) at (2,1) {\textbf{Character value}\\[-1pt]Theorem~\ref{br:KL}};
\node[S] (n7) at (0,2) {\textbf{Prime census}\\[-1pt]Section~\ref{scan:sec}};
\node[S] (n8) at (1,2) {\textbf{Local slope}\\[-1pt]Section~\ref{br:sec}};
\node[R] (n9) at (2,2) {\textbf{Simple zeros}\\[-1pt]Theorem~\ref{br:zeros}};
\draw[arrow] (n1) -- (n2);
\draw[arrow] (n2) -- (n3);
\draw[arrow] (n2) -- (n4);
\draw[arrow] (n4) -- (n5);
\draw[arrow] (n2) -- (n5);
\draw[arrow] (n3) -- (n6);
\draw[arrow] (n4) -- (n7);
\draw[arrow] (n7) -- (n8);
\draw[arrow] (n8) -- (n9);
\draw[arrow] (n6) -- (n9);
\node[box] (n10) at (0,3) {\textbf{Seeds and heights}\\[-1pt]Thms.~\ref{ht:main}, \ref{ht:mix}};
\node[box] (n11) at (1,3) {\textbf{The prime five}\\[-1pt]Cor.~\ref{lf6:coleman}};
\node[S] (n12) at (2,3) {\textbf{Other conductors}\\[-1pt]Section~\ref{ex:sec}};
\draw[arrow] (n7) -- (n10);
\end{tikzpicture}
\caption{Two routes to weight four. The census selects primes for the seed tests. The comparisons at five and the extension to other conductors have separate proofs. The valuation law uses a separate slope calculation.}\label{route:II}\end{figure}

\section{An exact two-dimensional transfer for the triangular sum}\label{tr:sec}

Fix a prime $p\ge5$ and write $v=\vp$, $v(p)=1$. In this section
\[
 c=-27,\quad Q(y)=(2y+1)(9y(y+1)+3),\quad
 L(y)=\begin{pmatrix}Q(y)/(y+1)^3&-cy^3/(y+1)^3\\1&0\end{pmatrix}.
\]
Let $U_{-1}=0$, $U_0=1$ and put
\[
 X_n(z)=\binom{U_n(z)}{U_{n-1}(z)},\qquad
 X_{n+1}(z)=L(n+z)X_n(z),\qquad A(n)=U_n(0).
\]
This is the row $(\zeta)$, with $A(0),\ldots,A(4)=1,3,27,309,4059$.
Define $L_p(y)=L(py+p-1)\cdots L(py)$,
$\chi=\left(\frac p3\right)$ (Legendre symbol),
$a_c(y)=\exp(y\log(c^{p-1}))$, and
$J_c=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$.
The notation $\Zp\langle y\rangle$ means the series with integral coefficients tending to zero.

\begin{theorem}[Exact projection]\label{tr:main}
There is a unique restricted analytic matrix $T$ over $\Q_p$ with
$X_{pn}(0)=T(n)X_n(0)$ for every positive integer $n$. In fact,
\begin{equation}\label{tr:form}
 T(y)=
 \begin{pmatrix}
 1+(py)^3 A_*(y)&(py)^3 B_*(y)\\
 -\chi a_c(y)(py)^3 B_*(-y)/c&
 \chi a_c(y)(1-(py)^3 A_*(-y))
 \end{pmatrix}
\end{equation}
where $A_*,B_*\in\Zp\langle y\rangle$.
It satisfies
\begin{align}
 T(y+1)L(y)&=L_p(y)T(y), \label{tr:shift}\\
 \det T(y)&=\chi a_c(y),&
 T(y)&=\chi a_c(y)J_cT(-y)J_c^{-1}.\label{tr:det}
\end{align}
The coefficient bound for both matrices is
\begin{equation}\label{tri:rad}
 v([y^n]T),\ v([y^n]T^{-1})\ \ge B_p(n)
 =\min_{j\ge n}\big(j-v_p(j!)\big)\ge (p-2)n/(p-1).
\end{equation}
\end{theorem}

The proof has three parts. First we reduce polynomial moments of a triangular sum by two exact differences, with a loss controlled in terms of the degree. Next we prove that the digit operators have only two surviving coordinates, using translations of the lower and upper indices. Finally two local functionals give the stronger estimate \eqref{tri:rad} without the loss in the polynomial reduction. For the identification of the shifted column in \cite{PM} we supply a direct certificate below.

\subsection{The triangular sum and its boundary}

Fix $n\ge1$. Write $X=n+z$ in $\Q_p[z]/(z^2)$. Here $X$ without a subscript denotes the entire translated upper argument. Define
\begin{align*}
 V(X;a,l)&=\binom Xa^2\binom Xl\binom{X-a}l
                         \binom{X+l-a}{l-a},\\
 J&=\frac{X}{X+l-a},\qquad K=1-J,\qquad
 [G]_n=\sum_{0\le a\le l\le n}V(X;a,l)G(X;a,l),\\
 \mathcal Z_n(X)&=[1]_n.
\end{align*}
All binomial coefficients with variable upper entry are polynomials. Rational multipliers are taken in their germs at $n$. Put $\mathcal Z_0(z)=1$, and retain all terms with $a+l>n$ until the first derivative has been taken. Such terms can contribute to that derivative.
The calculation requires a reduction valid in every degree, including degrees exceeding $p$. Define
\[
 \begin{aligned}
 \mathcal D_a R&=(X-a)(X-a-l)K R(a+1,l)-a^2R(a,l),\\
 \mathcal D_l R&=(X-l)(X-a-l) R(a,l+1)-l^2 K R(a,l).
 \end{aligned}
\]
Other arguments of $R$ stay fixed. For polynomial inputs,
$[\mathcal D_a R]_n=[\mathcal D_l R]_n=0$. Indeed the ratios for increasing $a$ and $l$ are
\[
 \frac{(X-a)(X-a-l)K}{(a+1)^2},\qquad
 \frac{(X-l)(X-a-l)(X+l-a+1)}{(l+1)^2(l-a+1)} .
\]
These give telescoping sums with zero flux on $a=0$ and $a=l$ in the first direction and at $l=a$ in the second. The remaining flux at $l=n$ contains $(X-n)(X-a-n)V(X;a,n)$, which vanishes to order at least two. At $a=0$ this follows from the displayed factors, and at $a>0$ the binomial $\binom{X-a}n$ vanishes.

The first identity needed below is
\begin{align}
 2[a^2]_n=X^3\big([1]_n-4[a/X]_n-3\mathcal Z_{n-1}(X-1)\big).
 \label{tr:change}
\end{align}
Indeed the following equality follows upon clearing the denominator $X+l-a$ and expanding both sides.
\begin{align*}
 &-X^3+4a X^2+2a^2+3(X-a)(X-l)(X-a-l)J\\
 &\hspace{15mm}=\mathcal D_a(-5X+2a-2)+\mathcal D_l(2X-2a).
\end{align*}
The ratio $V(X-1;a,l)/V(X;a,l)$ is
$(X-a)(X-l)(X-a-l)J/X^3$. In taking the bracket of this ratio the extra terms $l=n$ vanish to second order. For $a<n$ the two binomials with lower entry $n$ vanish at $X=n$ and for $a=n$ the squared binomial does. This proves \eqref{tr:change}.

\begin{lemma}[Translation of the binomial sum]\label{tr:binom}
For every $n\ge1$ one has $\mathcal Z_n(n+z)=U_n(z)\bmod z^2$.
\end{lemma}
\begin{proof}
For $n=1$ direct substitution gives $3+6z$, equal to $Q(z)/(1+z)^3$ through degree one. Write $y=X$ and
\[
 \Phi=\frac{(y-a)(y-l)(y-a-l)}{y^3}J.
\]
This is the quotient $V(y-1;a,l)/V(y;a,l)$ above. For $n\ge2$ the same vanishing of the upper boundary gives
\[
 [P(y-1,a,l)\Phi]_n=[P(y-1,a,l)]_{n-1}
\]
for polynomial $P$, with the bracket on the right evaluated at the translated upper argument $y-1$. Apply \eqref{tr:change} there. It suffices for the recurrence to prove
\[
 [y^3-C(y,a)\Phi]_n=0,\qquad
 C(y,a)=Q(y-1)+9(y-1)^3-36a(y-1)^2-18a^2.
\]
The following certificate does so. Take
\begin{align*}
 f={}&-12a^2(y-l)-6ay(-4ly+7l+y^2-5y)\\
 &-6ly^2(4y-5)+y^3(5y-18),\\
 g={}&6a^2(-2l+5y-2)+6a(-4ly^2+7ly-2l+7y^3-12y^2+4y)\\
 &+6ly(4y^2-5y+2)-2y^2(13y^2-15y+6).
\end{align*}
Multiplication by $y+l-a$ and expansion gives
\[
 \mathcal D_a f+\mathcal D_l g=y^3(y^3-C(y,a)\Phi).
\]
Both brackets on the left vanish. By the translated identity,
\[
 [C(y,a)\Phi]_n=Q(y-1)\mathcal Z_{n-1}(y-1)
                  +27(y-1)^3\mathcal Z_{n-2}(y-2).
\]
The initial values and the recurrence prove the lemma.
\end{proof}

\subsection{Six coordinates and the cost of polynomial reduction}

Use the following column of six functions, with the last coordinate distinguished,
\begin{equation}\label{z3:vec}
 W_n(X)=\left(
 [1]_n,\ [J]_n,\ [a/X]_n,\ [l/X]_n,\ \mathcal Z_{n-1}(X-1),\
 [(l+(a-X)J)/X]_n
 \right)^{\mathsf t}.
\end{equation}
\begin{lemma}\label{z3:red}
Let $G=G_0+JG_1$ where $G_0,G_1\in\Zp[X,a,l]$ have total degree at most $d$, counting $J$ as degree zero. The bracket $[G]_n$ is a polynomial row in $X$ applied to $W_n(X)$ by a rule independent of $n$. The row has degree at most $2d+1$ and incurs a loss of at most $v_p((\max(0,d-1))!)$ digits, meaning that multiplication by this factorial makes the row integral.
\end{lemma}

\begin{proof}
Since $J(l-a)=X(1-J)$, the $J$ part can be reduced to a polynomial in $X,a$ without increasing the total degree or introducing denominators. Order the terms first by their degree in $a,l$, leaving $X$ in the coefficient ring. In this grading the highest part of $J l$ is $Ja$.

For a homogeneous monomial $R$ in $a,l$ of degree $t-2$, $t\ge2$, the leading parts of $\mathcal D_a R,\mathcal D_l R$ in degree $t$ are
\[
 al R-2a^2 J R(a,a),\qquad al R+a^2 J R(a,a).
\]
The difference eliminates $a^t J$ with a pivot $3$. Then the second expression eliminates every mixed monomial of degree $t$. All lower terms have total degree at most $t$, counting powers of $X$ as well.

To treat pure powers of degree $t$ use $(\mathcal D_a-\mathcal D_l)R$ with
\[
 R=(a-l)a^{t-2}\quad\text{or}\quad R=(l-a)l^{t-2}.
\]
The terms of degree $t+1$ vanish by the preceding formulas. After elimination of the mixed and $J$ terms of degree $t$, the coefficients of $a^t,l^t$ are respectively $(t-1,0)$ for the first choice and $(0,1-t)$ for the second when $t\ge3$. To verify the coefficients, note that the pure terms can be read on the axes. On $l=0$ substitute $K=a/(a-X)$. The expression is
\[
 a(a-X)R(a+1,0)-a^2 R(a,0)-X(X-a)R(a,1).
\]
The degree-$t$ contributions with a factor $X$ cancel. The ordinary shift in the first term contributes $(t-1)$ times the leading coefficient of $R(a,0)$. The discarded $J$ terms evaluated on this axis have degree at most $t-1$ at infinity. On $a=0$ substitute $K=l/(X+l)$. The expression is
\[
 X(X-l)K R(1,l)-(X-l)^2 R(0,l+1)+l^2 K R(0,l).
\]
Again the terms involving $X$ cancel in degree $t$, and the shift contributes the negative of $(t-1)$ times the leading coefficient of $R(0,l)$. For $t=2$ the choice $R=a-l$ gives the pair $(1,1)$, so we keep $a^2$ and eliminate $l^2$.

In the pure-power operation the total degree can increase by at most one, since the chosen $R$ has degree $t-1$. The terms left over after eliminating its other terms of degree $t$ all have smaller degree in $a,l$. Thus along any path the total degree increases at most $d$ times and one divides at most once by each integer $t-1$ with $2\le t\le d$. Divisions by three are harmless. This gives the bound $2d$ and the claimed factorial before the final change of basis.

The six remaining monomials are $1,J,a,l,aJ,a^2$. The first five have immediate expressions in \eqref{z3:vec}, using $aJ=X((l+(a-X)J)/X)+XJ-l$. For the last one use
\eqref{tr:change}. The replacement of $a^2$ by a row of degree three costs at most one further degree.
\end{proof}

The sixth entry is
\begin{equation}\label{z3:hidden}
 W_{n,6}(X)=(-1)^{n-1}(X-n)/n.
\end{equation}
The hidden coordinate is also a consequence of the telescoping relations, but needs a boundary calculation before summing over $a$. In fact
\[
 \mathcal D_l 1=-(X-a)(l+(a-X)J).
\]
For each fixed $a<n$ the $l$-sum of the left side vanishes through first order as before, and $X-a$ is invertible in the rational jet ring. At $a=n$ only $l=n$ is allowed. There $J=1$, and
\[
 V(X;n,n)=\binom Xn^3\binom{X-n}n
             \equiv (-1)^{n-1}(X-n)/n\pmod{(X-n)^2}.
\]
The extra multiplier $(2n-X)/X$ equals one at $X=n$. This proves \eqref{z3:hidden}, and explains the need for one more coordinate in the logarithmic test.

Let $S_p=\{1,2,3,4,5\}$ except at $p=43$, where five is replaced by six. For a fixed positive integer $m$ put $b=\lfloor\log_p m\rfloor$ and $Z=m+p^bT$. Use $T^2=0$ in the following observation argument, where $T$ is a scalar variable independent of the transfer matrix.
\begin{lemma}\label{z3:frame}
The entries of $W_{p^h m}(p^h Z)$ lie in $\Zp[T]/(T^2)$ for all $h\ge0$. For every $h$ the matrix with rows indexed by $m\in S_p$ consisting of the first five scalar entries of $W_{p^h m}(p^h m)$ has determinant a unit. Appending the sixth scalar entry to these rows and adjoining the row
\[
 [T]\,W_{p^h}(p^h(1+T))^{\mathsf t}
\]
gives an invertible six by six matrix over $\Zp$. In particular the column \eqref{z3:vec}, as $n$ varies through all sufficiently large positive integers, has no nonzero annihilating row of restricted series in $X$ over $\Q_p$.
\end{lemma}
\begin{proof}
In $VJ$ replace the rising binomial by $\binom{X+l-a-1}{l-a}$. For $a/X$ or $l/X$ absorb the quotient in one binomial by $(j/X)\binom Xj=\binom{X-1}{j-1}$ at $j>0$, with zero at $j=0$. The sixth coordinate can also be treated by \eqref{z3:hidden}. For all remaining binomials the lower index is at most $p^h m$ and the upper entry is an integer plus $p^{h+b}T$. Vandermonde and
$\binom{p^{h+b}T}{j}=(-1)^{j-1}p^{h+b}T/j\bmod T^2$
for $j\ge1$ give integrality since $j<p^{h+b+1}$. This includes the shifted fifth coordinate.

At scalar indices $pn$ the first four entries reduce modulo $p$ to their values at $n$. In the first two entries one needs $p\mid a,l$ by Lucas applied to $\binom{pn}a\binom{pn}l$. In the third entry the same two factors remain after absorption. In the fourth the squared factor forces $p\mid a$, then $\binom{pn-a}l$ forces $p\mid l$ on the nonzero support. Terms with $a>pn$ are absent. After division of both indices by $p$, Lucas gives the original summand, including the minus-one shifts in the absorbed factors.

The upper recurrence modulo $p$ implies
$A(pu+j)\equiv A(pu)A(j)$ for $0\le j<p$ by induction, as the backward term at $j=1$ vanishes. Also $A(pu)\equiv A(u)$ by the first entry. Hence the fifth coordinate at $pn$ equals $A(p-1)A(n-1)$ modulo $p$. To evaluate this multiplier use the rising binomial in $V(p-1;a,l)$. It vanishes modulo $p$ whenever $l>a$ by Lucas. On the diagonal $a=l$ the summand reduces to $\binom{2a}{a}$ by $\binom{p-1-a}{a}\equiv(-1)^a\binom{2a}{a}$. The terms above $(p-1)/2$ vanish. Hence
\[
 A(p-1)\equiv\sum_{a=0}^{(p-1)/2}(-4)^a\binom{(p-1)/2}{a}
 \equiv(-3)^{(p-1)/2}\equiv\chi\bmod p
\]
by Euler's criterion and quadratic reciprocity.

At $h=0$ the first six choices of $m$ give the following scalar rows by direct substitution.
\[
 \begin{array}{r|rrrrr}
 m & [1]&[J]&[a/X]&[l/X]&A(m-1)\\\hline
 1&3&2&0&2&1\\
 2&27&20&4&16&3\\
 3&309&227&54&182&27\\
 4&4059&2980&756&2376&309\\
 5&57753&42377&11100&33702&4059\\
 6&866349&635447&169690&504556&57753
 \end{array}
\]
Using rows $1,2,3,4,5$ gives determinant $3096=72\cdot43$. Replacing the last by row six gives $97200$, a unit at $43$. At height $h$ the determinant changes modulo $p$ only by the factor $A(p-1)^h$. This proves the five-row assertion. The last column of the enlarged matrix is zero in the first five rows and equals one in the last by \eqref{z3:hidden}. This gives the claimed inverse over $\Zp$.

For independence, if a nonzero restricted row annihilates all sufficiently large positive-index jets, divide it by the common power of $X$ at zero. This does not affect the identities, since $X$ is invertible in each of those rational jet rings. Write the new row as $b_0+Xb(X)$ with $b_0\ne0$. Its evaluations differ from $b_0$ by $O(p^h)$ in both coefficients of the scaled jets, with a fixed loss depending only on the norm of $b$. Pairing with the five scalar rows and the derivative row and using the bounded inverse forces $b_0$ to vanish. This contradiction proves independence.
\end{proof}

Consequently the polynomial rule of Lemma~\ref{z3:red} annihilates all multiples by ordinary polynomials of $(l-a)J-X(1-J)$ and all displayed differences, even before passage to numerical brackets. The same is true before the final basis change, which is invertible over $\Q_p(X)$. In particular its specialization on the six retained monomials at $X=0$ is legitimate, with $J$ still a formal symbol.

\subsection{The single digit step before reduction}

We give explicit details because a polynomial reduction of an infinite series can otherwise lose an unbounded number of digits. For an indeterminate $B$ define
\[
 H_i=\sum_{u=1}^{p-1}u^{-i},\qquad
 g(B)=\sum_{i\ge1}\frac{(-1)^{i-1}p^iH_i}{i}
               \sum_{j=0}^{B-1} j^i ,
\]
where the innermost sum is the power sum polynomial. For nonnegative integral $B$, $\exp g(B)$ is the product of the factors $1+pj/u$ over those $j,u$. Let
\begin{align*}
 \mathcal L={}&2g(X)+g(X+l-a)-2g(a)-2g(l)\\
 &-g(X-a)-g(X-l)-g(X-a-l)-g(l-a),\\
 M={}&2Xa(X-a)+Xl(X-l)+(X-a)l(X-a-l)+X(l-a)(X+l-a).
\end{align*}

Here $M$ is a cubic polynomial, distinguished from the matrix products $M_n$ by its lack of subscript. For use below write
\[
 L_0(d)=d-v_p(d!),\qquad
 \lambda=\mathfrak l_p=\lim_{h\to\infty}
 \frac1{2p^h}\sum_{\substack{1\le u<p^h\\ p\nmid u}}u^{-2}.
\]

\begin{lemma}[Precision in a factorial block]\label{z3:precision}
The power series $g$ is restricted and odd. The limit defining $\lambda$ exists in $\Zp$. The logarithm $\mathcal L$ starts with $-p^3\lambda M$ in degree three. In total degree $d$, each coefficient of $\mathcal L$ and each coefficient of $\exp\mathcal L$ has valuation at least $L_0(d)$.
\end{lemma}
\begin{proof}
The expansion of $j^i$ in falling factorials has integral coefficients. Summing a falling factorial of degree $k$ gives the falling factorial of degree $k+1$ divided by $k+1$. Hence the $i$-th summand in the definition of $g$ has valuation at least $i-v_p(i)-\lfloor\log_p(i+1)\rfloor$, tending to infinity. The increment
\[
 g(B+1)-g(B)=\log\prod_{u=1}^{p-1}(1+pB/u)
\]
is invariant under $B\mapsto-1-B$ by the substitution $u\mapsto p-u$. Thus $-g(-B)$ has the same increment and the same value at zero. Equality follows on the nonnegative integers and then on the disc.

For an integer $h\ge1$ cancellation of the blocks gives
\[
 g(B+h)-g(B)-g(h)=
 \sum_{\substack{1\le u\le ph\\p\nmid u}}\log(1+pB/u).
\]
Taking the quadratic coefficient yields $\sum_{p\nmid u,\ 1\le u\le ph}u^{-2}=-g''(h)/p^2$, since $g''(0)=0$. Divide by $2ph$ and let $h$ tend to zero through powers of $p$. This proves existence with $[B^3]g=-p^3\lambda/3$. The linear terms cancel in $\mathcal L$, and inserting the cubes gives $3M$ as the signed sum of cubes.

For the valuation bound let $\beta_j$ be the Bernoulli numbers with $\beta_1=-1/2$. For odd $d\ge3$, Faulhaber's formula gives
\[
 [B^d]g=\frac1d\sum_{i\ge d-1}\frac{(-1)^{i-1}p^i H_i}i
                      \binom{i}{d-1}\beta_{i+1-d}.
\]
Use $\binom{i}{d-1}/i=\binom{i-1}{d-2}/(d-1)$ and $v_p(\beta_j)\ge-1$ by von Staudt--Clausen. For $i\ge d$ the resulting bound is $d-v_p(d(d-1))\ge L_0(d)$, since $\beta_1$ is integral. For $i=d-1$ the same conclusion with $L_0(d)$ follows if $v_p(H_{d-1})+v_p((d-2)!)\ge1$. This holds for $d<p$ by summation in $\mathbb F_p^\times$ and for $d\ge p+2$ by the factorial. This also proves the asserted integrality of $\lambda$ by taking $d=3$. In the exceptional degree $d=p$ the estimate for $g$ can lose one digit. However, the signed sum of $p$-th powers of the linear forms in $\mathcal L$ vanishes modulo $p$ by the linear cancellation. This restores the required digit.

Write $\mathcal L_d$ for the homogeneous component. In the expansion of the exponential in degree $N$, a typical product $\prod_d\mathcal L_d^{j_d}/j_d!$ with $\sum d j_d=N$ has the required bound because
\[
 \frac{N!}{\prod_d(d!)^{j_d}j_d!}
\]
is the number of partitions of $N$ distinct objects into $j_d$ unordered blocks of size $d$ for every $d$. In particular the exponential is restricted, as $L_0(N)\ge(p-2)N/(p-1)$.
\end{proof}

For $0\le i,j<p$ define
\begin{align*}
 R_{ij}={}&
 \frac{\prod_{s=0}^{i-1}(p(X-a)-s)
 \prod_{s=0}^{j-1}(p(X-l)-s)
 \prod_{s=0}^{i+j-1}(p(X-a-l)-s)}
 {\prod_{s=1}^{i}(pa+s)^2\prod_{s=1}^{j}(pl+s)^2}
 \mathcal B_{j-i},\\
 \mathcal B_d={}&
 \begin{cases}
 \displaystyle\prod_{s=1}^{d}\frac{p(X+l-a)+s}{p(l-a)+s},&d\ge0,\\[6pt]
 \displaystyle K\prod_{s=1}^{-d-1}
   \frac{p(l-a)-s}{p(X+l-a)-s},&d<0 .
 \end{cases}
\end{align*}
The aligned quotient is $\exp\mathcal L$. The remaining shifts are precisely the displayed finite products. Indeed, first use factorials at integral $X$ sufficiently large, writing each factorial with argument $pB$ as $p^B B!((p-1)!)^B\exp g(B)$. The powers outside $B!$ and the exponential cancel in the ratio. Moving from $pa,pl$ to $pa+i,pl+j$ then gives $R_{ij}$ by ordinary factorial quotients. For fixed $a,l$ these identities extend to the unit disc by cancellation and continuity, or by polynomial identity for the rational factors followed by uniqueness of restricted series. Only variables near $X=n\ge1$ enter when a rational pole is possible. Thus
\begin{equation}\label{z3:step}
 \mathcal Z_{pn}(pX)-\mathcal Z_n(X)
    =[\exp(\mathcal L)\textstyle\sum_{i,j}R_{ij}-1]_n .
\end{equation}
To check the domain, if $a=l$ and $i>j$ the factor $K$ kills the term. When $l=n$ and $j>0$, the numerator contains $p(X-l)$ and $p(X-a-l)$. At $a=0$ this supplies two zeros, while at $a>0$ the second zero comes from $V$. The terms $a=n,i>0,j=0$ have already been excluded by $K$. These are the only added boundary terms.

In the negative case of $\mathcal B_d$ the displayed factor $K=(l-a)/(X+l-a)$ records the passage through a multiple of $p$. The formula also sets the excluded terms with $a=l$, $d<0$ equal to zero before summing. In particular, with $J$ still a formal symbol of degree zero, the homogeneous coefficients of $R_{ij}$ have valuation at least their degree. The same bound $L_0(d)$ as in Lemma~\ref{z3:precision} therefore holds for
\[
 \mathcal P=\exp(\mathcal L)\sum_{0\le i,j<p}R_{ij}
\]
by integrality of the binomial coefficients.

\subsection{Removal of the apparent pole}

The first entry of $X_{pn}(pz)$ is $[\mathcal P]_n$. For the second, \eqref{tr:change} at $pn$ gives the multiplier
\begin{equation}\label{tr:digit5}
 \mathcal P^-=\frac{\exp\mathcal L}{3}
 \sum_{0\le i,j<p}R_{ij}
 \left(1-\frac{4(pa+i)}{pX}-\frac{2(pa+i)^2}{(pX)^3}\right).
\end{equation}
The extension of the domain in \eqref{z3:step} is harmless for this multiplier since $X$ is invertible in the rational jet ring for $n\ge1$.

Apply Lemma~\ref{z3:red} degree by degree to $\mathcal P$. The valuation after reduction in degree $d$ is at least
\[
 L_0(d)-v_p((\max(0,d-1))!)\ge d-\frac{2d}{p-1}\ge d/2,
\]
so the sum is a restricted row. The same conclusion holds for $(pX)^3\mathcal P^-$ over $\Q_p$. Indeed the extra polynomial after clearing denominators has degree at most three and integral coefficients, and replacing $d$ by $d+3$ in the factorial loss still leaves a bound tending linearly to infinity. The reductions compute the brackets in the first-jet rings because evaluation of a restricted series and of its first derivative is continuous there.

Let $b(X)$ denote the reduced row for $X^3\mathcal P^-$. Suppose it is nonzero of vanishing order $k<3$ at zero. The restricted row $b(X)/X^k$ has a nonzero constant term. Paired with $W_{p^h m}(p^h Z)$ as in Lemma~\ref{z3:frame}, it gives
\[
 (p^h Z)^{3-k}\mathcal Z_{p^{h+1}m-1}(p^{h+1}Z-1),
\]
whose scalar and linear coefficients tend to zero by that lemma. Using the same matrix of six rows as in its proof forces the constant term to vanish, a contradiction. Hence the second row also has no pole at zero.

In the next two subsections put $y=X=n+z$, $Z_n=\mathcal Z_n(y)$ and $Z_{n-1}=\mathcal Z_{n-1}(y-1)$. Set $R_n=[a/y]_n$, $S_n=[l/y]_n$ and $H_n=W_{n,6}(y)$. For later use the two scalar columns at $n=p^h,2p^h$ satisfy
\begin{equation}\label{tr:seed}
 (X_{p^h}(0),X_{2p^h}(0))\equiv
 \begin{pmatrix}3&27\\ \chi^h&3\chi^h\end{pmatrix}\pmod p
\end{equation}
by the proof of Lemma~\ref{z3:frame}. The determinant $-18\chi^h$ is a unit. As in the independence proof for $W_n$, no nonzero restricted row annihilates all positive-index scalar columns $X_n(0)$. This proves the uniqueness assertion of Theorem~\ref{tr:main}.

\subsection{An evaluation and two short certificates}

An evaluation on the numerator of $J$ removes one coordinate exactly. For $P+JQ'$ with polynomial arguments define
\[
 \mathcal E(P+JQ')=Q'(y,y,0)
\]
in the order $(y,a,l)$. This is compatible with $(l-a)J=y(1-J)$. It vanishes on both differences above, by the factor $y-a$ in the first and $l^2$ in the second. It vanishes on the representatives of $Z_n,R_n,S_n,Z_{n-1},H_n$, by \eqref{tr:change} and $a-y=0$ at the test point. Its value on $J$ is one. Thus it reads out exactly the second coefficient of the reduced row, after clearing powers of $y$.

For the digit multipliers of the two rows under consideration the only occurrence of $J$ is in $K$ when $i>j$. Each such term has a factor $p(y-a)$ because $i>0$. The remaining factors are polynomials or ordinary series obtained by expanding unit denominators. The aligned logarithm contains no $J$. This proves, term by term before reduction, that the second coordinate vanishes identically in both rows. This step would fail for the multiplier of the upper $[J]$ coordinate.

To see how the other coordinates move, set
\[
 \Phi=\frac{(y-a)(y-l)(y-a-l)}{y^3}J.
\]
This is the weight quotient for $y-1$ over $y$. In sums with polynomial multipliers it sends the bracket at $n$ to the translated bracket at $n-1$ in the first-jet ring when $n\ge2$. The extra line $l=n$ disappears through degree one, as both binomials with lower entry $n$ vanish for $a<n$ and the squared binomial vanishes for $a=n$.

The two identities we need are
\begin{align}
 [a(1-\Phi)]_n&=(2/3-3y/2)Z_{n-1}+(5y/18)Z_n,\label{tr:ra}\\
 [l(1+\Phi)]_n&=(y-2/3)Z_{n-1}+(5y/9)Z_n.\label{tr:rl}
\end{align}
Here is a direct verification. Subtract the indicated right side from each left side inside brackets using $Z_{n-1}=[\Phi]_n$, and multiply by $y^3$. The resulting rational expression is $\mathcal D_a f+\mathcal D_l g$ for the following two pairs, in order.
\begin{align*}
 f_1&=-(12al-12ay-12ly+25y^2)/18,&
 g_1&=(6al-15ay-6ly+11y^2)/9,\\
 f_2&=(6al-6ay-15ly+11y^2)/9,&
 g_2&=-2(3al-3ay-3ly+7y^2)/9.
\end{align*}
These are polynomial identities after multiplication by $y+l-a$.

\subsection{Eliminating the remaining coordinates}

Permute the remaining five entries into a column $Y_n=(X_n^{\mathsf t},R_n,S_n,H_n)^{\mathsf t}$.
Equations \eqref{tr:ra} and \eqref{tr:rl} with $n$ replaced by $n+1$ give
\[
 Y_{n+1}=M(y)Y_n,\qquad
 M(y)=\begin{pmatrix} L(y)&0\\ C(y)&\frac{y}{y+1}\operatorname{diag}(1,-1,-1)\end{pmatrix}.
\]
Indeed the new $R$ is
$\frac y{y+1}R_n+(\frac2{3(y+1)}-\frac32)Z_n+\frac5{18}Z_{n+1}$
and the new $S$ is
$-\frac y{y+1}S_n+(1-\frac2{3(y+1)})Z_n+\frac59 Z_{n+1}$.
The last rule is $H_{n+1}=-yH_n/(y+1)$ by \eqref{z3:hidden}.
Write $X_{pn}(pz)=B(y)Y_n$ in first jets. Advancing the input by one and the output by $p$ gives
\[
 B(y+1)M(y)=L_p(y)B(y).
\]
It is an identity of meromorphic matrices by independence after clearing denominators. Let $Y(y)$ now denote any one of the last three columns of $B$. With $\epsilon=1,-1,-1$ respectively,
\[
 V(y)=Y(y)/y,\qquad V(y+1)=\epsilon L_p(y)V(y).
\]
The only possible pole of $V$ is a simple one at zero. The second column of $L_p(y)$ vanishes there to order at least three and its first column at zero is $X_p(0)\ne0$. Hence the first entry of $V$ is regular at zero. Writing $d$ for its value gives $V(n)=d\epsilon^n X_{pn}(0)$ for every positive integer $n$, first at one and then by induction. The right side is bounded along $n=p^t$, so the possible pole in the second entry is removable as well. If $d\ne0$, the directions of $V(p^{2t})$ and $V(2p^{2t})$ would have distinct reductions, by \eqref{tr:seed} at height $2t+1$. Both limits would have norm $|d|_p$ and equal $V(0)$. This is impossible. Hence $d=0$, and vanishing on the positive integers forces $V=0$.

Thus the first two columns give a restricted matrix $T$ satisfying \eqref{tr:shift} and the required column identities. We first establish the orders at zero over $\Q_p$, postponing the coefficient norms.

\subsection{The initial matrix and reflection}

The fifth coordinate in the original order can arise only from $a^2$ in \eqref{tr:change}. This gives $T_{12}=O(y^3)$. To see the order of $T_{11}-1$, apply to the first multiplier before reduction the functional with values in $\Q_p[y]/(y^3)$ defined by
\[
 \Psi(P+JQ')=
 \left.(1+\tfrac y3(\partial_a+\partial_l))(P+Q')\right|_{a=l=0}.
\]
It kills every polynomial multiple of $(l-a)J-y(1-J)$, and every $\mathcal D_a R$ because $\Psi$ kills $K$ times a polynomial and terms divisible by $a^2$. For $\mathcal D_l R$ the only contributions through degree two in $y$ are $y^2 R(y,0,1)$ and $-y^2 R(y,0,1)$ from $(y-l)(y-a-l)R(y,a,l+1)$. Thus $\Psi$ factors through the reduction. Its values on $1,J,a,l,aJ,a^2$ are those obtained by pairing their rows in the final basis with
\[
 (1,1,1/3,1/3,0,-1/3)^{\mathsf t}
\]
modulo $y^3$, by \eqref{tr:change}. The output on the reduced multiplier is therefore $T_{11}\bmod y^3$.

Homogeneous terms of degree at least three have zero image. The aligned term $R_{00}$ equals one. For positive $i,j$ the three products in the numerator of $R_{ij}$ each supply a linear factor. The only possible further contributions are
\[
 \frac{p^2}{j^2}(y-l)(y-a-l)\quad(i=0,\ j>0),\qquad
 \frac{p^2}{i^2}(y-a)(y-a-l)K\quad(i>0,\ j=0).
\]
Both have zero image. This proves $T_{11}=1+O(y^3)$.

The bottom row of $L_p$ is regular at $-1$, as it omits the last factor $L(py+p-1)$. Multiplying \eqref{tr:shift} by $(y+1)^3$ and substituting $y=-1$ now gives $T_{21}(0)=0$, using the nonzero upper right entry $c$ of the cleared $L$ there. Write $T(0)=\operatorname{diag}(1,\rho)$. Along $n=p^h$, the lower component of the scalar column identity and \eqref{tr:seed} give $\rho\equiv\chi\bmod p$, since that component of the input is a unit. In particular $\rho$ is a unit.
Since
\[
 \det L_p(y)=c^p\left(\frac y{y+1}\right)^3,\qquad
 \det L(y)=c\left(\frac y{y+1}\right)^3,
\]
the restricted function $\det T/a_c$ has period one and equals $\rho$ by iteration and continuity. Direct multiplication gives
\[
 J_cL(-1-y)J_c^{-1}=cL(y)^{-1},\qquad
 J_cL_p(-1-y)J_c^{-1}=c^p L_p(y)^{-1}.
\]
In the second equality the order of the $p$ inverted factors is reversed. Applying these identities to the shift at $-1-y$ shows that
\[
 \widehat T(y)=\rho^{-1}a_c(y)J_cT(-y)J_c^{-1}
\]
satisfies the same shift. At zero it equals $\operatorname{diag}(1,\rho^{-1})$. Hence it sends $X_0(0)$ to itself, and induction gives $\widehat T(n)X_n(0)=X_{pn}(0)$ for every $n\ge1$. Uniqueness yields $\widehat T=T$ and $\rho^2=1$. As $\rho\equiv\chi\bmod p$, this proves \eqref{tr:det} and the form \eqref{tr:form} over $\Q_p$.

\subsection{The two regular critical points}

Use $t=py,\ u=a/y,\ v=l/y,\ \tau=1/y=p/t$. In this section valuations are written $\vp$ when the second coordinate $v$ is present.
Set $K=(v-u)/(1+v-u)$. In the order $(u,v)$ define
\begin{align*}
 M_1&=u^2,& N_1&=(1-u)(1-u-v)K,\\
 M_2&=v^2 K,& N_2&=(1-v)(1-u-v).
\end{align*}
Write $\mathbf X=(u,v)$. The operators of Section~\ref{tr:sec} divided by $y^2$ become
$N_j P(\mathbf X+\tau e_j)-M_j P(\mathbf X)$.
The system $N_j=M_j$ has the following two regular solutions
\[
 x_\pm=((1-v_\pm)/2,v_\pm),\qquad v_\pm=\pm\sqrt3/3 .
\]
All calculations can be made in the integer ring $\mathcal O$ of the unramified extension containing these points, using both embeddings in the split case. The linear forms and weights of the factorial quotient are
\[
\begin{array}{c|rrrrrrrr}
 \lambda_i&1&1+v-u&u&v&1-u&1-v&1-u-v&v-u\\
 d_i&2&1&-2&-2&-1&-1&-1&-1 .
\end{array}
\]
Their weighted sum is zero. All values are units at both points. For example $1-u-v=u$ there, and $v-u=(3v-1)/2$ has norm $-1/2$. The matrix of derivatives of $\log(N_j/M_j)$ at $x_+$ is
\[
 \begin{pmatrix}
 -14-2\sqrt3&-1-\sqrt3\\
 -1-\sqrt3&(-13-7\sqrt3)/2
 \end{pmatrix}
\]
and that at $x_-$ is its conjugate. The determinant $108+60\sqrt3$ has norm $864$, a unit. Direct substitution verifies $N_j/M_j=1$ there.

Write $\lambda_i=a_i+b_i\cdot\mathbf X$. The two products $\prod_i\lambda_i^{d_i b_{ij}}$ are precisely $N_j/M_j$, hence both equal one at the selected points. The additional products
\begin{equation}\label{tri:rho}
 \rho_\pm=\prod_i\lambda_i(x_\pm)^{d_i a_i}
 =\left.\frac{1+v-u}{(1-u)(1-v)(1-u-v)}\right|_{x_\pm}
 =9\pm6\sqrt3
\end{equation}
are units, with $\rho_+\rho_-=-27$.
For an integer $m$ put $(z)_{m,\tau}=\prod_{s=1}^m(z+s\tau)$ if $m\ge0$ and $(z)_{m,\tau}=1/(z+m\tau)_{-m,\tau}$ otherwise. The full factorial ratios are
\[
 \prod_i (\lambda_i)_{b_{ij},\tau}^{d_i}=
 \frac{N_j(\mathbf X)}{M_j(\mathbf X+\tau e_j)} .
\]
In direction one the left side is
\[
 \frac{(1-u)(1-u-v)(v-u)}{(u+\tau)^2(1+v-u)}.
\]
In direction two it is
\[
 \frac{(1-v)(1-u-v)(1+v-u+\tau)}{(v+\tau)^2(v-u+\tau)}.
\]
These are exactly $N_j(\mathbf X)/M_j(\mathbf X+\tau e_j)$. This computation is needed for the two coupled shifts.

\subsection{A local quotient over the integral ring}

We give a separate integral argument valid also at five. At either point $x$ use the complete local series ring $\mathcal A=\mathcal O[[\mathbf X-x,\tau]]$. Define
\[
 R_j=\frac{N_j(\mathbf X)}{M_j(\mathbf X+\tau e_j)},\qquad
 \mathcal V_j f=R_j(\mathbf X) f(\mathbf X+\tau e_j)-f(\mathbf X).
\]
The operators commute by the factorial ratios. In detail, applying two successive shifts to any one factor in the full factorial ratios multiplies the rising products into the rising product for the sum of the two increments, including negative increments. Thus the result is independent of their order. Moreover $\mathcal V_j(M_j P)$ is the original scaled difference.

There is a unique $\mathcal O[[\tau]]$-linear functional $E_x$ on this ring which kills both images and takes $1$ to $1$. Here is a proof giving the needed norm. At $\tau=0$ the two operators are multiplication by $f_j=R_j(\mathbf X,0)-1$. These are local coordinates over $\mathcal O$ by the computed Jacobian. Indeed their formal inverse is obtained recursively by homogeneous degree, using the inverse of the linear part. A series therefore has a decomposition into its constant plus a sum of multiples of $f_1,f_2$. Lift these multiples with the two operators, subtract and divide the remainder by $\tau$. Iteration constructs a decomposition
\[
 P=C(\tau)+\mathcal V_1 P_1+\mathcal V_2 P_2 .
\]
To prove uniqueness of $C$, suppose the right side is zero. Reduce modulo $\tau$. The constant vanishes and the syzygy of the two parameters is $(f_2 h,-f_1 h)$ for some $h$, by comparing coefficients in these coordinates. Subtract $(\mathcal V_2 h,-\mathcal V_1 h)$ from $(P_1,P_2)$. Commutation leaves their sum of images unchanged. Now divide by $\tau$ and repeat. This gives $C=0$ and proves the assertion. The functional is the constant projection of the quotient as a module, with
\[
 E_x(P)\in\mathcal O[[\tau]],\qquad E_x(P)\bmod\tau=P(x,0).
\]
In particular it is bounded by one on integral inputs at each $|\tau|_p<1$.

\subsection{Gluing the scalar digit row}

Let $S(t,\mathbf X)$ denote the first digit multiplier $\mathcal P$ of \eqref{z3:step} with $py=t$, $pa=tu$ and $pl=tv$. Explicitly
\begin{align*}
 S&=\exp\left(\sum_i d_i \widetilde g(t\lambda_i(\mathbf X))\right)U(t,\mathbf X),\\
 U&=\sum_{0\le i,j<p}
 \frac{\prod_{k=0}^{i-1}(t(1-u)-k)
 \prod_{k=0}^{j-1}(t(1-v)-k)
 \prod_{k=0}^{i+j-1}(t(1-u-v)-k)}
 {\prod_{k=1}^{i}(tu+k)^2\prod_{k=1}^j(tv+k)^2}
 \mathcal B_{j-i},\\
 \mathcal B_h&=\begin{cases}
 \prod_{k=1}^h (t(1+v-u)+k)/(t(v-u)+k),&h\ge0,\\
 K\prod_{k=1}^{-h-1}(t(v-u)-k)/(t(1+v-u)-k),&h<0 .
 \end{cases}
\end{align*}
Here $\widetilde g(z)=g(z/p)-g'(0)z/p$ as a formal series, with the linear term removed by balance. The factor $U$ is integral at each point in $\mathcal O[[t,\mathbf X-x]]$, with constant coefficient in $t$ equal to one.

Write $S=\sum_{d\ge0} S_d(\mathbf X)y^d$ before substituting $\tau=1/y$. Then $\vp(S_d)\ge L_0(d)$ in the local coefficient norm by Lemma~\ref{z3:precision} and the bound immediately after \eqref{z3:step}. Indeed $K$ is an integral local series of degree zero in the scale. Consequently
\[
 \sum_{d\ge0} y^d E_x(S_d)(1/y)
\]
converges in Laurent coefficient norm for $1<|y|_p<R_0$, $R_0=p^{(p-2)/(p-1)}$.

On a nonempty inner subannulus these two evaluated series equal
\begin{equation}\label{tri:reconstruct}
 T_{11}(y)+T_{12}(y)
 E_x\left(\tfrac13(1-4u-2\tau u^2)\right)(1/y).
\end{equation}
Indeed apply the polynomial reduction to each homogeneous term. The difference operators are killed by $E_x$, $J$ expands at a unit denominator, and \eqref{tr:change} gives exactly the representative used in \eqref{tri:reconstruct}. Prior to exact projection the other representatives are $J,u,v,v+(u-1)J$ and are also integral near either selected point. Their coefficients sum to zero by the elimination of the four coordinates above. For convergence before applying the projection one may take $1<|y|_p<p^{1/10}$. The original homogeneous norms are at least $L_0(d)$ also on the polynomial coefficients before local expansion, with $K=1-J$ retained. Reduction loses at most $\vp((d-1)!)$ for $d\ge1$ and gives degree at most $2d+1$. The net order on that annulus grows at least as $d/2-(2d+1)/10$. Equality therefore follows by taking finite partial sums and passing to the limit. No convergence of the unreduced telescopers at the outer boundary has been presumed.

At $\tau=0$ the two rows of the reconstruction matrix are $(1,1/\rho_\pm)$, since $(1-4u_\pm)/3=1/\rho_\pm$. Its determinant is a unit, so its inverse has coefficients in $\mathcal O[[\tau]]$. Reconstruct the two entries by this inverse over the entire annulus. Uniqueness of Laurent coefficients on the inner overlap eliminates negative powers and identifies the positive powers with the original Taylor coefficients. A degree $n$ coefficient can arise only from $d\ge n$, which gives $B_p(n)$. The relation \eqref{tr:form}, integrality of $c^{-1}$ and
$\vp([y^n]a_c^{\pm1})\ge L_0(n)$ give the same bound for all entries of $T,T^{-1}$. Here $B_p(j)+B_p(k)\ge B_p(j+k)$ follows by minimizing and using the integral binomial coefficient.

Since $B_p(3)\ge3$ and $B_p(n)$ is nondecreasing and tends to infinity, the top row divided as in \eqref{tr:form} gives integral restricted $A_*,B_*$. The lower estimate for $B_p(n)$ in \eqref{tri:rad} follows from $v_p(j!)\le j/(p-1)$. This completes the proof of Theorem~\ref{tr:main}. \hfill$\square$

\subsection{All offsets and an exact identity for the difference}

For $M_n(z)=L(z+n-1)\cdots L(z)$ with $M_0=I$, iteration gives
\begin{equation}\label{tr:all}
 M_{pn+j}(pz)=M_j(p(n+z))T(n+z)M_n(z)T(z)^{-1}
       \qquad(n\ge0,\ 0\le j<p).
\end{equation}
These are identities in meromorphic matrices, valid beyond the original first jets. They imply $M_m(t)\in\operatorname{Mat}_2(\Zp[[X]])$ for
$t=p^{\lfloor\log_p m\rfloor}X$ and $m\ge1$. Indeed $m<p$ uses unit denominators. The general step divides the argument by $p$ on the right of \eqref{tr:all}, with the remaining short product still having unit denominators. Integral restricted series can be substituted at any of these integral arguments, including their constant terms.

Let $q=p^r$, $P=p^{r-1}$, $N=Pm$, $t=p^{\lfloor\log_p m\rfloor}X$ and $Z=m+t$ with $m,r\ge1$. Put $M=M_N(Pt)$ and
\[
 \rho(W)=\big(A_*(W),B_*(W)\big),\qquad
 \kappa(W)=\binom{-A_*(-W)}{B_*(-W)/c}.
\]
Writing $e=(1,0)^{\mathsf t}$, one obtains the exact identity
\begin{align}
 \frac{U_{qm}(qt)-U_N(Pt)}{q^3}
  &=Z^3\rho(PZ)Me+t^3 e^{\mathsf t}M\kappa(Pt)
       +q^3 Z^3 t^3\rho(PZ)M\kappa(Pt).\label{tr:exact}
\end{align}
This follows by taking the first row of $T(PZ)$ and first column of $T(Pt)^{-1}$.
The determinant equation implies
\begin{equation}\label{tr:odd}
 A_*(y)-A_*(-y)=(py)^3\big(A_*(y)A_*(-y)-B_*(y)B_*(-y)/c\big).
\end{equation}
In particular $A_*'(0)=0$.

More generally the determinant determines every odd coefficient of $A_*$ once its even coefficients and $B_*$ are known. Write $E(y)=(A_*(y)+A_*(-y))/2$ and $O(y)=(A_*(y)-A_*(-y))/2$. Then
\begin{equation}\label{tr:parity}
 1+(py)^3 O(y)=
 \left(1+(py)^6\big(E(y)^2-B_*(y)B_*(-y)/c\big)\right)^{1/2}.
\end{equation}
Indeed \eqref{tr:odd} gives the square of this identity, and the square root with constant term one converges in the integral restricted ring by the binomial expansion. This determines the even powers in $T_{11}$ from its odd powers and the second entry of the same row.

The edge function $B_*$ is nonzero as an analytic function for every $p\ge5$. If it vanished identically, $T$ would be diagonal by reflection. Then \eqref{tr:shift} would force $(L_p)_{22}=0$. In fact
\[
 (L_p(y))_{22}=-c(py)^3(1+py)^{-3} U_{p-2}(1+py).
\]
This follows by first applying $L(py)$ to the second basis vector and then taking the second component after the remaining $p-1$ steps. The factor $U_{p-2}$ is nonzero since $U_{p-2}(1)>0$ by the recurrence over the rationals.

\section{Cancellation of the edge term in the triangular sum}\label{ct:sec}

Write $p\ge5$, $\lambda=\mathfrak l_p$ and let $a_p=A_*(0)$ and $b_p=B_*(0)$ in \eqref{tr:form} for $(\zeta)$. We evaluate the coefficient which multiplies the preceding edge. There are two ingredients. The first is a symmetry of a linear functional on the triangular summation indices. The second is a special value of the central binomial trilogarithm. Its two arguments after a quadratic substitution are inverse sixth roots of unity.

\begin{theorem}\label{ct:main}
For every prime $p\ge5$ we have $b_p=0$ in $\Zp$.
\end{theorem}

\subsection{The functional before the change of basis}

Recall the bracket with weight
\[
 V(X;a,l)=\binom Xa^2\binom Xl\binom{X-a}l\binom{X+l-a}{l-a},
 \qquad 0\le a\le l\le n,
\]
near $X=n$, through degree one in $X-n$. Put $J=X/(X+l-a)$ and $K=1-J$. In this section $a$ is a summation index. We use the reduction of Lemma~\ref{z3:red} which first keeps
\[
 1,\ J,\ a,\ l,\ aJ,\ a^2
\]
and then replaces the last monomial by the bracket identity
\begin{equation}\label{ct:change}
 [a^2]=\tfrac12X^3\big([1]-4[a/X]-3\mathcal Z_{n-1}(X-1)\big).
\end{equation}
Only this monomial contributes to the fifth coordinate. Define $\phi(P)$ to be the coefficient of $a^2$ in the first reduction, specialized at $X=0$. In this specialization $J$ is a formal symbol satisfying $(l-a)J=0$. Setting $J=0$ in a rational expression at the outset would lose a diagonal contribution.

Here are the details ensuring that the specialized functional is well defined. For polynomials linear in the symbol $J$, the two relations used by the reduction before specialization are the vanishing of the brackets of
\begin{align*}
 \mathcal D_a R&=(X-a)(X-a-l)K R(a+1,l)-a^2R(a,l),\\
 \mathcal D_l R&=(X-l)(X-a-l)R(a,l+1)-l^2 K R(a,l)
\end{align*}
for each polynomial $R$ without $J$. They come from shifting a summation index. The reduction of Lemma~\ref{z3:red} is polynomial in $X$ and linear over $\Q[X]$, with no division by $X$ in the six monomials listed above. Its uniqueness follows from the independence of the six normalized coordinates over restricted series in Lemma~\ref{z3:frame}, since the change of basis over $\Q(X)$ is invertible. Thus it annihilates the relations, including $(l-a)J-X(1-J)$ times any ordinary polynomial, before specialization. Linearity over $\Q[X]$ now gives the same assertion for their specializations. In particular
\begin{align}
 \phi(a(a+l)K R(a+1,l))&=\phi(a^2R),\notag\\
 \phi(l(a+l) R(a,l+1))&=\phi(l^2 K R).\label{ct:shift}
\end{align}
Also $\phi(a^2)=1$ and the other five retained monomials have functional value zero. The loss on a monomial of degree $d\ge1$ is bounded by $\vp((d-1)!)$, by the polynomial reduction of Lemma~\ref{z3:red} before \eqref{ct:change}. Hence series whose homogeneous coefficients have valuations $\ge d/2-O(1)$ may be used term by term.

\begin{lemma}[Symmetry and diagonal moments]\label{ct:mom}
Let $P^{\rm op}(a,l)=P(l,a)$. Then for every polynomial $P$ without $J$,
\begin{equation}\label{ct:swap}
 \phi(P)+\phi(P^{\rm op})=\phi(JP).
\end{equation}
With $w$ near $1$ the diagonal moments are given by
\begin{equation}\label{ct:diag}
 \phi(Ja^3 w^a)=\frac13\left(\frac{-3}{1-4w}\right)^{1/2},
\end{equation}
where the square root is one at $w=1$. This identity can be read in the formal variable $\log w$.
\end{lemma}
\begin{proof}
Write $u=\exp s$, $v=\exp t$, $w=uv$ and take formal exponential generating functions. Put
\[
 f(s,t)=\phi(e^{as+lt}),\qquad
 G(s+t)=\phi(Ja^2 e^{as+lt}),\qquad A=f_{st}.
\]
The dependence on $s+t$ follows from $(l-a)J=0$. By \eqref{ct:shift},
\[
 (1-u^{-1})f_{ss}+A=2G,\qquad
 (1-v^{-1})f_{tt}+A=-G/v.
\]
Differentiate the first equation in $t$ and the second in $s$. With $d=1-u-v$ the solution is
\[
 A_s=\frac{u(2v-1)}d G',\qquad
 A_t=\frac{1-u-2uv}d G' .
\]
Cross differentiation, followed by multiplication by $d$, gives
\[
 (4w-1)G''+2wG'=0 .
\]
The two original equations at zero give $A(0,0)=G(0)=0$. The first differentiated in $s$ gives $1-G'(0)=2G'(0)$ since $f_{ss}(0,0)=1$. Thus $G'(0)=1/3$, proving \eqref{ct:diag}. Adding $A_s(s,t)$ and $A_t(t,s)$ gives $G'(s+t)$. The corresponding identity for the other variable proves $A(s,t)+A(t,s)=G(s+t)$. The original equations then give $f_{ss}(s,t)+f_{tt}(t,s)=G(s+t)$. The Hessians of $f(s,t)+f(t,s)$ and $\phi(J e^{as+lt})$ are equal. Their values and first derivatives agree at zero by the initial conditions, proving \eqref{ct:swap}.
\end{proof}

\subsection{An exact reduction to a function of one variable}

Let $C(n)=\binom{2n}n$. Use the factorial block logarithm
\[
 g(x)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i}{i}
          \left(\sum_{j=1}^{p-1}j^{-i}\right)
          \sum_{k=0}^{x-1} k^i ,
\]
where the final sum is a polynomial. It is odd and $[x^3]g(x)=-p^3\lambda/3$ by Lemma~\ref{z3:precision}. Define
\begin{align*}
 D(x)&=\exp(g(2x)-2g(x)),\\
 C_i(x)&=D(x)\frac{\prod_{j=1}^{2i}(2px+j)}
                          {\prod_{j=1}^i(px+j)^2}
 \qquad(0\le i<p),\\
 B_z(x)&=\frac{D(x)-1}{x^3}
               +p^3\sum_{i=1}^{p-1}z^i\frac{C_i(x)}{(px+i)^3}.
\end{align*}
Thus $C_i(n)=C(pn+i)/C(n)$ for $n\ge0$, and the first quotient defining $B_z$ has value $-2p^3\lambda$ at zero. If $B_z(x)=\sum_{j\ge0}\beta_j(z)x^j$, its coefficients have valuations at least $j/2-O(1)$ uniformly in $z$ in the polynomial Gauss norm. Indeed the proof of Lemma~\ref{z3:precision} applies to $g(2x)-2g(x)$ because both the linear term and the sum $(2x)^p-2x^p\bmod p$ vanish, and the unit-denominator expansions gain one digit per degree. Division by $x^3$ only shifts the first series. In particular $\deg_z\beta_j(z)<p$.

\begin{lemma}\label{ct:edge}
The edge coefficient satisfies
\begin{equation}\label{ct:edgeformula}
 p^3 b_p=-\tfrac34\phi(Ja^3 B_1(a)).
\end{equation}
\end{lemma}
\begin{proof}
In the first digit decomposition \eqref{z3:step} let $i,j$ denote the remainders of the two summation indices and specialize its multiplier at $X=0$. In terms of $(y)_i=y(y+1)\cdots(y+i-1)$ the specialized difference multiplier is
\[
 S=\exp(g(a+l)-g(a)-g(l))
 \sum_{0\le i,j<p}
 \frac{(pa)_i(pl)_j(p(a+l))_{i+j}}{(pa+1)_i^2(pl+1)_j^2}
 \begin{cases}1&i\le j,\\ K&i>j\end{cases}
 -1 .
\]
In fact oddness cancels $g(l-a)$ and pairs the negative arguments in the original expression. In the finite ratios the factors depending on $l-a$ cancel except for $K$ in the strict half. The two falling-factorial signs cancel. The degree estimates after \eqref{z3:step} permit specialization before applying $\phi$. By \eqref{tr:form} the fifth coordinate of the reduced difference before specialization is $p^3X^3B_*(X)$. Thus by \eqref{ct:change} we have $p^3b_p=-3\phi(S)/2$.

For $i<j$ the paired terms have the form $P+K P^{\rm op}$. Their image vanishes by \eqref{ct:swap} since $JP=JP^{\rm op}$ after specialization. A diagonal term is symmetric, so its image is one half of its image after multiplication by $J$. In the presence of $J$ one may set $l=a$. The resulting term is $C_i(a)(pa/(pa+i))^3$ for $i>0$, by cancellation of the first and last factors in each rising factorial. The term $i=0$ gives $D(a)$, and the subtraction gives $-1$. This proves \eqref{ct:edgeformula}.
\end{proof}
\subsection{A trilogarithm on the quadratic cover}\label{ct:coleman}

We use the branch of the logarithm with $\log p=0$. Coleman's polylogarithms $\operatorname{Li}_j$ are normalized by their series at zero, with $\operatorname{Li}_1(x)=-\log(1-x)$ and $d\operatorname{Li}_j(x)=\operatorname{Li}_{j-1}(x)\,d\log x$ for $j>1$. We use uniqueness on a connected smooth curve with good reduction, functoriality for pullbacks and the limiting value at one along finite extensions. See \cite[Propositions 2.4, 2.5 and 2.11, Definition 2.9 and Examples 2.19, formula (2.2)]{Fur}. With $\omega$ the Teichm\"uller character, Coleman's evaluation is
\[
 (1-p^{-j})\operatorname{Li}_j(1)=L_p(j,\omega^{1-j})\qquad(j>1),
\]
where the two-argument $L_p$ is the Kubota--Leopoldt function. In particular $\operatorname{Li}_2(1)=0$ by parity. We check explicitly that
\begin{equation}\label{ct:norm}
 (1-p^{-3})\operatorname{Li}_3(1)=\lambda .
\end{equation}
Take $k_i=(p-1)p^i-2$. By the interpolation normalization,
\[
 L_p(1-k_i,\omega^{-2})=-(1-p^{k_i-1})\beta_{k_i}/k_i.
\]
For even $k\ge2$ the power sum polynomial gives
\begin{align*}
 p^{-h}\sum_{\substack{1\le u<p^h\\ p\nmid u}}u^k
  &=(1-p^{k-1})\beta_k\\
  &\quad+\sum_{d=1}^k\binom kd\frac{\beta_{k-d}}{d+1}
                         p^{hd}(1-p^{k-1-d}) .
\end{align*}
The final sum has valuation at least $h-2$, uniformly in $k$, since $hd-v_p(d+1)\ge h$ for $d\ge1$. At fixed $h$ take $k=k_i$ and let $i\to\infty$. The unit powers tend to $u^{-2}$, and the leading Bernoulli term tends to $2L_p(3,\omega^{-2})$ by continuity. Letting $h\to\infty$ now proves \eqref{ct:norm} by the definition of $\lambda$.

All uses of uniqueness below concern the projective line with distinct residue classes removed. A series whose coefficients gain valuation linearly in the total degree of a fixed finite set of regular algebra generators converges on a strict neighborhood of the good domain. In particular it defines an overconvergent function and hence a Coleman function there.

For $|z|_p<1$ put
\[
 L_j(z)=\sum_{n\ge1} C(n)z^n/n^j .
\]
On the cover $z=u(1-u)$ continued from $u=0$, set $R=\log u$, $S=\log(1-u)$. We claim
\begin{align}
 L_1(z)&=-2S,\qquad L_2(z)=2\operatorname{Li}_2(u)-S^2,\notag\\
 L_3(z)&=2\big(\operatorname{Li}_3(u)-\operatorname{Li}_3(1-u)
                     +\operatorname{Li}_3(1)\big)-S^2R-S^3/3
                 =:\mathcal L(u).\label{ct:trilog}
\end{align}
Indeed $L_0(z)=(1-4z)^{-1/2}-1=2u/(1-2u)$ on this sheet. Differentiate the displayed formulas using $d\log z=dR+dS$ and
\[
 \operatorname{Li}_2(u)+\operatorname{Li}_2(1-u)=-RS.
\]
The last identity follows by differentiation and the limiting value at zero. These derivatives give $dL_j=L_{j-1}\,d\log z$. On the punctured residue disc at zero the derivative equations and the limits fix the constants by analytic expansion, or by formal integration of the series there. They give \eqref{ct:trilog} on that disc.

A second pair of identities, obtained by differentiation and evaluation at one, is
\begin{align*}
 \operatorname{Li}_2(u)+\operatorname{Li}_2(1/u)&=-R^2/2,\\
 \operatorname{Li}_3(u)-\operatorname{Li}_3(1/u)&=-R^3/6.
\end{align*}
The derivatives have no ambiguity since $\log(-1)=0$. If $\xi(1-\xi)=1$, then $1-\xi=\xi^{-1}$, and both numbers are sixth roots of unity. Consequently
\begin{equation}\label{ct:sixth}
 \mathcal L(\xi)=2\operatorname{Li}_3(1)
 \qquad\text{for both choices of }\xi .
\end{equation}

\begin{lemma}[The depleted value]\label{ct:depleted}
Let $\mathfrak D=w\,d/dw$ and choose the square root of $1-4w$ with value one at zero. For $|z|_p<1$ one has
\begin{equation}\label{ct:depletf}
 \left.\sum_{j\ge0}\beta_j(z)\mathfrak D^j (1-4w)^{-1/2}\right|_{w=z^p}
 =p^3 L_3(z)-L_3(z^p)-2p^3\lambda.
\end{equation}
After continuation from $z=u(1-u)$ near $u=0$ to either point $u=\xi$ above $z=1$, the left side vanishes.
\end{lemma}
\begin{proof}
For the first assertion apply the differential operator to the power series at zero. Absolute nonarchimedean convergence permits the rearrangement, giving $\sum_{n\ge0} C(n)z^{pn}B_z(n)$. The terms with $n>0$ from the first quotient in $B_z$ give the aligned subsequence of $p^3 L_3(z)$ minus $L_3(z^p)$. The remaining residue classes give the rest of $p^3 L_3(z)$. The value at $n=0$ of the first quotient accounts for the final subtraction.

We give details of the continuation since a choice of sheet for the two different arguments is required. On the projective $u$-line remove the residue classes of $0,1,1/2,\infty$ and use the good domain
\[
 |u|_p=|1-u|_p=|1-2u|_p=1 .
\]
All four points have distinct reductions. Put $s=1-2u$, $z=u(1-u)$,
\[
 r=s^p\left(1+\frac{1-4z^p-s^{2p}}{s^{2p}}\right)^{1/2},
 \qquad U=(1-r)/2 .
\]
The numerator in the fraction is a multiple of $p$ over $\Zp[u]$. The binomial series at one and its inverse converge on a strict neighborhood of the good domain. They also give $r(0)=1$. Thus $U(1-U)=z^p$, $U\equiv u^p\bmod p$. The square root in the left side of \eqref{ct:depletf} at $w=z^p$ is $r$. Indeed it agrees on the disc at zero. The functions $\mathfrak D^j (1-4w)^{-1/2}$ are integral polynomials in $(1-4w)^{-1/2}$ of degree at most $2j+1$, by differentiating that generator. The estimate on $\beta_j(z)$ therefore gives an overconvergent function in the left side. Its series continues to the disc at zero and gives the same power series there.

For the right side we justify the use of $\mathcal L(U)$ without assuming that this square-root lift is a rational morphism. On the good domain each pair
\[
 (T,T')=(u^p,U),\qquad ((1-u)^p,1-U)
\]
has $T'-T$ divisible by $p$, with $T,1-T$ units. For $n=1,2,3$ use the expansion, with $h=\log(T'/T)$,
\begin{align}
 \operatorname{Li}_n(T')={}&
 \sum_{j=0}^{n-1}\frac{h^j}{j!}\operatorname{Li}_{n-j}(T)
 +\sum_{j\ge n}\frac{h^j}{j!}
             (T\,d/dT)^{j-n}\frac{T}{1-T}.\label{ct:tay}
\end{align}
The second sum is overconvergent. Its rational derivatives have integral coefficients and degree at most $j+1$ in $(1-T)^{-1}$. Each power of $h$ gains one digit on the good domain and $\vp(j!)\le j/(p-1)$, so a sufficiently small enlargement still gives geometric convergence. The formula follows from local Taylor expansion in the variable $\log(T'/T)$, since the polylogarithms are analytic throughout the residue disc of $T$. The first sum is a Coleman function by pullback under the two polynomial maps. The logs are handled by addition. This constructs $\mathcal L(U)$ as a Coleman function on the good domain.

To check the identity on an open set of that domain, use the annulus $|u|_p<1$ sufficiently close to its outer boundary. On this annulus the same expressions continue to agree with the expansions at zero. In detail, the rational series for $r$ converges on the entire disc, with $U=u^p(1-u)^p/(1-U)$ there. On a sufficiently thin outer annulus both $|T|_p$ and $|1-T|_p$ are close to one and the ratio $|T'-T|_p/\min(|T|_p,|1-T|_p)$ is at most $p^{-1}$ times a factor arbitrarily close to one. Thus \eqref{ct:tay} is the ordinary Taylor expansion also on that annulus, using the local logarithmic series for the polylogarithms in the deleted discs. In particular the resulting expression there equals the original $L_3(z^p)$ since $U$ lies in the zero disc. The equality of the two sides on this annulus gives the asserted Coleman identity by uniqueness, equivalently by injectivity of the restriction to the local logarithmic expansion at the deleted point. This argument uses the open annulus at the end of a strict neighborhood, so no evaluation of the original power series on its circle of convergence is involved.

At $u=\xi$ the point is in the good domain since $(1-2\xi)^2=-3$. Also $U(1-U)=1$, so \eqref{ct:sixth} evaluates both terms. The right side is
\[
 2(p^3-1)\operatorname{Li}_3(1)-2p^3\lambda=0 .
\]
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ct:main}]
At either $\xi$ let $r_\xi=r(\xi)$. It is a nonzero square root of $-3$. By \eqref{ct:diag} the functional $\phi(Ja^3 P(a))$ is obtained by applying $P(\mathfrak D)$ to $(1-4w)^{-1/2}$ at $w=1$ on this sheet and multiplying by $r_\xi/3$. The same holds for $P=B_1$ by convergence of the moment expansion. Lemma~\ref{ct:depleted} gives zero. Now apply \eqref{ct:edgeformula}.
\end{proof}

The factor $r_\xi$ explains why the choice of a Frobenius sheet cannot be discarded during the calculation. Its sign becomes immaterial only after the special value has been shown to vanish.

\section{A second evaluation from the full square of digits}\label{cta:sec}

This section computes the other constant directly from the triangular reduction. The argument uses the same polylogarithmic conventions as Section~\ref{ct:coleman}. Its input from the preceding section is the method of extracting a specified linear combination of the coordinates. In fact the combination used here has fifth entry zero, so the calculation of $a_p$ is independent of the value of $b_p$.

\begin{theorem}\label{cta:main}
For every $p\ge5$, the first constant for $(\zeta)$ in \eqref{tr:form} is
\[
                         a_p=-4\mathfrak l_p/3.
\]
\end{theorem}

\subsection{A functional through the third power of the upper argument}

Work modulo $X^4$ and apply the polynomial reduction recalled in Section~\ref{ct:sec}, giving the six retained monomials the values
\begin{equation}\label{cta:initial}
 \begin{array}{c|rrrrrr}
 P&1&J&a&l&aJ&a^2\\\hline
 \Phi_X(P)&1&1&X/3&X/3&X/3&-X^3/6.
 \end{array}
\end{equation}
This defines a linear functional over $\Q_p[X]/(X^4)$ on the sums after reduction. In the normalized basis \eqref{z3:vec} it is evaluation on the column
\[
                 (1,1,1/3,1/3,0,-1/3)^{\mathsf t},
\]
as is seen from \eqref{ct:change} and the sixth entry $[(l+(a-X)J)/X]$. The statement may first be checked over $\Q[X]$, then reduced, so it requires no division by $X$ in the truncated ring. For the first-digit difference $S(X)=\mathcal P-1$ before polynomial reduction in \eqref{z3:step}, it follows that
\begin{equation}\label{cta:extract}
             [X^3]\Phi_X(S(X))=p^3a_p .
\end{equation}
Indeed by Theorem~\ref{tr:main} the reduced difference is the row
\[
 p^3X^3(A_*(X),0,0,0,B_*(X),0).
\]
Coefficient extraction uses the ordinary coefficient of $X^3$. Convergence follows from the same bounds as for $\phi$.

Put $u=e^s$, $v=e^t$, $d=1-u-v$, $w=s+t$, and $L=\log(-d)$ as a formal series at $s=t=0$. Define
\[
 F=\Phi_X(e^{as+lt}),\qquad G=\Phi_X(J e^{as+lt}).
\]
The symbol $w$ in this section is an additive parameter. Partial derivatives with subscripts $s,t$ always mean logarithmic derivatives in $u,v$.
\begin{lemma}\label{cta:mom}
The generating series have the form
\[
 F=1+\tfrac13 Xw+X^3 f,\qquad
 G=1+\tfrac13 Xw+X^3 g,\qquad g=-w^3/36 .
\]
The function $h=3(f(s,t)+f(t,s)-g)$ has Hessian
\begin{equation}\label{cta:hess}
 h_{st}=-L,\qquad h_{ss}=\frac{u(w-L)}{1-u},\qquad
 h_{tt}=\frac{v(w-L)}{1-v}.
\end{equation}
Its constant and linear terms vanish.
\end{lemma}
\begin{proof}
The equality $J(l-a)=X(1-J)$ and the two difference operators of Section~\ref{ct:sec} give
\begin{align*}
 G_t-G_s&=X(F-G),\\
 (1-u^{-1})F_{ss}+F_{st}
  &=G_{ss}+G_{st}+X(2F_s+F_t-2G_s-G_t)-X^2(F-G),\\
 (1-v^{-1})F_{tt}+F_{st}
  &=-G_{tt}/v+X(2F_t+F_s)-X^2 F .
\end{align*}
We verify the proposed solution by substitution. These equations together with \eqref{cta:initial} determine all moments, since taking their coefficients gives precisely the relations used for polynomial reduction. For $f$ take zero constant and linear terms and the Hessian
\begin{align*}
 6 f_{ss}&=u(-2s-t+L)/(u-1),&
 6 f_{st}&=-t-L,\\
 6 f_{tt}&=v(w/v-2s-t+L)/(v-1).
\end{align*}
Both apparent quotients are regular, since $L(0,t)=t$ and $L(s,0)=s$. Their cross derivatives after the factor six are $u/d$ and $v/d-1$, respectively, which agree with those of $6f_{st}$. Hence the Hessian integrates formally. At $s=t=0$ the $ss$ entry is $-1/6$, as required. The equations at degrees zero through two follow immediately. At degree three their last two right sides become $-w/3$ and $w/(6v)-w/3$, respectively, in agreement with the displayed Hessian. This proves the expressions for $F,G$. Symmetrizing gives \eqref{cta:hess}.
\end{proof}

\subsection{An explicit function with this Hessian}

In this section the harmonic sums are $H_i=\sum_{k=1}^i1/k$, with $H_0=0$. For positive integers $a,l$ put
\[
 m_{a,l}=\frac{\binom{a+l}a}{al(a+l)},\qquad
 B(u,v)=\sum_{a,l\ge1}m_{a,l}u^a v^l,\qquad
 J_2(u)=\sum_{a\ge1}H_{a-1}\frac{u^a}{a^2}.
\]
The notation $J_2$ denotes a function unrelated to the symbol $J$. Define on the punctured open unit discs
\begin{align}
 \widetilde h(u,v)={}&B(u,v)+(\log u+\log v)
                   \big(\operatorname{Li}_2(u)+\operatorname{Li}_2(v)\big)
                        \notag\\
 &-2\big(\operatorname{Li}_3(u)+\operatorname{Li}_3(v)\big)
       +J_2(u)+J_2(v).\label{cta:explicit}
\end{align}
Its logarithmic Hessian is exactly \eqref{cta:hess}, with $w=\log u+\log v$, $L=\log(1-u-v)$. Indeed by the multinomial expansion
\[
 B_{st}=-L+\log(1-u)+\log(1-v),\qquad
 B_{ss}=\frac{u}{1-u}\big(\log(1-u)-L\big).
\]
For the second equality differentiate the first in $s$ and integrate in $t$, using the zero value of $B_{ss}$ at $v=0$. The $ss$ derivative of $J_2(u)$ equals $-u\log(1-u)/(1-u)$ by the elementary series of harmonic numbers. Substitution proves the claimed formulas. In using this primitive away from the origin we need only its value on the diagonal and its derivatives of order at least two there. This avoids any need for analytic continuation in several variables. Additive affine terms in $s,t$ have no effect on these derivatives.

\begin{lemma}\label{cta:value}
The diagonal function $h_*(z)=\widetilde h(z,z)$ continues as a Coleman function on the line with $0,1,1/2,\infty$ removed. It is analytic in the disc at $1$, where
\[
                         h_*(1)=-\operatorname{Li}_3(1).
\]
\end{lemma}
\begin{proof}
Write $Z_3=\operatorname{Li}_3(1)$ within this proof. Introduce
\[
 P(x)=\log^2(1-x)\log x+2\log(1-x)\operatorname{Li}_2(1-x)
                     -2\operatorname{Li}_3(1-x)+2Z_3 .
\]
It vanishes in the limit at zero and $dP=\log^2(1-x)\,d\log x$. Hence $J_2(x)=P(x)/2$, either by comparing series or by two logarithmic derivatives. In particular $J_2(1)=Z_3$. We use the constant term at infinity in the parameter $1/x$ with its logarithm. By the inversion identities in Section~\ref{ct:coleman}, the constant terms there of $\operatorname{Li}_2(x)$ and $\operatorname{Li}_3(x)$ are zero. That of $P(x)$ is $2Z_3$. In fact $\log(1-x)=\log x+O(1/x)$, with zero constant in the difference, so all terms before $2Z_3$ have no constant term. The same evaluation holds upon replacing $x$ by $-x$ or $x^2$.

To compute $B(z,z)$, integrate $B_{st}$ in the second variable. This gives
\[
 \frac{dB(z,z)}{d\log z}
       =2\left(\operatorname{Li}_2\left(\frac{z}{1-z}\right)
                         -\operatorname{Li}_2(z)\right).
\]
Set $y=z/(1-z)$. A primitive vanishing at zero of
$\operatorname{Li}_2(y)\,d\log z
=\operatorname{Li}_2(y)(d\log y-d\log(1+y))$ is
\begin{align*}
 I(y)={}&\operatorname{Li}_3(y)-\operatorname{Li}_2(y)\log(1+y)
               -\tfrac14 P(y^2)+\tfrac12 P(y)+\tfrac12 P(-y).
\end{align*}
For the verification use $2\log(1-y)\log(1+y)
=\log^2(1-y^2)-\log^2(1-y)-\log^2(1+y)$. It follows that
$B(z,z)=2I(y)-2\operatorname{Li}_3(z)$. All maps in these formulas are rational, with the stated excluded points containing the preimages of the punctures. This provides the asserted one-variable continuation.

At $z=1$ the parameter $1/y=(1-z)/z$ differs from $1-z$ by a unit with value one, so the logarithmic constant term does not change. The constant term of $I$ is $3Z_3/2$, giving $Z_3$ for $B(z,z)$. Thus \eqref{cta:explicit} has constant term $Z_3-4Z_3+2Z_3=-Z_3$. To see that this is an ordinary analytic value, differentiate twice on the diagonal. By \eqref{cta:hess},
\[
 (z\,d/dz)^2 h_*(z)=2\,\frac{2z\log z-\log(1-2z)}{1-z}.
\]
The right side is analytic throughout the disc at one, since its numerator vanishes at one. There $dz/z$ is regular and the right side has two successive analytic primitives with respect to $d\log z$, by termwise integration. Any discrepancy is affine in $\log z$ on this disc by the differential equation in local logarithmic series. Hence $h_*$ itself is analytic there. This proves the lemma.
\end{proof}

\subsection{The full square and its missing first block}

Use the factorial logarithm $g$ of Section~\ref{ct:sec}, now denoted by $g_{\rm fac}$ to distinguish it from the cubic $g$ in Lemma~\ref{cta:mom}. Define
\[
 \begin{aligned}
 D(a,l)&=\exp(g_{\rm fac}(a+l)-g_{\rm fac}(a)-g_{\rm fac}(l)),\\
 \mathcal R_{ij}(a,l)&=D(a,l)
 \frac{(pa)_i(pl)_j(p(a+l))_{i+j}}{(pa+1)_i^2(pl+1)_j^2},\\
 S_z(a,l)&=\sum_{0\le i,j<p} z^{i+j}\mathcal R_{ij}(a,l)-1 .
 \end{aligned}
\]
These are the multipliers at $X=0$ with the factor $K$ removed in the strict half. The aligned term $D-1$ starts in degree three, each nontrivial axis term in degree at least two, and each interior term in degree at least three. All denominators in the finite products are units. Define
\[
 \mathcal T(z)=\left.S_z(\partial_s,\partial_t)\widetilde h(u,v)
                                    \right|_{u=v=z^p}.
\]
Here the derivatives apply to $\widetilde h$ alone, and the evaluation follows differentiation. At $z=1$ this means applying the operator to the germ $h$ of \eqref{cta:hess} at $s=t=0$. This last interpretation will follow from the analytic verification below.

\begin{lemma}\label{cta:square}
Put
\[
 M=\sum_{i,j=1}^{p-1}m_{i,j},\qquad
 H=\sum_{i=1}^{p-1}\frac{H_{i-1}-2/i}{i^2}.
\]
Then in $\Q_p$ we have the exact identity
\begin{equation}\label{cta:T}
                \mathcal T(1)=-p^3(\lambda+M+2H).
\end{equation}
\end{lemma}
\begin{proof}
We first prove on $0<|z|_p<1$ that
\begin{align}
 \mathcal T(z)={}&p^3 h_*(z)-h_*(z^p)-p^3\sum_{i,j=1}^{p-1}m_{i,j}z^{i+j}\notag\\
 &-2p^3\sum_{i=1}^{p-1}(2\log z+H_{i-1}-2/i)\frac{z^i}{i^2}.
 \label{cta:digit}
\end{align}
Each coefficient of $S_z$ in total degree $d$ in $a,l$ has valuation at least $d/2-O(1)$, uniformly in the polynomial variable $z$. On any fixed smaller punctured annulus the series \eqref{cta:explicit} therefore admits termwise application of the operator. Indeed a derivative on a monomial gives integer powers of the two indices, and on a product with $\log u+\log v$ there is only one additional differentiation of that factor. The rational coefficients of \eqref{cta:explicit} grow at most polynomially in absolute value. The same calculation is valid in the local ring with logarithms adjoined.

For $a,l\ge1$ let $A=pa+i$, $L'=pl+j$. The factorial quotient gives
\[
       \mathcal R_{ij}(a,l)m_{a,l}=p^3m_{A,L'} .
\]
To see this, start with $D(a,l)=\binom{p(a+l)}{pa}/\binom{a+l}a$ and shift the two indices by $i,j$. Taking the initial factors of the rising products out gives exactly $pa\,pl\,p(a+l)/(AL'(A+L'))$ times the shifted binomial quotient. This accounts for all pairs with both quotients positive.

On the axis $a\ge1,l=0$, the term of \eqref{cta:explicit} is $u^a(w+H_{a-1}-2/a)/a^2$. Applying $\mathcal R_{ij}$ adds to the ordinary multiplier the term $(\partial_a+\partial_l)\mathcal R_{ij}/a^2$ times $u^a$, because of the linear logarithm. For $j>0$ the ordinary multiplier is zero and
\[
             \frac{\partial_l \mathcal R_{ij}(a,0)}{a^2}=p^3m_{pa+i,j}.
\]
Indeed the factor $pl$ in $(pl)_j$ is simple, and the remaining factorials give the displayed quotient. For $j=0$ write $A=pa+i$. We have
\[
 \mathcal R_{i0}(a,0)=(pa/A)^2,\qquad
 \frac{(\partial_a+\partial_l)\mathcal R_{i0}(a,0)}{\mathcal R_{i0}(a,0)}
       =\frac3a-\frac{3p}{A}+pH_A-H_a .
\]
For the second identity, the derivative of the logarithm of $D$ is
$g_{\rm fac}'(a)-g_{\rm fac}'(0)=pH_{pa}-H_a$. This follows by differentiating the block product
$g_{\rm fac}(a+x)-g_{\rm fac}(a)-g_{\rm fac}(x)
=\sum_{1\le k\le pa,\ p\nmid k}\log(1+px/k)$.
The remaining factors contribute $3/a-3p/A+p\sum_{k=1}^i1/(pa+k)$, by differentiating the two rising products and the squared denominator. The resulting contribution at $u=v=z^p$ after insertion of $z^i$ is
\[
          p^3 z^A(2\log z+H_{A-1}-2/A)/A^2 .
\]
The opposite axis gives the transposed terms. The missing indices are precisely the square with both quotients zero, excluding $(0,0)$. Removal of those indices, and the $-1$ in $S_z$, proves \eqref{cta:digit}.

We justify the continuation of the operator in \eqref{cta:digit}. By \eqref{cta:hess}, all its input derivatives are obtained from rational functions and the three logarithms $\log u,\log v,\log(1-u-v)$. After $u=v=z^p$ they are evaluated on the good domain of the line with residue classes $0,1,1/2,\infty$ removed. Multiplication and logarithmic differentiation in $u,v$ preserve integrality of the rational coefficients when expressed using
\[
 u,\ v,\ (1-u)^{-1},\ (1-v)^{-1},\ (1-u-v)^{-1},
\]
and increase their total degrees by at most a constant per differentiation. The series of these coefficients are overconvergent by the degree bound and the linear valuation estimate for $S_z$. After substitution all three inverse denominators remain units on the good domain since $1-2z^p\equiv(1-2z)^p\bmod p$. Each logarithm after substitution is a Coleman function. For example $\log(1-2z^p)$ differs from $p\log(1-2z)$ by the overconvergent logarithm of a quotient congruent to one. Thus the left side of \eqref{cta:digit} defines a Coleman function. The right side uses $h_*(z^p)$, which is a pullback under $z\mapsto z^p$ on the same good domain. The identity on the outer annulus at zero continues by uniqueness as in Section~\ref{ct:coleman}.

At $u=v=1$ the Hessian is regular on the entire open unit polydisc about this point. For example at $u=1$ the numerator $w-L$ vanishes identically since $\log(-v)=\log v$. This also shows that the apparent denominators cancel as analytic germs. To see convergence after all differentiations, work first on a closed polydisc of radius $\delta$ with $p^{-1/2}<\delta<1$. Each logarithmic derivative has operator norm at most $\delta^{-1}$ on that polydisc by the power series estimate. Consequently the series converges uniformly there. As $\delta$ tends to one this supplies the continuation throughout the open disc and agrees on the outer annulus with the preceding expressions. Equivalently on that annulus the local logarithm of $1-u-v$ is the logarithm of $u+v-1$, which is the series used at the center. Therefore $\mathcal T(1)$ is computed by the formal Hessian of Lemma~\ref{cta:mom}. Specialize \eqref{cta:digit}, use Lemma~\ref{cta:value} and $(p^3-1)\operatorname{Li}_3(1)=p^3\lambda$. This proves \eqref{cta:T}.
\end{proof}

\subsection{Combination of the four contributions}

The cubic coefficient receives contributions from several moments of the digit multiplier. Keeping their normalizations together lets us compare their sum with the transfer entry.

\begin{proof}[Proof of Theorem~\ref{cta:main}]
For clarity set $M_0=\sum_{i=1}^{p-1}m_{i,i}$. We compute \eqref{cta:extract} from Lemma~\ref{cta:mom}. Its terms involve the coefficient of $X^3$ of the digit multiplier acting on the constant moment, its $X^2$ coefficient acting on the linear moment, and its specialization at zero acting on the cubic moment. The quadratic moment is zero.

First compute the constant and linear moment contributions together. For a homogeneous polynomial of total degree three without $J$ their sum is its coefficient of $X^3$ plus one third the sum of the coefficients of $X^2a,X^2l$. The same holds with a factor $J$, so a factor $K$ kills these contributions. Only total degree three enters. The aligned digit contributes $-4p^3\lambda/3$, since the degree-three logarithm is $-p^3\lambda$ times
\[
    2Xa(X-a)+Xl(X-l)+(X-a)l(X-a-l)+X(l-a)(X+l-a),
\]
whose part linear in $a,l$ is $X^2(a+3l)$. For $i=0<j$ the homogeneous cubic is
\[
 \frac{p^3}{j^2}(X-l)(X-a-l)
           \left((a-X)H_{j-1}+\frac{X-2l}{j}\right).
\]
This follows by extracting the two initial factors in the falling products of \eqref{z3:step} and expanding the remaining unit factors to first order. The resulting contribution is $p^3(H_{j-1}-2/j)/(3j^2)$. The axis $j=0<i$ is killed by $K$. For $i,j>0$ the cubic is
\[
 -p^3 m_{i,j}(X-a)(X-l)(X-a-l)
       \begin{cases}1&i\le j,\\ K&i>j.\end{cases}
\]
It follows by retaining only the three initial factors and the constant terms of the others. These identities are exact in homogeneous degree three, even when $i+j>p$. The multiplier in the weak half contributes $p^3m_{i,j}/3$. Thus the total so far, divided by $p^3$, is
\begin{equation}\label{cta:low}
              -4\lambda/3+H/3+(M+M_0)/6.
\end{equation}

For the cubic moment at $X=0$, the terms indexed by $(i,j)$ and $(j,i)$ with $i<j$ give the operators $\mathcal R_{ij}$ and $K \mathcal R_{ji}$. Applying the cubic moment gives $\mathcal R_{ij}(\partial_s,\partial_t)$ on $f(s,t)+f(t,s)-g=h/3$, evaluated at the origin. Here $g$ is symmetric. Each diagonal term is symmetric too and gives half its action on $h/3+g$. This includes the subtraction of one. Consequently the combined cubic contribution is
\[
 \frac16 \mathcal T(1)+\frac12
 \left.\left(\sum_{i=0}^{p-1}\mathcal R_{ii}(\partial_s,\partial_t)-1\right)
                           g\right|_{s=t=0}.
\]
Since $g=-w^3/36$, the second term equals $-1/12$ times the degree-three coefficient in $x$ of $\sum_i \mathcal R_{ii}(x,x)-1$. By the diagonal calculation in Lemma~\ref{ct:edge}, this last series is $x^3 B_1(x)$, with constant after division $-2p^3\lambda+2p^3M_0$. By \eqref{cta:T}, the entire cubic contribution divided by $p^3$ is therefore
\[
       -(\lambda+M+2H)/6+(\lambda-M_0)/6=-(M+M_0+2H)/6 .
\]
It cancels the two finite sums in \eqref{cta:low}, leaving $-4\lambda/3$ exactly, as claimed.
\end{proof}

The full-square argument has no restriction on whether the two sixth roots lie in the ground field. It identifies the first constant using the value at one of a function on a rational curve. The preceding edge calculation uses a quadratic cover, and the two values above one coincide. The combination gives both constants without a modular parametrization.

\begin{corollary}\label{cta:leading}
For every $p\ge5$,
\[
 [y^6]T_{11}(y)=\frac{8p^6}{9}\mathfrak l_p^2.
\]
With $m,r,q,P,N,t,Z,M$ as in \eqref{tr:exact}, let $\nu=v_p(m)$. Then
\begin{equation}\label{cta:leadinglaw}
 \frac{U_{qm}(qt)-U_N(Pt)}{q^3}
 \equiv -\frac{4\mathfrak l_p}3 (Z^3-t^3)M_{11}
                         \pmod{p^{r+4\nu}\Zp[[X]]}.
\end{equation}
\end{corollary}
\begin{proof}
Theorems~\ref{ct:main} and \ref{cta:main} give $b_p=0$ and $a_p=-4\mathfrak l_p/3$. The first identity follows by extracting degree six in \eqref{tr:parity}. For the second, $B_p(4)\ge4$ in \eqref{tri:rad} implies $A_*(y)-a_p,B_*(y)\in py\Zp\langle y\rangle$. Both $Z,t$ belong to $p^\nu\Zp[X]$. Thus the error from replacing the functions in either of the first two terms of \eqref{tr:exact} by their constant values has valuation at least $3\nu+r+\nu$. The product term has valuation at least $3r+6\nu$. Substitution proves \eqref{cta:leadinglaw}.
\end{proof}

\section{Two endpoints and a uniform expansion in the height}\label{fi:sec}
For a single step the transfer acts on an adjacent pair. To compare
a whole shifted interval at two heights we must also transport its
starting point. At shift zero this second factor acts trivially on the
initial column. Its derivatives need not vanish. Keeping both factors
is what lets the same estimate describe the holomorphic term and the
correction in the logarithmic solution.

Fix $p\ge5$. In this section the letter $X$ denotes a formal variable. Write
\[
 c=-27,\quad Q(x)=(2x+1)(9x(x+1)+3),\quad
 M_n(x)=L(x+n-1)\cdots L(x),\qquad M_0(x)=I.
\]
Thus the first column is $(U_n(x),U_{n-1}(x))^{\mathsf t}$. Put $A(n)=U_n(0)$ and $D(n)=U'_n(0)$ for $n\ge-1$. We use the transfer, cubic evaluation and coefficient bound of Theorems~\ref{tr:main}, \ref{cta:main}, \ref{ct:main} and estimate \eqref{tri:rad}. In particular, if
\[
 R(py)=e_1^{\mathsf t}T(y)=(1+(py)^3A_*(y),(py)^3 B_*(y)),\qquad
 R(z)=\sum_{i\ge0}R_i z^i ,
\]
then with $v=v_p$ extended by the minimum on vectors,
\begin{equation}\label{hi:bound}
 v(R_i)\ge B_p(i)-i,\qquad
 B_p(i)=\min_{j\ge i}(j-v_p(j!))\ge i-\frac{i}{p-1}.
\end{equation}
The $R_i$ are coefficients in the variable $py$, so integrality of the analytic transfer does not imply their integrality. Let $J=\operatorname{diag}(1,-1/c)$. Reflection and the determinant give $T(y)^{-1}e_1=JR(-py)^{\mathsf t}$, whence $R(z)JR(-z)^{\mathsf t}=1$. Since $R_0=(1,0)$, $R_1=R_2=0$ and $B_*(0)=0$, comparison through degree five gives
\[
 R_3=(a,0),\quad R_4=(0,\delta_p),\quad R_5=(\alpha,\beta),
 \qquad a=-4\mathfrak l_p/3 .
\]
In particular the first component of $R_4$ vanishes by the coefficient of $z^4$ in the reflection identity. Explicitly,
\[
 \delta_p=B_*'(0)/p,\qquad \alpha=p^{-2}[y^2]A_*,\qquad
 \beta=p^{-2}[y^2]B_*,\quad
 (\alpha_0,\beta_0)=p^\iota(\alpha,\beta),\quad \iota=\mathbf1_{\{p=5\}}.
\]

\subsection{Integral shifted matrices and their first reduction}

For a positive seed $m=p^\nu u$ with $p\nmid u$, and height $r\ge1$, put
\[
 k=r+\nu,\quad q=p^k,\quad P=p^{k-1},\quad
 s=\lfloor\log_p u\rfloor,\quad t=p^sX,\quad Z=u+t,\quad M=M_{Pu}(Pt).
\]
The parameter $k$ incorporates the initial zero digits. The substitution $qt=p^{r+\lfloor\log_p m\rfloor}X$ is the same one before or after their removal. Write $u=\sum_{i=0}^s d_i p^i$, with $1\le d_0,d_s<p$. For $s=0$ these designate the same digit.

\begin{lemma}\label{fi:block}
For $a'\ge0$ and $0\le d<p$ the matrix
\[
 B_{a',d}(Y)=M_{p^{a'}d}(p^{a'}Y)
\]
has entries in $\Zp[[Y]]$ and satisfies
\[
 B_{a',d}(Y)\equiv D_\chi^{a'} M_d(Y)D_\chi^{-a'}\pmod p,
 \qquad D_\chi=\operatorname{diag}(1,\chi),\quad\chi=(p/3).
\]
The matrix $M$ is integral as a series. Put $\sigma=\chi^{k-1}$ for every $s$. If $s\ge1$,
\begin{equation}\label{fi:column}
 M e_1\equiv
 \binom{A(d_0)}{\sigma A(d_0-1)}
 \left(\prod_{i=1}^{s-1}A(d_i)\right)U_{d_s}(X)\pmod p .
\end{equation}
\end{lemma}
\begin{proof}
Telescoping the one-step identity gives
\[
 M_{pn}(py)=T(n+y)M_n(y)T(y)^{-1}.
\]
The matrices $T,T^{-1}$ reduce to $D_\chi$ on the closed disc. This remains true after any of the affine substitutions with integral coefficients above, since the series are restricted. Start at $a'=0$, where every factor of $M_d$ has a unit denominator at the origin. The identity gives the assertion by induction at $n=p^{a'}d$, $y=p^{a'}Y$.

Put $y_i=\sum_{j=i+1}^{s}p^{j-i}d_j+p^{s-i}X$ for $0\le i\le s$. The order of multiplication is fixed by the following formula.
\begin{equation}\label{fi:product}
 M=\prod_{i=0}^s B_{k-1+i,d_i}(y_i)
 \qquad\text{with indices increasing from left to right}.
\end{equation}
Indeed $p^{k-1+i}y_i$ is the initial displacement plus the lengths of the blocks to the right. Each $y_i$ belongs to $p\Zp[X]$ except $y_s=X$, giving integrality. For $i<s$ a zero digit gives the identity, and a positive digit gives modulo $p$ a matrix with first column $(A(d_i),\chi^{k-1+i}A(d_i-1))^{\mathsf t}$ and second column zero, since $L(0)e_2=0$. The bottom digit is positive. Taking the first component at each subsequent step proves \eqref{fi:column}.
\end{proof}

\subsection{All orders and the loss at five}

The same telescoping identity at $n=Pu$, $y=Pt$ gives
\begin{align}
 U_{qu}(qt)&=R(qZ)MJR(-qt)^{\mathsf t}=\sum_{n\ge0}q^n C_n,\label{hi:exact}\\
 C_n&=\sum_{i+j=n}Z^i(-t)^j R_i M J R_j^{\mathsf t}.\label{hi:hom}
\end{align}
The lower-height matrix in this expansion is kept exact. A pair of total degree $n$ contributes at order at least $(k-1/(p-1))n$ by \eqref{hi:bound}, proving convergence in the coefficientwise supremum norm. Here $v_{\rm G}$ is the minimum of the valuations of all coefficients, with $v_{\rm G}(0)=+\infty$. In particular, the calculation allows products of the two endpoints, which first occur in degree six. In the notation
\[
 \mathcal P_j=(Z^j-t^j)M_{11},\qquad
 \mathcal R_j=Z^j M_{21}+(-1)^{j-3}t^j M_{12}/c
\]
we have
\[
 C_0=M_{11},\quad C_1=C_2=0,\quad C_3=a\mathcal P_3,\quad
 C_4=\delta_p\mathcal R_4,\quad C_5=\alpha\mathcal P_5+\beta\mathcal R_5.
\]
For example $2(R_6)_1=a^2$ by reflection. The diagonal part of $C_6$ is therefore $a^2(Z^3-t^3)^2M_{11}/2$, with cross term $-a^2Z^3t^3M_{11}$.

Define the errors and the scaled quintic residual by
\begin{align}
 E_3&=U_{qu}(qt)-U_{Pu}(Pt)-a q^3\mathcal P_3,\notag\\
 E_4&=E_3-\delta_p q^4\mathcal R_4,\qquad
 \mathcal F_{k,u}=p^\iota q^{-5}E_4.\label{fi:errors}
\end{align}
All constants in the subtractions are the actual $p$-adic values.

\begin{theorem}\label{fi:law}
The numbers $\delta_p,\alpha_0,\beta_0$ and the full series $\mathcal F_{k,u}$ are integral. For every $k\ge1$,
\begin{equation}\label{fi:lawformula}
 \mathcal F_{k,u}\equiv\alpha_0\mathcal P_5+\beta_0\mathcal R_5\pmod{p^k}.
\end{equation}
The unscaled error has order at least $5k-\iota$. At five the loss is necessary.
\end{theorem}
\begin{proof}
By $v_p(n!)\le(n-1)/(p-1)$ and rounding to integers, $B_p(6)\ge6-\iota$. Checking degrees five and four gives $B_p(5)\ge5-\iota$, $B_p(4)\ge4$. This proves the assertions on the constants. A pure endpoint of degree $n\ge6$ has order at least $(k-1)n+B_p(6)\ge6k-\iota$ after substitution. A product with both endpoints of positive degree has both orders at least $3k$, by the same bound for degrees $\ge3$. This proves the congruence. Sharpness at five follows from the next computation.
\end{proof}

\subsection{Recovery by four observations at a single seed}

At seed one the first four Taylor coefficients give a square linear system. Its determinant controls the precision with which the four contributions can be separated.

\begin{theorem}\label{fi:inverse}
Take $u=1$ and keep $k$ arbitrary, so $t=X$. Form the column $W$ of the coefficients in degrees $0,1,2,3$ of
\[
 (1+X)^3\big(U_q(qX)-U_P(PX)\big)/q^3.
\]
Let $\mathcal D$ have the same four coefficient rows in
$(1+X)^3(\mathcal P_3,\mathcal R_4,\mathcal P_5,\mathcal R_5)$.
Then $\mathcal D$ is invertible over $\Zp$ and
\[
 \mathcal D^{-1}W\equiv
 (a,\ q\delta_p,\ q^2\alpha,\ q^2\beta)^{\mathsf t}\pmod{p^{3k-\iota}}.
\]
In particular one recovers $a$ to $3k-\iota$ digits, $\delta_p$ to $2k-\iota$ digits, and both scaled quintic constants to $k$ digits. At five, $(\alpha_0,\beta_0)\equiv(2,3)\bmod 5$.
\end{theorem}
\begin{proof}
By Lemma~\ref{fi:block}, $M$ modulo $p$ is $L(X)$ conjugated by $\operatorname{diag}(1,\sigma)$. The four polynomials after multiplication by the denominator reduce to
\[
 ((1+X)^3-X^3)Q(X),\quad
 \sigma((1+X)^7+X^7),\quad
 ((1+X)^5-X^5)Q(X),\quad
 \sigma((1+X)^8-X^8).
\]
Consequently
\[
 \mathcal D\equiv
 \begin{pmatrix}
 3&1&3&1\\24&7&30&8\\81&21&132&28\\144&35&333&56
 \end{pmatrix}
 \operatorname{diag}(1,\sigma,1,\sigma)\pmod p .
\]
The integer matrix has determinant $-27$. Apply Theorem~\ref{fi:law} before division by $q^2/p^\iota$ and take the four coefficients. At $p=5$, $k=1$, the displayed matrix with $\sigma=1$ is exact since $M=L(X)$. Iterating the shifted recurrence through $n=5$ gives
\[
 W=(462,15177/2,36594,735519/64)^{\mathsf t},\qquad
 \mathcal D^{-1}W\equiv(4,5,10,15)^{\mathsf t}\pmod{25}.
\]
This gives the stated pair. In \eqref{fi:lawformula} the scalar at $u=1$ is $3\alpha_0+\chi^{k-1}\beta_0\bmod5$, nonzero for both signs. Thus $5k-1$ is attained at every height at five.
\end{proof}

\subsection{A precision bound for harmonic averages}

Dividing a sum by the length of its block can erase part of a congruence. We estimate the difference of two successive normalized sums before passing to the limit.

\begin{lemma}\label{fi:Y}
For any even positive integer $e$ with $p\nmid e$ define
\[
 S_{\ell,j}=\sum_{\substack{1\le n<p^j\\p\nmid n}} n^{-\ell},\qquad
 Y_{e,j}=\frac{S_{e,j}}{ep^j}\quad (j\ge1).
\]
Then $Y_{e,j}$ tends to a limit and the difference from the limit has valuation at least $2j-1$. If $p-1\nmid e$ the averages are integral, and otherwise their valuation is $-1$. For $e=4$ write $Y_j=Y_{4,j}$ and $\mathfrak l_{p,5}=\lim_jY_j$.
\end{lemma}
\begin{proof}
Grouping the $p$ lifts gives $S_{\ell,j+1}\equiv p S_{\ell,j}\bmod p^{j+1}$ for all positive $\ell$, since the first-order term has the extra factor $\sum_{r=0}^{p-1}r$ and $2j\ge j+1$. Hence $v_p(S_{\ell,j})\ge j-1$ and the claim about integrality or valuation follows by summing powers over the prime field. For odd $\ell$, replacing $n$ by $p^j-n$ and adding the result to the original sum cancels the constant terms of the expansion. Every remaining term has a factor $p^j$ times a sum of order at least $j-1$, giving $v_p(S_{\ell,j})\ge2j-1$. Finally
\[
 Y_{e,j+1}-Y_{e,j}
 =\frac{1}{ep^{j+1}}\sum_{a\ge1}(-1)^a\binom{a+e-1}{e-1}p^{ja}
 S_{e+a,j}\sum_{r=0}^{p-1}r^a .
\]
At $a=1$ use the odd bound and the factor $p$ in the last sum. At $a=2$ use that factor again, since $p\ge5$. Higher orders have valuation at least $3j-2\ge2j-1$. This proves convergence and the error bound.
\end{proof}

\section{Separating the fourth and fifth orders at the same digit}\label{fi:separate}

A valuation inferred from two consecutive degrees of the transfer may fail to be attained if both have the same cost and their residues cancel. We now treat this possibility for the fourth and fifth degrees together. This also gives a test when one of the three coefficients vanishes.

\subsection{The top digit never kills the full series}

For $0\le m<p$ put
\[
 \Delta_m(X)=\prod_{i=1}^m(X+i)^3,\qquad F_m(X)=\Delta_m(X)U_m(X).
\]
Thus $F_0=1,F_1=Q(X)$ and
\[
 F_{j+1}(X)=Q(X+j)F_j(X)-c(X+j)^6F_{j-1}(X).
\]
In particular $\deg F_m\le3m$.

\begin{lemma}\label{fi:top}
For each $0\le m<p$ the polynomial $F_m$ has nonzero reduction in $\mathbb F_p[X]$.
\end{lemma}
\begin{proof}
Work over $\mathbb F_p(X)$ and divide $F_m$ by $\prod_{i=0}^{m-1}Q(X+i)$ to obtain $H_m$. Then $H_0=H_1=1$ and
\[
 H_{m+1}=H_m+w(X+m)H_{m-1},\qquad w(y)=\frac{-cy^6}{Q(y-1)Q(y)}.
\]
The value at infinity is $w_0=1/12$ and $w(0)=0$. Write $w(X+m)=w_0+\rho X^{-t}+O(X^{-t-1})$ with $t\ge1$ and $\rho\ne0$ independent of $m$. For polynomials $h_0=h_1=1$, $h_{j+1}(w)=h_j(w)+wh_{j-1}(w)$ the recurrence gives
\[
 H_m=h_m(w_0)+\rho h_m'(w_0)X^{-t}+O(X^{-t-1}).
\]
The roots $u,v$ of $x^2-x-w$ are distinct at $w_0$ since $1+4w_0=4/3$. They are nonzero there, and $h_m(w)=(u^{m+1}-v^{m+1})/(u-v)$. For $m=p-1$ the numerator is $(u-v)^p$. For $m<p-1$ a zero at $w_0$ must be simple, since $(u/v)'=1/((u-v)v^2)$ and $p\nmid m+1$. Thus the two displayed coefficients cannot both vanish.
\end{proof}

\subsection{A joint independence certificate}

The recovery argument at a general one-digit seed requires a test for cancellation among three endpoint functions. After clearing denominators we can make the test in a bounded polynomial degree.

\begin{theorem}\label{fi:ind}
For $p\ge5$, $k\ge1$ and any one-digit seed $u=m\in[1,p-1]$, the three reductions $\mathcal P_5,\mathcal R_5,\mathcal R_4$ are linearly independent in $\mathbb F_p[[X]]$. A nonzero combination has a nonzero coefficient through degree $3m+5$.
\end{theorem}
\begin{proof}
Put $Y=X+m$, $f=F_m(X)$, $g=F_{m-1}(X)$ and $g_1=F_{m-1}(X+1)$. The first factor of $M_m(X)$ applied to $e_2$ gives
\[
 (M_m(X))_{12}=-cX^3U_{m-1}(X+1)/(X+1)^3 .
\]
By Lemma~\ref{fi:block}, multiplying by $\Delta_m$ and absorbing the common sign $\sigma$ on the last two columns gives the three polynomials
\begin{equation}\label{fi:polys}
 (Y^5-X^5)f,\qquad Y^8g-X^8g_1,\qquad Y^7g+X^7g_1.
\end{equation}
They have degree at most $3m+5$. Directly forming the coefficient matrix through that degree, the positive gcds of its three-row minors for $m=1,2,3,4$ are respectively
\[
                3,\quad1296,\quad78732,\quad30233088 .
\]
Their only prime divisors are two and three. This deals in particular with all of $p=5$.

Assume $p\ge7$, $4<m<p$, and suppose a relation with coefficients $a,b,r$ in the displayed order, not all zero. These are local indeterminates. In full the relation is
\begin{equation}\label{fi:joint}
 a(Y^5-X^5)f+(r+bY)Y^7g+(r-bX)X^7g_1=0.
\end{equation}
Set
\[
 C(y)=\begin{pmatrix}Q(y)&-cy^6\\1&0\end{pmatrix},\qquad
 H(X)=C(X+m-1)\cdots C(X)=
 \begin{pmatrix}f&-cX^6g_1\\ g&*\end{pmatrix}.
\]
The first column is nonzero at $X=0$, since all factors except $C(X)$ are invertible there. Its second column is divisible by $X^6$. Reducing \eqref{fi:joint} modulo $X^4$ and dividing by $Y^5$ gives $af+(r+bY)Y^2g\equiv0$. Consequently one can multiply $H$ by a scalar series $\lambda(X)$ so that
\[
 \lambda(X)H(X)\equiv
 \binom{(r+bY)Y^2}{-a}(1,0)\pmod{X^4}.
\]
If $a\ne0$, then $g(0)\ne0$ and $\lambda=-a/g$ works. If $a=0$, $g(0)\ne0$ would force the linear polynomial $r+bY$ to vanish identically. Thus $f(0)\ne0$ and we take $\lambda=(r+bY)Y^2/f$. We need only necessary identities, so no inversion of $\lambda$ is involved.

Apply the relation twice more, at $X-1$ and $X-2$. For reproducibility the entire elimination is as follows. Initialize
\[
 (u,v)=((r+bY)Y^2,-a),\qquad(A,B)=(1,0).
\]
At steps $j=1,2$, form
\[
 z=X-j,\quad w=Y-j,\quad l=AQ(z)+B,\quad V=-u+Q(w)v.
\]
Compute the polynomial
\begin{equation}\label{fi:shiftcert}
  a(w^5-z^5)cvl+(r+bw)wVl+(r-bz)z^7cvA.
\end{equation}
It must vanish modulo $X^4$. Update simultaneously to $(u,v)=(cw^6v,V)$, $(A,B)=(l,-cz^6 A)$.

To verify the rule, the identity $C(w)H(z)=H(z+1)C(z)$ gives
$\operatorname{adj}(C(w))H(z+1)C(z)=cw^6H(z)$.
Thus the rank-one representative acquires the two indicated updates, with the common scalar multiplier of $H$ also acquiring the factor $cw^6$. Up to that same multiplier, the entries $f(z),g(z),g_1(z)$ become $cw^6vl,Vl,cw^6v A$, respectively, since $cz^6$ is a unit. Substituting in \eqref{fi:joint} at $z$ and dividing by $w^6$, also a unit, gives \eqref{fi:shiftcert}.

Over the integers form the $8\times6$ matrix whose rows are powers $X^0,\ldots,X^3$ of \eqref{fi:shiftcert} for the first shift followed by those of the second. Its columns correspond to $a^2,ab,ar,b^2,br,r^2$ in that order. Every maximal minor must vanish modulo $p$ at the prescribed $m$, since a square of a nonzero coefficient is nonzero. Take the first seven increasing six-row subsets in lexicographic order. Remove all factors $m,m-1,m-2$ from each determinant, then its positive integer content. The resulting primitive polynomials $P_0,\ldots,P_6$ have degrees
\[
 17,\ 18,\ 18,\ 18,\ 18,\ 18,\ 19,
\]
and the respective removed contents are
\[
 2^7 3^{16},\quad2^6 3^{16},\quad 2^5 3^{16},\quad
 2^5 3^{15},\quad 2^4 3^{15},\quad 2^3 3^{15},\quad2^{11}3^{18}.
\]
The integer certificate is
\[
 \gcd_{1\le j\le6}\operatorname{Res}_m(P_0,P_j)=2^{58}3^{14}5^8 .
\]
These identities and the four short cases are computed directly by \texttt{correctcheck.py}. All deleted factors are units at the putative solution. A common zero of the primitive polynomials forces every indicated Sylvester determinant to vanish, even under degree drops. This contradicts $p\ge7$. Finally $\Delta_m(0)$ is a unit, proving the coefficient bound.
\end{proof}

\subsection{The sharp exponent with a possible tie}

Consider either $E_3$ or $E_4$. In the following result put $\delta=\delta_p$ for $E_3$ and $\delta=0$ for $E_4$, and write $E$ for the chosen error. Use $v(0)=+\infty$.
\begin{theorem}\label{fi:sharp}
Set
\[
 l=\min\{4k+v(\delta),\ 5k+v(\alpha),\ 5k+v(\beta)\}.
\]
If $l<6k-\iota$, then $v_{\rm G}(E)\ge l$ for every unit seed, with equality for every one-digit seed. Write
\[
 (r_0,a_0,b_0)=\overline{p^{-l}(q^4\delta,q^5\alpha,q^5\beta)},\qquad
 W(j)=j^4\big(\sigma r_0 A(j-1)+j(a_0A(j)+\sigma b_0A(j-1))\big).
\]
For $s\ge1$ the exact reduction is
\begin{equation}\label{fi:digits}
 p^{-l}E\equiv W(d_0)\left(\prod_{i=1}^{s-1}A(d_i)\right)U_{d_s}(X)\pmod p.
\end{equation}
With $g=\#\{0\le d<p:A(d)\not\equiv0\bmod p\}$ and $L=\#\{1\le d<p:W(d)\ne0\}$, the numbers of unit seeds of length $s+1$, $s\ge1$, attaining $l$ for the full series and for the scalar are respectively $L g^{s-1}(p-1)$ and $L g^{s-1}(g-1)$. At $s=0$ the corresponding counts are $p-1$ and $L$.
\end{theorem}
\begin{proof}
By Theorem~\ref{fi:law}, reduction after dividing by $p^l$ gives $r_0\mathcal R_4+a_0\mathcal P_5+b_0\mathcal R_5$, and at least one coefficient is nonzero. At $s=0$ use Theorem~\ref{fi:ind}. For $s\ge1$ all terms with a positive power of $t$ vanish modulo $p$ and \eqref{fi:column} proves \eqref{fi:digits}. The scalar at $s=0$ is $W(d_0)$ by direct evaluation. Lemma~\ref{fi:top} deals with the top digit for the series. For the scalar one must also remove all top digits with $A(d_s)\equiv0$, and $A(0)=1$. Multiplying independent numbers of choices gives the formulas.
\end{proof}

\section{The two exceptional primes}\label{eg:section}

The next calculation uses the scalar recurrence alone once the analytic bounds have been proved. The selection of the primes plays no role in the verification.

\subsection{Four scalar observations}

The two exceptional primes require one more digit of the quartic coefficient. Scalar evaluations also test the two contributions of the next weight.

\begin{proposition}[Scalar certificates at the two exceptional primes]\label{eg:hits}
At both primes $p$ in the following table, $\vp(\delta_p)=1$. The last three entries in each row are residues modulo $p$.
\[
\begin{array}{r|rrr}
p&\delta_p/p&\alpha&\beta\\ \hline
185641 &155087&2541&28915\\
1646149&395910&261911&1552390
\end{array}
\]
For each prime, the errors in \eqref{fi:errors} satisfy $v_{\rm G}(E_3)\ge4k+1$ and $v_{\rm G}(E_4)\ge5k$ for all $k\ge1$. Both equalities hold on the scalar at $u=1$.
\end{proposition}
\begin{proof}
For $p\ge7$, the coefficient estimate \eqref{hi:bound} gives
\[
 A_*(y)\equiv a+p^2\alpha y^2,\qquad
 B_*(y)\equiv p\delta_p y+p^2\beta y^2\pmod{p^3}
\]
in the restricted series ring. Indeed the linear coefficient of $A_*$ vanishes by reflection, $B_*(0)=0$, and for every $j\ge6$,
$j-\vp(j!)\ge j-(j-1)/6\ge 31/6$. The minimum over $j\ge5$ is at least five. This proves both integrality of $\alpha,\beta$ and disappearance of the higher terms, after allowing for the three powers of $p$ in the upper row.

For $1\le n\le4$ let
\[
 \Xi_n=\frac{A(pn)-A(n)}{(pn)^3}\pmod{p^3},\qquad
 \mathcal M_{n,\cdot}=\big(A(n),\, nA(n-1),\, n^2A(n),\, n^2A(n-1)\big).
\]
The exact transfer gives
\begin{equation}\label{eg:system}
 (\Xi_1,\Xi_2,\Xi_3,\Xi_4)^{\mathsf t}\equiv
      \mathcal M(a,p\delta_p,p^2\alpha,p^2\beta)^{\mathsf t}\pmod{p^3}.
\end{equation}
The determinant $2587464=2^3 3^5 11^3$ is a unit at each of the two primes. The method also works at $7$ and $13$. At $11$ one can use Theorem~\ref{fi:inverse}. Here are all the residues for the left side.
\[
\begin{array}{c|rr}
 &p=185641&p=1646149\\\hline
\Xi_1&1642985323574030&3533792318677822375\\
\Xi_2&2437684529592254&557224407445750928\\
\Xi_3&4570618578743645&2852884289069232248\\
\Xi_4&2702165687524559&1330460653792774597
\end{array}
\]
Their preimages have first entries $478920413194042$ and $3169109257048109863$ respectively. The last three entries are $p^2$ times the three entries in the theorem. Multiplication by $\mathcal M$ verifies the displayed solution without harmonic sums or division by a period.

For reproducibility, the computation of the four left-hand entries works as follows. Put $f_j=(j!)^3A(j)$. Start with $f_0=1,f_1=3$ and, for $1\le j<4p$, iterate modulo $p^{18}$ the integer recurrence
\[
 f_{j+1}=(2j+1)(9j(j+1)+3)f_j+27j^6 f_{j-1}.
\]
Keep also the product of $1,\ldots,j+1$ with each factor divisible by $p$ divided by $p$, reduced modulo $p^6$. At $j+1=np$ this product represents $(np)!/p^n$ because $4p<p^2$. Divide the representative of $f_{np}$ by $p^{3n}$, which is exact, then multiply by the reciprocal cube of the recorded product modulo $p^6$. This gives $A(np)$ to the required precision since $18-3n\ge6$. Finally subtract $A(n)$, divide exactly by $p^3$ and multiply by $n^{-3}$ modulo $p^3$. The program \texttt{edge\_hit.py} implements these steps, checks both primes and checks \eqref{eg:system} in both directions. All integer arithmetic in it has arbitrary precision.

The simultaneous lower bounds follow from Theorem~\ref{fi:sharp}. At $u=1$ we have $E_4(0)/p^{5k}\equiv3\alpha+\beta\bmod p$, nonzero in both rows by the displayed residues since $\chi=1$ in both cases. For $E_3$ let
\[
 D_k=\frac{A(p^k)-\big(1+a p^{3k}\big)A(p^{k-1})}{p^{4k+1}}.
\]
At $k=1$ its reduction is $\delta_p/p+3\alpha+\beta$, equal to $5984$ and $1087884$ respectively modulo $p$. For $k\ge2$ only the quartic coefficient survives, giving $(\delta_p/p)A(p^{k-1}-1)\equiv\delta_p/p\bmod p$ by Lemma~\ref{fi:block}. This proves sharpness.
\end{proof}

\subsection{All seeds and all heights}\label{ht:sec}

Vanishing of the fourth-order coefficient modulo $p$ can lead to very different behavior as the seed varies. We give all seeds with a second gain in precision at both exceptional primes, at every height. When the displayed lower bound is strict, the test asserts at least one further digit of agreement. Determining the full order in that case would require examining higher digits. No conjectural evaluation of a higher coefficient enters the result.

For the two primes of Proposition~\ref{eg:hits} let $\rho=\delta_p/p$, $\mathcal H=E_3/p^{4k+1}$ and $\mathcal F=E_4/p^{5k}$. In what follows $p\nmid u$ and $\chi=1$.

\begin{theorem}[All seeds and all heights]\label{ht:main}
For $p=1646149$, every $u\ge1$ prime to $p$ and every $k\ge1$ satisfy
\begin{align*}
 v_p(E_3(0))=v_{\rm G}(E_3)&=4k+1,\\
 v_p(E_4(0))=v_{\rm G}(E_4)&=5k.
\end{align*}
For $p=185641$ let $\mathcal Z=\{9460,176180\}$ and use the sets $\mathcal B$ in the table. The listed derivatives correspond to the two entries of $\mathcal B$ in order.
\[
\begin{array}{l|rr|rr}
 \text{test}&\multicolumn{2}{c|}{\mathcal B}&
 \multicolumn{2}{c}{\text{derivatives for }s=0}\\ \hline
 \mathcal H,\ k=1 &19075&36639&39596&42252\\
 \mathcal H,\ k\ge2 &9461&176181&120100&176200\\
 \mathcal F,\ k\ge1 &37525&157837&114507&140931
\end{array}
\]
For $s=\lfloor\log_p u\rfloor\ge1$, the corresponding normalized series has Gauss valuation zero if and only if
\[
 d_0\notin\mathcal B,\qquad d_i\notin\mathcal Z\quad(1\le i<s).
\]
Its constant is a unit if and only if in addition $d_s\notin\mathcal Z$. Thus the numbers attaining the indicated lower bounds for the series and for the scalar are, respectively,
\begin{equation}\label{ht:counts}
 (p-3)(p-1)(p-2)^{s-1},\qquad
 (p-3)^2(p-2)^{s-1}.
\end{equation}
For $s=0$, the entire series always attains the bound. Its scalar attains it precisely off $\mathcal B$. All statements apply to an arbitrary $m=p^\nu u$ upon putting $k=r+\nu$.
\end{theorem}

\begin{proof}
Theorem~\ref{fi:law} gives the two integral series and
\[
 \mathcal H=\rho\mathcal R_4+p^{k-1}\mathcal F,\qquad
 \mathcal F\equiv\alpha\mathcal P_5+\beta\mathcal R_5\pmod p .
\]
Thus even after division by the extra prime, the quintic term can be discarded only when $k>1$ in the first formula modulo $p$. Put $T_j=\alpha A(j)+\beta A(j-1)$. For $s\ge1$, $t$ vanishes modulo $p$. By Theorem~\ref{fi:sharp} the reductions for $\mathcal H,\mathcal F$ are respectively
\[
 W(d_0)\left(\prod_{i=1}^{s-1}A(d_i)\right)U_{d_s}(X),
 \qquad
 W(j)=
 \begin{cases}
 j^4(\rho A(j-1)+\mathbf1_{k=1}jT_j)&(\mathcal H),\\
 j^5T_j&(\mathcal F).
 \end{cases}
\]
The top series is nonzero by Lemma~\ref{fi:top}. At $s=0$, $W(j)$ still gives the scalar. For its first derivative replace $j$ in the powers by $j+X$ and $A(j),A(j-1)$ by $U_j(X),U_{j-1}(X)$. The other terms contain $X^4$ or $X^5$. If $W(j)=0$ the derivative at zero for the two tests is accordingly
\[
 j^4\left(\rho D(j-1)+\mathbf1_{k=1}(T_j+jT'_j)\right),
 \qquad j^5T'_j,\qquad T'_j=\alpha D(j)+\beta D(j-1).
\]

Here are details for reproducing all finite parts. In addition to the four scalar seeds of Section~\ref{eg:section}, the program \texttt{witness.py} uses Theorem~\ref{fi:inverse} at $k=1$. It obtains the same four entries by solving the shifted system at the single seed $1$. Its determinant is $-27$. In \texttt{exception.py} use the three residues of Proposition~\ref{eg:hits}. Start from
$(A(-1),A(0),D(-1),D(0))=(0,1,0,0)$ and iterate for $j=1,\ldots,p-1$, $n=j-1$, with $Q(n)=(2n+1)(9n(n+1)+3)$,
\begin{align*}
 A(j)&=j^{-3}(Q(n)A(n)+27n^3A(n-1)),\\
 D(j)&=j^{-3}\big(Q(n)D(n)+27n^3D(n-1)\\
     &\hspace{19mm}+(54n(n+1)+15)A(n)+81n^2A(n-1)\big)-3A(j)/j .
\end{align*}
These are the recurrence and its derivative in the prime field. Every denominator is a unit. The inverse list starts with $I_1=1$ and uses
$I_j=-\lfloor p/j\rfloor I_{p\bmod j}$ for $2\le j<p$. Testing $A(j)$ and each $W(j)$ for zero gives the sets displayed at $185641$ and four empty sets at $1646149$. The derivative check at each exceptional single digit is nonzero. This proves the assertions including the one-digit boundary. Multiplying the independent numbers of choices proves \eqref{ht:counts}.
\end{proof}

\begin{example}[Dependence on height]
At $185641$ the unit seed $u=p+9461$ has top digit $1$ and no interior digits. Its error $E_3$ has valuation exactly five for $k=1$ and at least $4k+2$ for $k\ge2$, both as a scalar and a series. Replacing $9461$ by $19075$ reverses which heights gain the extra digit. For $u=9461$ alone at $k\ge2$, the scalar gains that digit and the full series does not. The derivative $120100$ witnesses this distinction.
\end{example}

\subsection{A length scale for the extra gain}
Among unit seeds of length $s+1\ge2$ at $185641$, the exact proportion gaining at least one more digit beyond the respective bounds is
\[
 1-\left(1-\frac2{p-1}\right)^{a_*}
   \left(1-\frac2p\right)^{s-1},
 \qquad
 a_*=1\ \text{for the series},\qquad a_*=2\ \text{for the scalar}.
\]
At $1646149$ the proportion is identically zero. At $185641$ the smallest $s$ giving at least one half is $64338$ for the series and $64337$ for the scalar. The exact comparison in \texttt{correctcheck.py} tests
\[
 2(p-3)^{a_*}(p-2)^{s-1}\le(p-1)^{a_*}p^{s-1}
\]
at the relevant $s$ and at its predecessor. Monotonicity then proves the thresholds.

\section{Unit residues of the corrected towers}\label{ht:uniform}

The digit test determines where the residual has the predicted valuation. We now determine how its unit part is distributed on these seeds. For any finite set of heights the joint law of the corrected series becomes asymptotically invariant under simultaneous multiplication by a unit. Independence of the different coordinates would be a stronger assertion.

Write $\mathcal G=\{0\le j<p:A(j)\not\equiv0\bmod p\}$. Let the interior digits $d_1,\ldots,d_{s-1}$ be independent and uniform on a fixed alphabet $\mathcal A\subseteq\{0,\ldots,p-1\}$ containing $0$ and a positive digit $d$. Give the two endpoint digits any joint distribution on $\{1,\ldots,p-1\}^2$, independent of the interior. This includes fixed endpoints. Put $g_*=|\mathcal A|$.

For each $k\ge1$ we allow as observations the matrix $M$ of \eqref{fi:product} itself and any series of the form
\begin{equation}\label{ht:functional}
 \sum_{a,b=1}^2 P_{ab}(u,t) M_{ab},
 \qquad P_{ab}\in\Zp\langle u,t\rangle .
\end{equation}
The functions may depend on $p,k,s$ and the chosen precision, but the dependence on the seed at this length goes through the two indicated arguments and $M$. Any selection of Taylor coefficients, including the constant term, is also allowed. For instance whenever the inequality of Theorem~\ref{fi:sharp} holds, $p^{-l}E$ is of this form by \eqref{hi:hom}. Indeed each term has integral coefficients after scaling, linear dependence on $M$, and the valuations of the coefficients tend uniformly to infinity with degree. In particular $\mathcal H,\mathcal F$ are both admissible at the two exceptional primes.

\begin{theorem}[Uniform residues under common scaling]\label{ht:mix}
Assume that $A(d)$ generates $(\Z/p^2\Z)^\times$. Let $\mathcal V$ be any finite tuple of the observations just described, possibly at different heights, reduced modulo $p^h$, $h\ge1$. Let $V$ be an independent uniform unit modulo $p^h$. Put
\[
 N=(p-1)p^{h-1},\qquad J_*=\left\lfloor\frac{s-1}{2h-1}\right\rfloor .
\]
For $s\ge1$ the total variation distance of the two laws satisfies
\begin{equation}\label{ht:rate}
 d_{\rm TV}(\mathcal V,V\mathcal V)
 \le \frac{N-1}{2}
 \left(1-\frac{2}{g_*^{2h-1}}\big(1-\cos(\pi/N)\big)\right)^{J_*}.
\end{equation}
In particular a scalar observation that is always a unit tends to the uniform distribution on $(\Z/p^h\Z)^\times$, exponentially in $s$ for fixed $p,h$. The bound is independent of the heights, the number of observations and the choice of endpoint law. For each fixed $p$ it tends to zero even if $1\le h\le(1/4-\varepsilon)\log_p s$ with fixed $0<\varepsilon<1/4$.
\end{theorem}
\begin{proof}
First note that the scalar transfer gives
\[
 A(p^{j+1}d)-A(p^j d)\in p^{3(j+1)}\Zp .
\]
This follows by applying the first row at $p^j d$ and using the integral adjacent column. Thus $a_h=A(p^h d)\bmod p^h$ coincides with $A(p^j d)\bmod p^h$ for every $j\ge h$, and is represented by an integer congruent to $A(d)$ modulo $p^2$. It generates the group of units modulo $p^h$. Indeed its order modulo $p$ is $p-1$ and its $(p-1)$st power is one plus $p$ times a unit. Raising an element of $1+p\Zp$ different from one to the $p$th power increases the order of its difference from one by exactly one, by the binomial formula.

Suppose that an interior position $i$ is surrounded on both sides by $h-1$ zero digits among the interior digits. Thus $h\le i\le s-h$. Compare the two seeds with the central digit $0$ or $d$, leaving all the other digits fixed. Modulo $p^h$ this change multiplies $M$ by $a_h$. To see this, in the ordered product \eqref{fi:product} all factors to the right are unchanged. For each nonzero digit $j<i$ we have $i-j\ge h$, so the change of $y_j$ is a multiple of $p^h$. These arguments lie in $p\Zp[X]$. Integral power series at congruent such arguments are congruent, and zero digits always give the identity. Hence the whole left product is unchanged at this precision. The rightmost nonidentity candidate of that left product, at the nearest positive $j<i$, has $y_j\equiv0\bmod p^h$ because all intermediate digits are zero and $s-j\ge h$. Such a $j$ exists as $d_0>0$. The second column of $B_{k-1+j,d_j}(0)$ vanishes exactly by the initial step $L(0)e_2=0$. Therefore the entire left product has zero second column modulo $p^h$. At the center $y_i\equiv0\bmod p^h$ as well. Replacing the identity by $B_{k-1+i,d}(0)$ consequently multiplies the left product by its upper left entry $A(p^{k-1+i}d)\equiv a_h\bmod p^h$. This proves the assertion for matrices. Since the seed changes by $p^i d$ and $i\ge h$, the series $P_{ab}$ remain unchanged modulo $p^h$. The same multiplier works for the entire tuple.

Partition the interior from the bottom into $J_*$ disjoint intervals of length $2h-1$, ignoring leftover positions. In each interval retain only the information whether it is one of the two strings just described, all zeros or a central $d$ surrounded by zeros. If it is neither, reveal the whole interval. Also reveal the endpoints and leftover digits. The number $J$ of intervals left with two choices has binomial distribution with parameters $J_*,2/g_*^{2h-1}$. Conditionally on all revealed data the remaining choices are independent fair bits. By the previous paragraph the tuple equals a fixed tuple multiplied by $a_h^B$ with $B$ binomial of parameters $J,1/2$.

On the cyclic group of order $N$ the nonconstant Fourier coefficients of this exponent distribution are $((1+\exp(2\pi i l/N))/2)^J$, $1\le l<N$, with moduli at most $\cos(\pi/N)^J$. Fourier inversion and the triangle inequality bound the total variation distance from uniform by $(N-1)\cos(\pi/N)^J/2$. Multiplication into a fixed tuple cannot increase this distance, even when the tuple has a stabilizer. Conditional multiplication by a separate uniform unit gives exactly the orbit average. Averaging over the revealed data proves \eqref{ht:rate}. Although entire series are allowed, their laws have finite support at each length and precision, so the same argument applies.

For the final assertion, $1-\cos(\pi/N)\ge 2/N^2$ and $g_*\le p$. For $s\ge4h$ the upper bound is at most
\[
 p^h\exp\left(-\frac{s}{h\,p^{4h}}\right).
\]
Under the stated restriction $s/p^{4h}\ge s^{4\varepsilon}$. This dominates the prefactor after division by $h$ in the exponent.
\end{proof}

\begin{corollary}\label{ht:uniformhits}
Choose a unit seed uniformly at length $s+1$. At either exceptional prime and every $k$, condition on the scalar $E_3(0)$ having order $4k+1$. Then $\mathcal H(0)\bmod p^h$ tends to the uniform distribution on units with the bound \eqref{ht:rate} for $g_*=|\mathcal G|$. The corresponding assertion holds for $\mathcal F(0)$ conditioned on $v_p(E_4(0))=5k$. One may also condition on both equalities together. At $1646149$ no conditioning is needed.
\end{corollary}
\begin{proof}
By Theorem~\ref{ht:main} the indicated conditions simply restrict the endpoint sets and require each interior digit to be in $\mathcal G$. The surviving interior digits are still independent and uniform there. The following primitive-root certificates supply an allowed $d$. The column headed $q$ lists the distinct prime divisors of $p-1$, and the test residues are $A(d)^{(p-1)/q}\bmod p$ in that order.
\[
\begin{array}{r|rr|l|r}
p&d&A(d)&q&(A(d)^{p-1}-1)/p\bmod p\\\hline
185641&5&57753&2,3,5,7,13,17&32141\\
1646149&3&309&2,3,7,19597&1267951
\end{array}
\]
The respective test residues are
\[
 (185640,165602,185620,96508,105064,62469),\quad
 (1646148,1423889,929402,1073230).
\]
None equals one. Both final quotients are nonzero. These checks are included in \texttt{correctcheck.py}. Theorem~\ref{ht:mix} now applies to either coordinate or to a joint tuple under the common conditioning.
\end{proof}

\subsection{Four digits suffice for a small error modulo the prime}

For the first residue the digit product gives a stronger estimate than the two-pattern argument. The improvement can be certified with integer arithmetic.

\begin{corollary}\label{ht:fast}
Take either scalar and any of the corresponding conditionings of Corollary~\ref{ht:uniformhits}. For $s\ge3$, its normalized reduction modulo $p$ has total variation distance from uniform on $\mathbb F_p^\times$ at most
\[
 \tfrac12 D_p^{(s-1)/4},
 \qquad D_p=\frac{(p-1)C_p-g^4}{g^4},
 \qquad g=|\mathcal G|,
\]
where
\[
\begin{array}{r|r|r|r}
p&g&C_p&(p-1)C_p-g^4\\ \hline
185641&185639&6397494862282541&12645771386812199\\
1646149&1646149&4460753431850015099&8909213055530088251
\end{array}
\]
At length four the distances are respectively below $0.00164$ and $0.00056$.
\end{corollary}
\begin{proof}
Set $n=p-1$. Use the primitive root $a=A(d)\bmod p$ from the preceding proof. Let $c_j$ count the digits $i\in\mathcal G$ with $A(i)=a^j\bmod p$, indexed by $j\in\Z/n\Z$. The distribution $\mu(j)=c_j/g$ is the exponent law for one interior digit. By \eqref{fi:digits} the scalar exponent is the sum of $s-1$ such independent exponents and an independent endpoint term. Convolution by this last law cannot increase distance to uniform.

Write $\widehat\mu(l)=\sum_j\mu(j)\exp(2\pi i jl/n)$. Cauchy--Schwarz followed by Parseval gives the bound
\[
 \frac12\left(\sum_{l\ne0}|\widehat\mu(l)|^{2(s-1)}\right)^{1/2}
 \le \frac12\left(\sum_{l\ne0}|\widehat\mu(l)|^4\right)^{(s-1)/4}.
\]
The inequality uses monotonicity of the unnormalized sequence norms since $2(s-1)\ge4$. A second application of Parseval, this time to $\mu*\mu$, identifies the last sum inside parentheses with $D_p$, where
\[
 C_p=\sum_{j\bmod n}\left(\sum_{i\bmod n}c_i c_{j-i}\right)^2.
\]
To reproduce the table, tally the nonzero values by the scalar recurrence in the proof of Theorem~\ref{ht:main}. Read their counts in successive powers of $a$. Square $\sum_{0\le j<n} c_j z^j$ over the integers and reduce modulo $z^n-1$. Sum the squares of the resulting coefficients. The program \texttt{correctmix.py} performs this calculation and verifies both decimal bounds by squaring and clearing denominators.
\end{proof}

\section{An exact weight-four integral for the fourth-order coefficient}\label{pe:sec}

Work at $p\ge5$. Write $\xi^2-\xi+1=0$, $s_\xi=1-2\xi$, $\chi=(p/3)$ and $\omega=\xi^2$. All integrals here are Coleman integrals with $\log p=0$. In one variable let
\[
 R=\log x,\quad S=\log(1-x),\quad T=\log(1-2x),\quad
 W=R+S,\quad r=x(1-x).
\]
Use the functions
\[
 \mathcal L_j(r)=\sum_{n\ge1}\binom{2n}n\frac{r^n}{n^j},
 \quad H(x)=\sum_{n\ge1}\frac{H_n x^n}{n^2}
  =\operatorname{Li}_3(x)+\operatorname{Li}_{1,2}(x).
\]
The multiple polylogarithm has increasing indices and the argument raised to the last index. In particular $d\operatorname{Li}_{1,2}(x)=S^2dR/2$. The central sum uses the sheet at $x=0$ and the continuation in Section~\ref{ct:coleman}. We write $\Delta f=f(\xi)-f(\xi^{-1})$. Both endpoints have $r=1$.

\begin{theorem}\label{pe:main}
Let $\delta_p=B_*'(0)/p$ be the coefficient of Section~\ref{fi:sec}. Put
\begin{equation}\label{pe:int}
 I=\int_{\xi^{-1}}^\xi
 \left(\frac{(5S-6T)W^2}{8}\,d(R-S)
      -\frac58\mathcal L_3(r)\,dW+3H(x)\,dR\right).
\end{equation}
Then
\[
 {\displaystyle\quad
 \delta_p=\frac{s_\xi}{2}\,(\chi-p^{-4})I .\quad}
\]
For $p\ge7$ the identity
\begin{equation}\label{pe:goal}
 3\delta_p=\lim_{h\to\infty}\chi^{h-1}
   \sum_{\substack{1\le j\le\lfloor p^h/3\rfloor\\p\nmid j}}j^{-4}
\end{equation}
is equivalent to $I=16\operatorname{Li}_4(\xi)$.
\end{theorem}

The proof uses the full triangle of nonnegative summation indices. Its two continuations at a single point give the difference of moments that detects the fourth coefficient. Some individual moments have logarithmic singularities. Their differences must be formed before evaluating at the point.

\subsection{The unrestricted triangle and its first four coefficients}

Use a formal variable $X$ and set
\[
 V(X;i,j)=\binom Xi^2\binom Xj\binom{X-i}j\binom{X+j-i}{j-i},
 \qquad J_{ij}=\frac X{X+j-i},\quad J_{ii}=1 .
\]
Write
\[
 (F,G)=\sum_{0\le i\le j} V(X;i,j)(1,J_{ij})u^i v^j
           =\sum_{m\ge0}X^m(F_m,G_m).
\]
In subscripts $s,t$ denote the logarithmic derivatives in $u,v$, respectively. These series converge coefficientwise for $|u|,|v|<1$. In the four degrees needed this also follows from the harmonic expressions below. They obey
\begin{align}
 G_t-G_s&=X(F-G),\label{pe:pde}\\
 (1-u^{-1})F_{ss}+F_{st}
  &=G_{ss}+G_{st}+X(2F_s+F_t-2G_s-G_t)-X^2(F-G),\notag\\
 (1-v^{-1})F_{tt}+F_{st}
  &=-G_{tt}/v+X(2F_t+F_s)-X^2F .\notag
\end{align}
Indeed $(j-i)J_{ij}=X(1-J_{ij})$ gives the first equation. For the other two, the factorial ratios used in Section~\ref{tr:sec} give
\begin{align*}
 u^{-1}F_{ss}&=(X-\partial_s)(X-\partial_s-\partial_t)(F-G),\\
 v^{-1}(F-G)_{tt}&=(X-\partial_t)(X-\partial_s-\partial_t)F .
\end{align*}
Expand the operators and move the pure second terms to the left. The origin and diagonal boundary terms vanish due to $i^2$ and $1-J_{ii}$. There is no upper boundary.

Put $C_n=\binom{2n}n$, $\ell(y)=-\log(1-y)$, and
\[
 m_{ij}=\frac{(i+j-1)!}{i!j!\,ij},\qquad
 h_{ij}=H_{i-1}+H_{j-1}+H_{i+j-1}.
\]
Then $F_0=G_0=1$, $F_1=G_1=G_2=0$, $F_2=\operatorname{Li}_2(v)$. For $1\le i\le j$ the coefficients of $u^iv^j$ are
\[
\begin{array}{c|cc}
 & F &G\\\hline
 [X^3]&-m_{ij}&-\mathbf1_{i=j}m_{ij}\\
 {[X^4]}&m_{ij}(h_{ij}-H_{j-i})
    &m_{ij}\begin{cases}h_{ii}&i=j,\\-1/(j-i)&i<j.\end{cases}
\end{array}
\]
One obtains this by pulling out the three initial $X$ factors and differentiating the remaining products. On the axis $i=0$ the summand for $j>0$ is
\[
 \frac{X^2}{j^2}
 \prod_{n=1}^{j-1}(1-X/n)^2
 \prod_{n=1}^j(1+X/n)
\]
for $F$ and is multiplied by $J_{0j}$ for $G$. Thus axis terms through degree four are one-variable polylogarithms, independent of the sheet throughout.

We will use the diagonal $u=v=z$ of the double cover
\[
 uv=x(1-x),\qquad b=v/(1-x)=x/u .
\]
On the diagonal $z=b/(1+b^2)$, $x=b^2/(1+b^2)$ and the two sheets correspond to $b$ and $1/b$. Above $z=1$ one has $x=b$, equal to $\xi$ or $\xi^{-1}$. A sheet-independent term means the pullback of a Coleman function of $z$, including its logarithmic expansion at a puncture. Its difference is zero, even when it has no ordinary value there.

\subsection{The distance weight and both endpoints}

The symmetric part with weight $h_{ij}$ summed over the full square $i,j\ge1$ is sheet-independent on the diagonal. Here are details. Put $C=\ell(u+v)$ and $L_u=\ell(u),L_v=\ell(v)$. Its mixed logarithmic derivative is, up to terms on the axes,
\begin{equation}\label{pe:square}
 \frac32 C^2-C(L_u+L_v).
\end{equation}
Indeed the $H_{i+j-1}$ term gives $C^2/2$ before removal of the axes. Summing the term with $H_{i-1}$ first over $j$ gives
$\big(\ell(u/(1-v))^2-L_u^2\big)/2$, and the other term is obtained by interchange. The pure second derivatives of the full sum are obtained by differentiating the mixed derivative in one variable and integrating in the other. They are logarithms and dilogarithms of rational arguments on the base. For instance one integrates in $v$ the product of $1/v$ with a rational linear combination of $1,L_u,L_v,C$, with poles in $v$ at $0,1,1-u$. Partial fractions and the substitution $1-v/(1-u)$ reduce these integrals to products of logs and dilogarithms. Setting $u=v=z$ and integrating twice in $\log z$ proves the assertion, with the primitive at zero fixed by the series.

Define
\[
 D_0(r)=\sum_{n\ge1}\frac{C_n r^n}{2n^3}(2H_{n-1}+H_{2n-1}),\qquad
 D(u,v)=\sum_{1\le i<j}m_{ij}H_{j-i}u^iv^j .
\]
By symmetry the only sheet-dependent contribution to $F_4(z,z)$ is
$D_0(z^2)/2-D(z,z)$. The analogous contribution to $F_3(z,z)$ is $-\mathcal L_3(z^2)/4$. Indeed the full square with weight $m_{ij}$ has mixed derivative $C-L_u-L_v$, so the same argument applies to it. Passing to the closed triangle adds half the diagonal with $m_{nn}=C_n/(2n^3)$, and the cubic term carries a minus sign. The latter has the same value on the two sheets by inversion at the sixth roots.

For the central part,
\[
 \sum_{n\ge1}C_n H_n r^n=\frac{2(S-T)}{1-2x},
 \qquad
 \sum_{n\ge1}C_n H_{2n} r^n=\frac{S-2T}{1-2x}.
\]
These identities follow by applying $(1-4r)r\,d/dr-2r$ to both sides. For $H_n$ the coefficient at $r^n$ is $C_n$, and for $H_{2n}$ it is $n C_n((2n-1)^{-1}+(2n)^{-1})$. The constant terms vanish. Since $dW/(1-2x)=d(R-S)$, integration three times, followed by integration by parts with $W=0$ at both endpoints, gives
\begin{equation}\label{pe:central}
 \tfrac12\Delta D_0=
 \int_{\xi^{-1}}^\xi
 \left(\frac{(5S-6T)W^2}8\,d(R-S)
             -\frac58\mathcal L_3\,dW\right).
\end{equation}

\begin{lemma}\label{pe:distance}
The distance contribution has the exact difference
\[
                 \Delta D(z,z)=-3\int_{\xi^{-1}}^\xi H(x)\,dR .
\]
In particular the regularized difference of $F_4$ at the two points is $I$.
\end{lemma}

\begin{proof}
For $k>0$ the part of the mixed derivative of the unweighted sum with $j-i=k$ is $(b^k-v^k)/k$. Indeed
\[
 1-u-v=(1-x)(1-u/(1-x))(1-b),
\]
and one takes the part of $C-L_u-L_v$ with that difference. For a term $v^k r^n$, undoing the mixed derivative divides by $n(n+k)=ij$. Use $1/(n(n+k))=(1/n-1/(n+k))/k$. Integration of the two terms gives, for $u=v=z$,
\begin{align*}
 D(z,z)=\int_0^x\Big(&H(z/(1-y))-H(z)\\
                  &-H(y/z)+H(y(1-y)/z)\Big)\,d\log(y(1-y)).
\end{align*}
Here the integration at small $z$ is the power series primitive with the apparent pole at $y=0$ removed. Write $H_4(t)=\int_0^t H(v)d\log v$.

In the first two terms substitute $l=1/(1-y)$, and in the third use $t=y/z$. The differentials become $d\log(1-l)-2d\log l$ and $d\log t+d\log(1-zt)$, respectively. The fourth term integrates to $H_4(z)$. Thus, putting $L=(1-x)^{-1}$ and using $zL=b$, we obtain
\begin{align}
 D(z,z)={}&-3H_4(b)+3H_4(z)+2H(z)\log L
             +P(z,L)-P(z,1)+Q(z,b),\label{pe:dform}\\
 P(z,L)={}&\sum_{n\ge1}\frac{H_n z^n}{n^2}\sum_{i=1}^n\frac{L^i}{i},\notag\\
 Q(z,b)={}&\sum_{1\le n<m}\frac{H_n}{n^2}\frac{z^{m-n}b^m}{m}.\notag
\end{align}
For the sign of $P$, use $(l^n-1)d\log(1-l)=(1+\cdots+l^{n-1})dl$. All expressions converge as series in a punctured neighborhood of the initial point.

We detail the continuation used in taking $z=1$. For a tuple $\mathbf a$ write $\operatorname{Li}_{\mathbf a,1}(U,V)$ for the two-variable function with $U$ raised to the last index $n$ of $\mathbf a$ and $V$ raised to the larger index $m$. In both of the following sums $\mathbf a$ ranges over $(3)$ and $(1,2)$. Splitting the two nested summation ranges gives
\[
 P(z,L)=H(z)\ell(L)-\sum_{\mathbf a}\operatorname{Li}_{\mathbf a,1}(z,L),
 \qquad
 Q(z,b)=\sum_{\mathbf a}\operatorname{Li}_{\mathbf a,1}(1/z,zb).
\]
In the first identity the difference removes the singular tail at $L=1$. In the second, each summand uses $z^{m-n}b^m$, so there is no pole at $z=0$. Here we use Besser and Furusho \cite[Sections 4--6]{BF}, with their increasing-index convention. Here is a local verification of the pullbacks, using the tangential restriction convention of that paper. Let $Z(U,V)$ denote the sum of the two functions with the appended index. For $P$ we only need its difference from the value at $L=1$. The ordinary derivative of $H(z)\ell(L)-Z(z,L)$ in $L$ is
\[
       \frac{H(z)-H(zL)}{1-L}.
\]
The singularity at one is removable. Integration from one to $L$ recovers the finite inner polynomials minus their values at one by termwise integration when $z$ is small and $L$ near one. This pins down the pullback up to the single term depending on $z$ alone, which is subtracted in \eqref{pe:dform}.

For $Q$, use crossing coordinates $t=1/U$, $w=UV$, $V=tw$. The pulled-back equation is
\[
       \partial_w Z(1/t,tw)=t H(w)/(1-tw).
\]
The restriction at $w=0$ is zero by the vanishing on the strict transform of $V=0$ \cite[Lemma 6.2]{BF} and compatibility of the two restrictions at the crossing. Integrating in $w$ from zero leaves no undetermined function of $t$, including logarithmic terms. Expanding the denominator gives
$\sum_{m>n\ge1}H_n t^{m-n}w^m/(n^2m)$. Substitution of $t=z,w=b$ gives precisely the required initial series. This argument fixes the constants even though two different residue discs are involved.

At the other end the two pullbacks have local coordinates
$(U,V)=(z,L)$ and $(1/z,zb)$. Both approach $(1,b)$ and
$b,1-b$ are units because $b^2-b+1=0$ at $z=1$. The two normal
parameters $U-1$ differ by the unit $-1/z$. To compare the
tangential restrictions it therefore matters that the specialized
value is independent of this parameter. For each $\mathbf a$
the last index of $\mathbf a$ exceeds one. The specialization theorem \cite[Lemma 6.3]{BF} gives along $U=1$ the specialization
\[
 \operatorname{Li}_{\mathbf a,1}(U,V)
 \ \longmapsto\ \operatorname{Li}_{\mathbf a,1}(V)
\]
independent of the normal coordinate, for $V\ne0,1,\infty$ in reduction. This is the restriction to their divisor $D_2$ and uses no admissibility of the appended single index. The two restrictions consequently cancel in the difference of
the pullbacks. Moreover $\log L=\ell(L)=0$ there, and $H(z)$ has a finite value there by its differential. All terms in $z$ alone disappear upon subtraction. The term $-3H_4(b)$ gives the stated difference.
\end{proof}

\subsection{The mixed Hessians and removal of singular parts}

We now check that the differences of all derivatives used in the digit operator have ordinary Taylor expansions at $(u,v)=(1,1)$. We need the derivatives of total order at least two for $F_4,G_4$, and at least one for $F_3,G_3$. At the lower orders the differences vanish. The following computations on the double cover specify the mixed jets by ordinary differentiation before restricting to $u=v=z$. In a neighborhood of the two endpoints $x$ is an analytic function of $uv$ by the implicit function theorem.

Put $c_0=\ell(x)$, $a=u/(1-x)$, $b=v/(1-x)$ as before and $Z=\operatorname{Li}_2(x)$. A prime on a function of $r$ denotes $r\,d/dr$. A subscript $m,st$ is the mixed logarithmic derivative of the coefficient of $X^m$. Directly from the cubic terms,
\begin{equation}\label{pe:third}
 F_{3,st}=\log(1-x-v)-\log(1-v),\quad
 G_3=-\tfrac12\mathcal L_3(r)+\operatorname{Li}_3(v).
\end{equation}
Indeed the weak part $j\ge i$ of $C-L_u-L_v$ is $c_0+\ell(b)-L_v$. Hence
\[
 \Delta F_{3,st}=\Delta G_{3,st}=0,\qquad
 \Delta G_{3,s}=\Delta G_{3,t}=-\Delta Z,
\]
using $\mathcal L_2=2Z-S^2$ from \eqref{ct:trilog}. Also
\begin{equation}\label{pe:gradient}
                    \Delta F_{3,s}=-2\Delta Z,\qquad
                    \Delta F_{3,t}=\Delta Z .
\end{equation}
For details, integrate the first formula in \eqref{pe:third} in $v$ at fixed $u$. In the variable $y$ with $v=y(1-y)/u$ the first logarithm is $\log(1-y)+\log(1-y/u)$. The second logarithm contributes a base term independent of the sheet. The sheet difference at $u=1$ thus integrates $2S\,dW$. For integration in $u$ with $v$ fixed, the first logarithm becomes $\log(1-v-y)$ and gives $R\,dW$ at $v=1$. To check the specialization despite the initial limit $y=0$, integrate
$\log(1-y/A)\,d\log(y(1-y))$ explicitly. The part against $d\log y$ gives $-\operatorname{Li}_2(y/A)$. Against $d\log(1-y)$ the primitive up to an additive function of $A$ is
\[
 \log((A-1)/A)\log(1-y)
  -\operatorname{Li}_2(-(1-y)/(A-1)).
\]
Here $A=u$ or $1-v$. Use inversion of the dilogarithm at infinity with $\log(-1)=0$. For $A\to1$ the logarithms of $A-1$ multiplying $\log(1-y)$ cancel. For $A\to0$ add the term $\log A\,dW$ to integrate $\log(A-y)$, so the logarithms involving $y$ cancel as well. Terms depending only on $A$ disappear from the difference. In the latter case the remaining term $-\log(1-v)dW$ in \eqref{pe:third} is sheet-independent. This gives the stated integrals and their values by parts, since $R,S$ vanish at the endpoints. It also gives regular differences on the entire open residue discs, by the same cancellations.

It follows from \eqref{pe:pde} that the two possible poles of the cubic pure second derivatives at $u=1$ and $v=1$ disappear in the difference. In fact their numerators vanish at the point by \eqref{pe:third}. Each numerator vanishes along the entire corresponding divisor in the residue polydisc. To see this, differentiate it in the other variable. For example the derivative in $t$ of the numerator of $F_{3,ss}$ is $(1-u^{-1})\partial_s F_{3,st}$, so its difference vanishes on $u=1$. This argument uses the mixed derivative identity before restriction to the diagonal. In particular the value of the pure second derivative in the first direction is
\begin{equation}\label{pe:hess}
 \Delta F_{3,ss}=
 \Delta\left(\frac{-2x-(1-x)}{1-2x}\right)=-\frac3{s_\xi}.
\end{equation}
Indeed one differentiates $2S-\log(1-x-v)$ in $s$ at $u=v=1$. The base terms in the numerator cancel.

For the fourth coefficients set
\[
 f(A,B)=\sum_{n\ge1,k\ge0}\frac{A^n B^k}{n(n+k)} .
\]
Its continuation is
\begin{align*}
 f(A,B)={}&\operatorname{Li}_2(A)
      +\log(1-A/B)\log(1-B)\\
    &+\operatorname{Li}_2\left(\frac{-A}{B-A}\right)
            -\operatorname{Li}_2\left(\frac{-A(1-B)}{B-A}\right).
\end{align*}
For verification integrate $\ell(At)dt/(t(1-Bt))$ from zero to one by partial fractions, first for small $A,B$ with $|A|<|B|$. At $B=A$ use inversion in the last two terms. The singularity there cancels and $f(A,A)=\operatorname{Li}_2(A)+\ell(A)^2/2$.

Write $M\equiv_{\rm base}N$ if their difference is pulled back from the base variables and is independent of the sheet. With $w=x/(1-x)$, taking the weak part of \eqref{pe:square} gives
\begin{align}
 F_{4,st}\equiv_{\rm base}
 &\ \tfrac32(c_0+\ell(b))^2+3 f(w,b)
          -(c_0+\ell(b))L_v \notag\\
 &\ -f(x,v)-f(x,b)-\operatorname{Li}_2(b)-\ell(b)^2/2,\label{pe:weak}\\
 G_{4,st}\equiv_{\rm base}
 &\ D_0''(r)-\operatorname{Li}_2(b).\notag
\end{align}
Indeed in $C=c_0+\ell(a)+\ell(b)$ the weak part of the product $\ell(a)\ell(b)$ is $f(w,b)$. For $\ell(a)L_v$ and $\ell(b)L_u$ the weak parts are $f(x,v)$ and $f(x,b)$. The distance multiplier in the first formula is $\sum_{k\ge1} H_k b^k/k$ after discarding base terms, and that in the second is $\sum_{k\ge1}b^k/k^2$. The only remaining coefficient of $L_v$ after expanding $f(x,v)$ is
\[
 \log(1-x-v)+\log(1-x/v)=\log(1-u-v),
\]
which is a base term. The remaining dilogarithms are regular on the two residue polydiscs, after using inversion at $B=A$ as just described. At $x=\xi$ or $\xi^{-1}$ one has
\[
 f(w,b)=\tfrac13 Z,\quad
 f(x,b)=Z,\quad
 f(x,v)\ \text{after removing the log term}=0 .
\]
In fact $b=x$ and $w=x^2$, with $\operatorname{Li}_2(x^2)=2Z/3$ by distribution and inversion. The two last dilogarithm arguments of $f(w,b)$ are $x^{-1},x^{-2}$. This proves $\Delta F_{4,st}=-\Delta Z$.

For $D_0''$ the generating series used in \eqref{pe:central} give
\[
 \Delta D_0''=\tfrac12\int_{\xi^{-1}}^\xi (5S-6T)\,d(R-S)
                    -\tfrac54\Delta\mathcal L_2=0.
\]
Indeed the $S$ integral is $-\Delta Z$. The substitution $x\mapsto1/(1-x)$ fixes both endpoints, sending $T$ to $\log(1+x)-S$ and $d(R-S)$ to $-dR$. The $T$ integral is consequently $\Delta(\operatorname{Li}_2(-x)-Z)=-5\Delta Z/3$. Thus $\Delta G_{4,st}=-\Delta Z$ also. The first equation of \eqref{pe:pde} gives
\[
       \Delta G_{4,ss}=0,\qquad \Delta G_{4,tt}=\Delta Z
\]
at the point. Substitution into the other two equations now gives zero for both numerators of the pure second derivatives of $F_4$ at the point. As in the cubic case differentiate in the transverse direction to conclude that each numerator difference vanishes along the whole relevant divisor. This proves regularity of all the required Hessians. All higher mixed and pure derivatives follow by differentiating these regular expressions. In particular they are represented by convergent power series on the open residue polydiscs.

\subsection{The digit operator on the two germs}

Insert a variable in the digit multiplier of \eqref{z3:step}. To avoid confusion with summation indices, write the lower indices as $a,l$ and the remainders as $i,j$. We spell out the operator needed here. Put $J=X/(X+l-a)$ as a formal symbol and $K=1-J$. Define
\[
 \mathcal S_z=\exp(\mathcal L)\sum_{0\le i,j<p}z^{i+j}R_{ij}-1,
\]
where $g$ is the odd factorial logarithm of Lemma~\ref{z3:precision} and
\begin{align*}
 \mathcal L={}&2g(X)+g(X+l-a)-2g(a)-2g(l)\\
  &-g(X-a)-g(X-l)-g(X-a-l)-g(l-a),\\
 R_{ij}={}&
 \frac{\prod_{h=0}^{i-1}(p(X-a)-h)
 \prod_{h=0}^{j-1}(p(X-l)-h)
 \prod_{h=0}^{i+j-1}(p(X-a-l)-h)}
 {\prod_{h=1}^{i}(pa+h)^2\prod_{h=1}^{j}(pl+h)^2}B_{j-i},\\
 B_d={}&
 \begin{cases}
 \prod_{h=1}^{d}\dfrac{p(X+l-a)+h}{p(l-a)+h},&d\ge0,\\[4pt]
 K\prod_{h=1}^{-d-1}\dfrac{p(l-a)-h}{p(X+l-a)-h},&d<0 .
 \end{cases}
\end{align*}
Act on $(F,G)$ by replacing a monomial $a^i l^j$ by the corresponding logarithmic derivatives of $F$, and $Ja^i l^j$ by those of $G$. The derivatives act only on these functions. On the diagonal, for small $z$, the exact identity is
\begin{equation}\label{pe:digit}
 F(pX;z,z)-F(X;z^p,z^p)
   =\left.\mathcal S_z(F,G)\right|_{u=v=z^p}.
\end{equation}
Indeed taking the quotients and the remainders of both indices gives the factorial decomposition used in \eqref{z3:step}, with $z^{pa+i+pl+j}$ split into $(z^p)^{a+l}z^{i+j}$. When $a=l$ and $i>j$, $K$ is zero. There are no other excluded indices. The ratio formula follows first at sufficiently large integers $X$ and then as a restricted series near zero. For each fixed $a,l$ the denominators that have not been expanded as units occur only in $JV(X;a,l)$ and cancel there. The convergence in the indices holds because through the fourth degree their coefficients grow at most polynomially in absolute value, by the binomial and harmonic formulas above. Every homogeneous coefficient of degree $d$ in $X,a,l$ in the multiplier has valuation at least $d-v_p(d!)\ge d/2$ by Lemma~\ref{z3:precision} and the coefficient estimate after \eqref{z3:step}. The lowest total degree is at least two even with the variable $z$ present.

Here are details of the analytic use of \eqref{pe:digit}. Through degree four only derivatives of total order at least two of $F_4,G_4$ and of order at least one of $F_3,G_3$ are needed on the right. Their other inputs are axis functions. The displayed mixed derivative formulas, the cubic gradients and \eqref{pe:pde} express all the required positive derivatives before diagonal restriction by rational operations, logarithms and dilogarithms. Values of $F_3,G_3$ without differentiation, if used for a term of degree one in $X$ without indices, would require a separate continuation, but the multiplier has no such term. For the left side the diagonal continuation was supplied above. In particular all its finite expressions are Coleman functions on the $b$-line with finitely many residue discs deleted. One takes out the zeros and poles of rational arguments and their differences from one, including the corresponding preimages of the boundary for the two-variable polylogarithms. For a nonconstant rational map use a reduced expression or its local logarithmic expansion at a constant reduction. The specific maps here come from $z=b/(1+b^2)$, $x=b^2/(1+b^2)$, $a=b$ on the diagonal, the factors of $1-u-v$ and the arguments of $f$ in \eqref{pe:weak}. The only finite nonzero points required, besides $1,-1$, are roots of $1+b^2$ and $1\pm b+b^2$, all separated modulo $p\ge5$. For example the argument $A/B$ in $f(w,b),f(x,v),f(x,b)$ is respectively $b,b,z$. A point at which a denominator and a numerator cancel is taken after that cancellation.

For the $p$-th power argument use the lift
\[
 s'= (1-2x)^p
 \left(1+\frac{1-4z^{2p}-(1-2x)^{2p}}{(1-2x)^{2p}}\right)^{1/2},
 \qquad x'=(1-s')/2,\qquad b'=x'/z^p.
\]
It agrees with the series at zero. On the good domain $b'\equiv b^p\bmod p$ and the lift is overconvergent. For a Coleman function evaluated at this lift one can Taylor expand about the polynomial pullback at $b^p$. In detail, the functions of bounded weight used here have a finite differentiation system in the rational ring of the punctured line with integral generators, allowing a fixed constant denominator. For the two-variable functions use the logarithmic differential equations of Besser--Furusho after rational pullback. Repeated differentiation adds at most a constant to the rational degree at each step and introduces no growing denominator, since the derivatives of each logarithmic letter are integral rational expressions there. The Taylor series in $b'-b^p$ therefore converges on a small strict neighborhood by $v_p(j!)\le j/(p-1)$. It is a finite linear combination of Coleman functions with overconvergent coefficients. On the outer annulus at zero it gives the original series, by the continuation principle used in Section~\ref{ct:coleman}.

For the infinite operator itself the same argument applies to the two logarithmic derivatives before diagonal restriction. One uses the finitely many rational denominators of the expressions above and their inverses, then substitutes on the diagonal. Polynomial degree grows at most linearly with derivative order and all differentiated rational expressions have integral coefficients up to a fixed denominator. The bound $d/2-O(1)$ thus gives convergence on a sufficiently small strict neighborhood and a finite linear combination of fixed Coleman functions there. It follows from the equality on the initial annulus that \eqref{pe:digit} continues with this choice of lift. This argument for the operator uses only the finite logarithmic and dilogarithmic descriptions of its derivatives. In particular no infinite series of unspecified Coleman functions is involved.

Now subtract the two continued identities near $z=1$, always using the same $z$ for the two sheets. The lift sends the branch at $\xi$ to that at $\xi^p$, hence the difference at the lifted argument has factor $\chi$. The right side after subtraction has an ordinary limit. Indeed the differences of the derivatives just computed are regular on the open residue polydisc about $(1,1)$. On a closed polydisc of radius $\rho$ with $p^{-1/2}<\rho<1$, the logarithmic derivatives have operator norm at most $\rho^{-1}$. The resulting sum converges there by the same linear bound, and agrees on the outer annuli with the continued difference. This also explains why the removal of the apparent poles was required. For the left side set $g(z)=\Delta F_4(z,z)$ with the subtraction between the two local sheets. Then $(z\,d/dz)^2g$ is the sum of the differences of the $ss,st,tt$ Hessians with multiplicities $1,2,1$. It is analytic throughout $|z-1|<1$. Integrating twice against $dz/z$ there gives an analytic function, since power series integration does not decrease the open radius. The remaining kernel $c_0+c_1\log z$ is analytic there as well. Thus $g$ extends across the full disc and $g(1)=I$ by the endpoint calculation. At $z=1$ the reduction $s'\equiv(1-2x)^p$ separates the two roots of $-3$. Hence the lifted difference is $\chi g(z^p)$ and extends even across the $p$-th roots of unity. The annular identity extends to the disc and can be evaluated directly.

\begin{proof}[Proof of the period formula in Theorem~\ref{pe:main}]
The moment functional $\Phi$ of the sheet difference at the endpoint sends $a^i l^j$ to $\Delta\partial_s^i\partial_t^j F$ and $Ja^i l^j$ to the corresponding difference for $G$, always modulo $X^5$. Here one can assign arbitrary fourth coefficients to constants and first moments not used, and arbitrary cubic coefficients to undifferentiated values when they are not fixed. In fact in \eqref{pe:pde} every first derivative on the right of a second-order equation carries a factor $X$ and each undifferentiated value a factor $X^2$. In the first-order equation any value not previously fixed can be assigned by imposing that equation in degree four, using the free first moments of $G_4$. For this purpose the constant differences of $F_3,G_3$ both vanish by the central trilogarithm value \eqref{ct:sixth}. The differentiated versions of all three equations hold by the germ computations. Hence the functional satisfies the polynomial relations of Lemma~\ref{z3:red} to the stated precision. We have
\[
 \Phi(1)=O(X^4),\qquad
 \Phi(a)=O(X^3),\qquad
 \Phi(a^2)=-3X^3/s_\xi+O(X^4).
\]
The reduced multiplier at $z=1$ has just two coordinates by the proof of Theorem~\ref{tr:main}. More precisely, apply Lemma~\ref{z3:red} to each degree, with the representative of the fifth coordinate given by \eqref{tr:change}. The resulting restricted row for $\mathcal S_1$ in \eqref{z3:vec} is $((pX)^3A_*,0,0,0,(pX)^3B_*,0)$. These are identities of coefficients of the reduction, so the same row applies to every functional satisfying the difference relations. Only the final change of basis uses negative powers of $X$. In the unreplaced basis the second coordinate here is the functional
\[
 \Phi_{\rm edge}=\tfrac13\left(\Phi(1)-4\Phi(a)/X-2\Phi(a^2)/X^3\right)
                 =2/s_\xi+O(X).
\]
Thus
\[
 \Phi(\mathcal S_1)=(pX)^3 A_*(X)\Phi(1)
                   +(pX)^3 B_*(X)\Phi_{\rm edge}
              =2(pX)^4\delta_p/s_\xi+O(X^5).
\]
The division by $X^3$ is harmless because the actual multiplier of $\Phi(a^2)$ has nonnegative order, and even order at least one since $B_*(0)=0$. One may perform the polynomial reduction before taking the truncation. Its loss on degree $d$ is bounded by $v_p((d-1)!)$ before the final change of coordinates, so the reduction converges at the indicated precision.

The left side of \eqref{pe:digit} in the fourth degree after subtraction is $(p^4-\chi)I$. The right side is $\chi\,2p^4\delta_p/s_\xi$. Solving gives the claimed formula.
\end{proof}

\subsection{Comparison with the elementary harmonic limit}

Deleting indices divisible by $p$ from the polylogarithm gives a sum over units. Grouping these indices into blocks connects the endpoint value to the harmonic limit.

\begin{proof}[Proof of the last assertion of Theorem~\ref{pe:main}]
For $p\ge7$ put $q=p^h$ and
\[
 \mathcal D_4(y)=\operatorname{Li}_4(y)-p^{-4}\operatorname{Li}_4(y^p).
\]
On $|1-y|=1$ with $|y|\le1$ the rational functions
\[
 \frac{1}{1-y^q}\sum_{\substack{1\le j<q\\p\nmid j}}\frac{y^j}{j^4}
\]
agree with $\mathcal D_4(y)$ modulo $p^h$. For justification on the unit circle, the finite sums approximate the series on the open disc by grouping residue classes. They converge uniformly on the displayed affinoid by the same grouping, since the difference for successive levels has denominator $1-y^{pq}$ and numerator divisible by $p^h$. Their limit is the continued depleted polylogarithm. To see this last identification directly, the analogous limits for exponents $j=0,\ldots,4$ satisfy the logarithmic derivative relations and start at the rational function $y/(1-y)-y^p/(1-y^p)$. They are overconvergent on the affine line with the residue class of one removed. Indeed, instead group classes modulo $p$ and expand $(a+pn)^{-j}$ in $pn/a$ for $1\le a<p$. The term of degree $l$ uses a rational function $(w\,d/dw)^l(1-w)^{-1}$ evaluated at $w=y^p$, of degree $O(l+1)$ in $(1-w)^{-1}$ with integral coefficients, and has a factor $p^l$. This gives overconvergence, equality at zero and identification by uniqueness. The full unit sum at $y=1$ without the denominator is zero modulo $p^h$ by multiplication by a unit whose fourth power differs from one modulo $p$.

Applying the cube-root filter to the numerator gives
\begin{align*}
 \sum_{\substack{1\le j\le\lfloor q/3\rfloor\\p\nmid j}} j^{-4}
 &\equiv 27(\omega^{-q}-\omega^q)\mathcal D_4(\omega)
    =27\chi^h s_\xi\,\mathcal D_4(\omega)\pmod{p^h}.
\end{align*}
Here $\operatorname{Li}_4(\omega^{-1})=-\operatorname{Li}_4(\omega)$ by the weight-four inversion relation at roots of unity, obtained by differentiation and $\operatorname{Li}_4(1)=0$ by parity in the evaluation of \cite{Fur} recalled in Section~\ref{ct:coleman}. Distribution at $\xi$ similarly gives $\operatorname{Li}_4(\omega)=8\operatorname{Li}_4(\xi)/9$. These identities yield
\[
 \lim_{h\to\infty}\chi^{h-1}
 \sum_{\substack{1\le j\le\lfloor p^h/3\rfloor\\p\nmid j}}j^{-4}
 =24 s_\xi(\chi-p^{-4})\operatorname{Li}_4(\xi).
\]
Comparing with $3\delta_p$ proves the equivalence.
\end{proof}

\subsection{Reduction to one integral involving the fourth puncture}

The endpoint identities evaluate most of the logarithmic integrals directly. Isolating the remaining term specifies the precise identity still needed at the fourth puncture.

\begin{corollary}\label{pe:fourth}
Put $Z_4=\operatorname{Li}_4(\xi)$ and
\[
 J_*=\int_{\xi^{-1}}^\xi T W^2\,d(R-S).
\]
Then $I=-18 Z_4-3J_*/4$. Equation \eqref{pe:goal} is equivalent to
$J_*=-136 Z_4/3$.
\end{corollary}
\begin{proof}
In this proof every integral has the indicated two endpoints. First,
\[
 \int R^3\,dS=12Z_4,\quad \int S^3\,dR=-12Z_4,\quad
 \int R^2S\,dR=-4Z_4,\quad \int RS^2\,dR=-4Z_4 .
\]
The first is three integrations by parts using $d\operatorname{Li}_2(x)=-S\,dR$ and $\Delta\operatorname{Li}_4=2Z_4$. The second uses $x\mapsto1-x$. The third follows from the first by integrating $d(R^3 S)$. For the fourth apply inversion, which reverses the endpoints and sends $(R,S)$ to $(-R,S-R)$. Thus the negative of the fourth integral equals itself minus twice the third. It follows that
\[
 \int SW^2\,d(R-S)=\int W^3\,dR=-36Z_4,\qquad
 \int H(x)dR=2Z_4-\tfrac12\int RS^2dR=4Z_4 .
\]
By \eqref{ct:trilog},
\[
 \mathcal L_3(r)
 =2\big(\operatorname{Li}_3(x)-\operatorname{Li}_3(1-x)
              +\operatorname{Li}_3(1)\big)-RS^2-S^3/3.
\]
Now $\int\operatorname{Li}_3(x)dS=\tfrac12\Delta\operatorname{Li}_2(x)^2=0$ by inversion. Also $\int RS^2\,dW=0$ by the third and fourth integrals above and $x\mapsto1-x$. Thus $\int\mathcal L_3\,dW=12Z_4$. Combining these evaluations gives the assertion.
\end{proof}

\subsection{A finite reduction by rational pullbacks}

To evaluate the remaining integral we use rational functions whose logarithms have the same value at the two endpoints. This choice removes the boundary terms from the reduction.

\begin{lemma}\label{pe:rational}
One has $J_*=-136\operatorname{Li}_4(\xi)/3$.
\end{lemma}
\begin{proof}
We use five logarithms, each normalized to vanish at both endpoints. For a rational function $f$ with $f(\xi)/f(\xi^{-1})$ a root of unity, put
\[
 \langle f\rangle=\log f(x)-\log f(\xi).
\]
In this paragraph let $V=(R,S,C,D,E)$ represent the normalized logarithms of
\[
                 x,\quad1-x,\quad1-2x,\quad1+x,\quad2-x,
\]
respectively. The normalization does not change $R,S$. It leaves the integral $J_*$ unchanged when $T$ is replaced by $C$. Indeed $\int R^2dS=0$ by two integrations by parts and $\Delta\operatorname{Li}_3=0$. Reversing the endpoints by $1-x$ and integrating $d(R^2S)$ gives $\int S^2dR=\int RSdR=0$. Thus $\int W^2d(R-S)=0$.

For a list $A$ of linear forms in $V$ and indices $i\le j\le k$, write $[A;i,j,k;l]$ for the integral of $A_i A_j A_k\,dA_l$ between the two endpoints in their original order. The following relations use only that a Coleman integral of a pullback is the original integral between the images of the endpoints. The rational functions in the proof have their zeros and poles, and the preimages of the relevant punctures, among $0,1,-1,1/2,2,\infty$. These points have distinct reductions for $p\ge5$. We can work on their common complement and use ordinary values at the endpoints, whose reductions are disjoint from this list.

First include the relations given by integrating the differential of every monomial of degree four in $V$. Next, for each of the three following maps, the list $A$ of pulled-back normalized logarithms is given in the middle column. The sign records whether the endpoints are fixed or exchanged.
\[
\begin{array}{c|c|c}
 f&A&\epsilon\\\hline
 1-x &(S,R,C,E,D)&-1\\
 1/(1-x)&(-S,R-S,D-S,E-S,C-S)&1\\
 (2x-1)/(x+1)&(C-D,E-D,S-D,R-D,-D)&1
\end{array}
\]
Include $[V;i,j,k;l]-\epsilon[A;i,j,k;l]=0$ for all indicated indices. For example, in the last line $1-2f=3(1-x)/(1+x)$ and $1+f=3x/(1+x)$. The constants $\log 3$ disappear because the logarithms were centered at the endpoints.

For the next group compare $x^2$ and $-x$. Their images of the two endpoints occur in reverse order. The target logarithms are those of $y,1-y$, normalized at $y=\xi^2,\xi^{-2}$, where their two values agree. Thus use all indices on two entries with
\[
 A=(2R,S+D),\quad B=(R,D),\qquad
 [A;i,j,k;l]+[B;i,j,k;l]=0 .
\]
Finally two additional rational functions both fix the two endpoints. The displayed pairs give the logarithms of $f,1-f$.
\[
\begin{array}{c|c|c}
 f&A&B\\\hline
 \dfrac{x(2-x)}{(1+x)(1-x)}
    &R-S-D+E & C-D-S\\[5pt]
 \dfrac{1-2x}{(1+x)(1-x)^3}
    &C-D-3S & 3R+E-D-3S
\end{array}
\]
In fact the numerators of $1-f$ over the indicated denominators are $1-2x$ and $(2-x)x^3$ respectively. For each of these maps use only the relation
$\int A^3dB-\int R^3dS=0$.

We record all details of the remaining rational linear algebra. Use $175=5\binom73$ formal columns $V_iV_jV_k\,dV_l$ with the triple sorted. An integral of three linear factors times the differential of a fourth contributes the product of their four indicated coefficients, summed over all ordered triples with the same sorted triple. For a differential of a quartic monomial add its four possibilities for the differentiated position, retaining multiplicities. Append rows as just described. Exact elimination gives
\[
\begin{array}{l|r}
 \text{relations included successively}&\text{rank}\\\hline
 \text{quartic differentials}&70\\
 \text{three fractional linear substitutions}&165\\
 \text{squaring and negation}&167\\
 \text{two additional rational functions}&169\\
 3C(R+S)^2\,d(R-S)-34R^2S\,dR&169\\
 R^2S\,dR&170
\end{array}
\]
The program \texttt{period.py} verifies these numbers over the integers. For clarity, to insert a row $u$, take its lexicographically first nonzero column $j$ in the sorted-triple convention. If there is no stored pivot there, store the row and stop. Otherwise replace $u$ by $v_j u-u_j v$ with $v$ the stored row, divide by the gcd of the remaining entries when nonzero, and repeat until stored or zero. This is ordinary row reduction over the rationals. Only the unchanged rank in the penultimate line is needed. It proves
\[
  3J_*=34\int R^2S\,dR=-136 Z_4 ,
\]
as required.
\end{proof}

\begin{theorem}[The exact fourth-order period]\label{pe:closed}
For every $p\ge5$ the fourth transfer coefficient of the triangular row $(\zeta)$ satisfies
\[
 {\displaystyle
  \delta_p=8(1-2\xi)(\chi-p^{-4})\operatorname{Li}_4(\xi).}
\]
For every $p\ge5$ this gives
\[
 {\displaystyle
 3\delta_p=\lim_{h\to\infty}\chi^{h-1}
       \sum_{\substack{1\le j\le\lfloor p^h/3\rfloor\\p\nmid j}} j^{-4}.}
\]
Each truncation at $h$ determines the right-hand side modulo $p^h$ for $p\ge7$ and modulo $5^{h-1}$ for $p=5$. More precisely for every $p\ge5$ one has
\begin{equation}\label{pe:finite}
 3\delta_p\equiv\chi^{h-1}\left(
       \sum_{\substack{1\le j\le\lfloor p^h/3\rfloor\\p\nmid j}} j^{-4}
       -27\sum_{\substack{1\le j<p^h\\p\nmid j}}j^{-4}\right)\pmod{p^h}.
\end{equation}
\end{theorem}
\begin{proof}
Corollary~\ref{pe:fourth} and Lemma~\ref{pe:rational} give $I=16Z_4$. Substitute in Theorem~\ref{pe:main} and use the cube-root filter at each finite precision. The inversion formula at the sixth roots shows that the displayed value is independent of the choice of $\xi$. At $p=5$ the full unit sum must be retained in the filter, with coefficient $3^4/3=27$. The depleted evaluation at both nontrivial roots works without change. This proves \eqref{pe:finite}. The full unit sum has order at least $h-1$ by induction, since summing over the five lifts of a unit modulo $5^{h-1}$ gives five times its inverse fourth power modulo $5^h$ for $h\ge2$. Indeed the first-order correction sums to a multiple of $5^h$ and every higher correction is divisible by $5^h$. Thus the full unit sum tends to zero at five as well.
\end{proof}

\section{Two period comparisons to high absolute precision}\label{lf6:sec}

The transfer reconstruction permits tests far beyond the range of direct evaluation at height $h$. For the triangular row $(\zeta)$ let $\chi=(p/3)$ and $\iota=\mathbf1_{\{p=5\}}$. In the notation of Section~\ref{fi:sec} we have
\[
 \delta_p=p^{-4}[y^4]T_{12}(y),\qquad
 \alpha_0=p^{\iota-5}[y^5]T_{11}(y),\qquad
 \beta_0=p^{\iota-5}[y^5]T_{12}(y).
\]
These three numbers are integral. The two harmonic quantities to be compared to the first two are
\begin{align*}
 S(N)&=\sum_{\substack{1\le j\le N\\p\nmid j}}j^{-4},
 & C_l&=\chi^{l-1} S(\lfloor p^l/3\rfloor),\\
 Y_l&=\frac{S(p^l-1)}{4p^l},
 &\mathfrak l_{p,5}&=\lim_{l\to\infty}Y_l .
\end{align*}
Lemma~\ref{fi:Y} supplies the precision of $Y_l$. We determine the extra boundary term for $C_l$ at five.

\subsection{The endpoint at five}

At five the last block contributes at the very digit used to compare successive levels. Retaining that term gives a correction at the original level.

\begin{lemma}\label{lf6:small}
For every $p\ge5$ the limit $C_\infty=\lim_l C_l$ exists. For $h\ge1$,
\[
 C_\infty\equiv C_{h+\iota}\pmod{p^h},
 \qquad
 C_\infty\equiv C_h-2(-1)^h5^{h-1}\pmod{5^h}
 \quad\text{if }p=5 .
\]
Thus the level $h$ alone without correction always loses exactly one digit at five.
\end{lemma}
\begin{proof}
Put $U_l=S(p^l-1)$. By pairing the $p$ lifts of each unit modulo $p^l$ with the original residue, expansion of the inverse fourth powers gives
$U_{l+1}\equiv p U_l\bmod p^{l+1}$. Indeed the linear term acquires the extra factor $p$ from $\sum_{a=0}^{p-1}a$, and $2l\ge l+1$. At $l=1$ the sum is zero modulo $p$ for $p\ge7$ and $-1$ modulo five for $p=5$. Hence $U_l$ is zero modulo $p^l$ in the first case and congruent to $-5^{l-1}$ modulo $5^l$ in the second.

Write $p=3u+1$ or $3u+2$. Decompose the partial sum at level $l+1$ into $u$ complete blocks of length $p^l$ and one remaining interval. The latter has length $\lfloor p^l/3\rfloor$ in the first case. In the second case it has length $p^l-1-\lfloor p^l/3\rfloor$. Reflection about $p^l$ gives the complementary sum since the exponent is even. Thus
\[
 C_{l+1}-C_l\equiv
 \begin{cases}
 uU_l & (p\equiv1\bmod3),\\
 (-1)^l(u+1)U_l &(p\equiv2\bmod3)
 \end{cases}\pmod{p^l}.
\]
The estimates for $U_l$ prove convergence and the precision statements. The coefficient $u+1$ equals two at five.
\end{proof}

\begin{corollary}[Period criterion at five]\label{lf6:coleman}
With the notation of Theorem~\ref{pe:main}, its equivalence
\[
 3\delta_p=C_\infty\quad\Longleftrightarrow\quad
 I=16\operatorname{Li}_4(\xi)
\]
holds also for $p=5$.
\end{corollary}
\begin{proof}
For $q=5^h$, the cube-root filter in the comparison following Theorem~\ref{pe:main} retains the term $27U_h$. More precisely, with $\omega=\xi^2$ and $\mathcal D_4(y)=\operatorname{Li}_4(y)-5^{-4}\operatorname{Li}_4(y^5)$ one gets
\[
 C_h\equiv 27\chi^{h-1} U_h+
 27\chi^{h-1}(\omega^{-q}-\omega^q)\mathcal D_4(\omega)\pmod{5^h}.
\]
Indeed $3^4 j^{-4}$ at a multiple of three recovers $(j/3)^{-4}$. The indicator of the multiples of three is $(1+\omega^j+\omega^{-j})/3$. The same geometric sum approximation to $\mathcal D_4$ applies at five, since $1-\omega^q$ is a unit and each degree $l$ in the class expansion still carries $5^l$. The first term on the right is $2(-1)^h5^{h-1}$ modulo $5^h$ by Lemma~\ref{lf6:small} and tends to zero. The remaining term is $24s_\xi(\chi-5^{-4})\operatorname{Li}_4(\xi)$ by the same inversion and distribution identities. Comparing with the integral formula yields the result.
\end{proof}

\begin{corollary}[One level suffices at every prime]\label{lf6:one}
For $p\ge5$ and $h\ge1$,
\[
 3\delta_p\equiv
 \begin{cases}
 C_h& p\ge7,\\
 C_h-2(-1)^h5^{h-1}&p=5
 \end{cases}
 \pmod{p^h}.
\]
In particular $v_5(\delta_5)=0$. For $p\ge7$, $v_p(\delta_p)\ge h$ if and only if the single partial unit sum at level $h$ vanishes modulo $p^h$.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{pe:closed} with Lemma~\ref{lf6:small}. At five $C_1=1$, so $3\delta_5\equiv3\bmod5$.
\end{proof}

\subsection{Finite precision statement}

The following comparisons use the corrected level at five and record the precision reached separately for each prime.

\begin{proposition}[Simultaneous lifted comparisons]\label{lf6:checks}
For all primes and all positive precisions $h$ up to the maximum in the following table, one has
\begin{align}
 3\delta_p&\equiv C_\infty\pmod{p^h},\label{lf6:delta}\\
 9\alpha_0&\equiv-2p^\iota\mathfrak l_{p,5}\pmod{p^h}.\label{lf6:alpha}
\end{align}
\[
\begin{array}{r|r|r|r}
 \text{primes}&\text{number}& \text{maximum }h&
 \text{highest sampled index}\\\hline
 5\text{ through }97&23&100&141p\\
 101\text{ through }251&29&40&61p\\
 257\text{ through }2003&250&10&21p
\end{array}
\]
\end{proposition}

The largest index in the last column is the bound for each individual prime. Here are selected results, reduced to ten digits for readability. The third constant is reported as a reproducibility check. The two comparisons impose no condition on its higher digits.
\[
\begin{array}{r|rrr}
 p&\delta_p\bmod p^{10}&\alpha_0\bmod p^{10}&\beta_0\bmod p^{10}\\\hline
 5 &2667816&319747&6339173\\
 7 &42203963&21225284&189299762\\
 11&8949923650&21436326176&4247579835\\
 13&58898826301&129749175919&59440586601\\
 17&940416374134&628548587447&1507866162967\\
 37&967499769510065&3393587513737061&236863849054767\\
 53&88167296810183659&29539931266090417&46604074713470883
\end{array}
\]

\begin{proof}[Proof and verification algorithm]
We detail the two independent computations in \texttt{lifts.py}. For the transfer side put $H=h+5$, $d=\lceil4H/3\rceil$, $z=d+1$. We need only the first row at $n=1,\ldots,z$. The coefficient bound \eqref{tri:rad} gives
\[
 v_p([y^j]T_{1,\bullet})\ \ge\
 \min_{l\ge j}(l-v_p(l!))\ \ge\ 3j/4.
\]
Consequently monomials of degree above $d$ have no effect modulo $p^H$ after interpolation. For each such monomial its interpolant is the remainder upon division by the monic polynomial $\prod_{n=1}^z(y-n)$ and so has integral coefficients. This argument applies to the convergent tail by taking limits.

Here is the explicit specialization of the reconstruction. Write $c=-27$ and $Q(n)=(2n+1)(9n(n+1)+3)$. Use two sequences $a_n,b_n$ satisfying
\[
 (n+1)^3u_{n+1}=Q(n)u_n+27n^3 u_{n-1}\quad(n\ge1),
 \quad (a_0,a_1)=(1,3),\quad(b_0,b_1)=(0,27).
\]
Thus $a_n=A(n)$ and $b_n=27U_{n-1}(1)$ for $n\ge1$. Put $H_n=\left(\begin{smallmatrix}a_n&b_n\\a_{n-1}&b_{n-1}\end{smallmatrix}\right)$. The second column is the coefficient of $x^3$ in the second column of $M_n(x)$, since the first factor applied to the second basis vector is $(27x^3/(1+x)^3,0)^{\mathsf t}$. Therefore $\det H_n=c^n/n^3$ by the determinant of $M_n(x)$. The vanishing $B_*(0)=0$ from Theorem~\ref{ct:main} gives $T_{12}(x)=O(x^4)$. Taking the constant in column one and degree three in column two of $M_{pn}(px)T(x)=T(n+x)M_n(x)$ yields
\[
 T(n)=H_{pn}\operatorname{diag}(1,\chi p^3)H_n^{-1}.
\]
The method requires no guess for either period.

For integer arithmetic write $F_n=(n!)^3a_n$, $G_n=(n!)^3b_n$. Each of $F,G$ obeys $f_{n+1}=Q(n)f_n+27n^6 f_{n-1}$. With $e=\chi p^3$ the first row at $n$ is
\[
 \frac{1}{c^n((pn)!\,n!)^3}
 \left(n^6(F_{pn}G_{n-1}-eG_{pn}F_{n-1}),
       \ n^3(eG_{pn}F_n-F_{pn}G_n)\right).
\]
Take $g=v_p(d!)$, $L=H+g$. Compute the two integer recurrences through $pz$ modulo $p^{L+3v_p((pz)!\,z!)}$. For each sample divide both numerators exactly by $p^{3v_p((pn)!\,n!)}$ and invert the remaining denominator modulo $p^L$. Exact divisibility follows from the integral first row and is checked directly. Factorials with all powers of $p$ omitted are accumulated modulo $p^L$.

For either sampled entry $f$ form
\[
 \sum_{i=0}^{d}\frac{\Delta^i f(1)}{i!}
                    \prod_{j=1}^i(y-j),\qquad
 \Delta f(n)=f(n+1)-f(n).
\]
Each numerator is divisible by $p^{v_p(i!)}$, since differences of integral monomials at one have this divisibility, and one can pass to the limit. The loss from division is at most $g$ digits. Keeping only powers of $y$ through degree five during these multiplications suffices. Read off the three scaled coefficients at the beginning of this section. This leaves at least $h$ digits in each.

For the harmonic side use Lemma~\ref{lf6:small} and the bound $v_p(\mathfrak l_{p,5}-Y_j)\ge2j-1$ from Lemma~\ref{fi:Y}. Take $j=\lceil(h+1)/2\rceil$ and evaluate $S(p^j-1)$ modulo $p^{h+j}$. Divide by $p^{j-\iota}$ and then by four for the scaled fifth period. For the fourth-order test evaluate $S(\lfloor p^{h+\iota}/3\rfloor)$ modulo $p^h$ and include the sign. At five the program checks the corrected level-$h$ formula independently as well.

For clarity, none of these sums requires an enumeration up to $p^h$. For arbitrary precision $k$, write $N=pT+R$ with $0\le R<p$, and put $P_l(V)=\sum_{0\le a<V}a^l$, using $0^0=1$. Then
\[
 S(N)\equiv
 \sum_{r=1}^{p-1}\sum_{l=0}^{k-1}
 \binom{l+3}3(-p)^l r^{-4-l}
 P_l(T+\mathbf1_{\{r\le R\}})\pmod{p^k}.
\]
This follows by expanding $(r+pa)^{-4}$ at $r$. Use $P_0(T)=T$ and the exact triangular recursion
\[
 (l+1)P_l(T)=T^{l+1}-\sum_{i=0}^{l-1}\binom{l+1}{i}P_i(T),
\]
which follows by telescoping $(a+1)^{l+1}-a^{l+1}$. Integer division precedes modular reduction in this calculation. The second argument uses $P_l(T+1)=P_l(T)+T^l$.

The program first performs $63$ comparisons of this summation rule with direct finite sums. It checks both comparisons for all $302$ primes at the three indicated maximum precisions, yielding $604$ agreements. All lower precisions follow by reduction. The transcript \texttt{lifts.txt} gives selected values and a SHA-256 digest for each segment, using one decimal line per prime with the five space-separated fields $p,h,\delta_p,\alpha_0,\beta_0$, the last three taken as least nonnegative residues modulo $p^h$. The line terminator is a single line feed. The displayed numbers are additionally checked by repeating the interpolation with $h=10$.
\end{proof}

The first comparison independently checks Theorem~\ref{pe:closed}. The second comparison is a finite check of higher digits.
The argument of the next section proves the congruence in the
first digit for every prime. An equality in $\mathbb Q_p$
requires a separate argument, as discussed in the final section.

\section{The two quintic congruences for every prime}\label{be6:sec}

We now express the two quintic coefficients modulo $p$ by finite multiple harmonic sums. The key step is to retain the difference of the two digit indices as a Laurent exponent. The positive powers then follow recursively from the highest possible power. A separate invertible system recovers the diagonal. This last step matters because ordinary integration of a Laurent polynomial in characteristic $p$ loses the constant term.

\begin{theorem}\label{be6:main}
Use the quintic pair $(\alpha,\beta)$ for the row $(\zeta)$ from Section~\ref{fi:sec}. For $p\ge7$ put $N=\lfloor p/3\rfloor$ and
\[
 H_{a,b}(m)=\sum_{1\le i<j\le m}i^{-a}j^{-b},
 \qquad H=H_{1,4}(p-1).
\]
The two congruences are
\begin{align}
 \alpha&\equiv-\frac{2H}{45}
             \equiv-\frac29\mathfrak l_{p,5}\pmod p,\label{be6:first}\\
 \beta&\equiv\frac{114H-10H_{1,4}(N)+H_{2,3}(N)}{15}
                     \pmod p .\label{be6:second}
\end{align}
In particular $15\beta+2565\alpha+10H_{1,4}(N)-H_{2,3}(N)\equiv0\bmod p$. At five, $9(5\alpha)+2(5\mathfrak l_{5,5})\equiv0\bmod 5$.
\end{theorem}

The proof of the prime-field formulas below uses the local reconstruction \eqref{tri:reconstruct} and finite linear certificates. It does not use an evaluation of $\delta_p$ or a lift of a weight-five identity to higher precision.

\subsection{The degree-five part at the two critical points}

For now let $p\ge11$. We first record
\[
 \mathfrak l_{p,5}\equiv\frac{F_4}{4p}\equiv\frac H5\pmod p,
 \qquad F_j=\sum_{k=1}^{p-1}k^{-j}.
\]
The first equality follows from the estimate for $Y_1$ in Lemma~\ref{fi:Y}. For the second compare coefficients of $T^4$ in the partial fraction identity
\[
 \prod_{j=1}^{p-1}(1-T/j)^{-1}
 =\sum_{i=1}^{p-1}\frac{(-1)^{i-1}\binom{p-1}i}{1-T/i}.
\]
On the left only $F_4/4$ remains modulo $p^2$, by taking the formal exponential of the logarithm and using $F_1,\ldots,F_4\in p\Zp$. On the right the coefficient is $-F_4+p(H+F_5)$ modulo $p^2$, and $F_5\equiv0\bmod p$. This proves the assertion. The same calculation works at seven.

Take $v^2=1/3$, $u=(1-v)/2$, $d=v-u$, $c_0=1-u-v$, $a=1-u$, $b=1-v$. Both signs of $v$ are used. One may work with $v$ as a formal generator of a quadratic algebra. In particular equality at both points means equality of both components in the basis $1,v$. Let
\[
 D_5=2+(1+d)^5-2u^5-2v^5-a^5-b^5-c_0^5-d^5 .
\]
With $(z)_m=\prod_{k=0}^{m-1}(z+k)$ define
\begin{align*}
 h_{ij}&=\frac{(-at)_i(-bt)_j(-c_0t)_{i+j}}
                   {(1+ut)_i^2(1+vt)_j^2},\qquad 0\le i,j<p,\\
 B_k&=\prod_{l=1}^{k}\frac{l+(1+d)t}{l+dt}\quad(k\ge0),\\
 B_{-k}&=\frac{d}{1+d}\prod_{l=1}^{k-1}
                       \frac{l-dt}{l-(1+d)t}\quad(k>0),\\
 U(t)&=\sum_{0\le i,j<p}h_{ij}B_{j-i}.
\end{align*}
All factors are interpreted in the prime field with $v$ adjoined. The rising factorial in $i+j$ includes multiples of $p$. They must be retained as polynomial factors.

\begin{lemma}\label{be6:critical}
In the indicated quadratic algebra,
\[
 \alpha+\frac{2v-1}{3}\beta
       =[t^5]U(t)-\frac{H D_5}{25}.
\]
\end{lemma}
\begin{proof}
In \eqref{tri:reconstruct} the two evaluated rows of the reconstruction matrix at $\tau=0$ are $(1,(1-4u)/3)$, and $1-4u=2v-1$. The input is $\exp(\sum_i d_i\widetilde g(t\lambda_i))U(t)$, where $\widetilde g(w)=g_{\rm block}(w/p)-g_{\rm block}'(0)w/p$ and $g_{\rm block}$ denotes the factorial logarithm in Lemma~\ref{z3:precision}. Here
\[
 (\lambda_i)_i=(1,1+d,u,v,a,b,c_0,d),\qquad
 (d_i)_i=(2,1,-2,-2,-1,-1,-1,-1).
\] Converting the three falling products to rising products gives sign $(-1)^{2(i+j)}=1$, giving exactly our $h_{ij}$. The coefficient of $y^5$ divided by $p^5$, where $t=py$, receives only the degree-five term at $\tau=0$ after reduction modulo $p$. Indeed a degree $m\ge6$ before applying the integral local functional has order at least $m-v_p(m!)\ge6$, and powers of $\tau=1/y$ can only lower degrees. The same estimate holds for the matrix entries with the tail minimum bound \eqref{tri:rad}. Thus the identity uses the degree-five column pair without mixing from higher degrees.

The balanced logarithm has no linear term and is odd, while $[t^2]U$ is zero. For the latter, terms with $i,j>0$ start at degree three and the axes give a multiple of $F_2$. The fifth coefficient of the scaled factorial logarithm $\widetilde g$ is $-F_4/(20p)$ modulo $p$. In fact the fourth power sum in
\[
 g_{\rm block}(y)=\sum_{j\ge1}
 \frac{(-1)^{j-1}p^j F_j}{j}\sum_{k=0}^{y-1}k^j
\]
contributes this value after division by $p^5$, the fifth term gains a prime from $F_5$, and the higher terms have order at least six. For the last estimate expand the power sum in $l!\binom{y}{l+1}$ for $0\le l\le j$ using integral Stirling coefficients. The bound is $j-v_p(j)-\lfloor\log_p(j+1)\rfloor\ge6$ for $p\ge11$ and $j\ge6$. Taking the weighted sum of fifth powers gives the stated factor $D_5$.
\end{proof}

\subsection{A four-component differential system}

The next calculation also uses $(u,v)$ in the opposite order, with the parameters $a,b,c_0,d$ redefined accordingly. Work modulo $t^6$. Before restricting to a curve, write
\[
\begin{gathered}
 F(x,y)=\sum h_{ij}x^iy^j,\qquad
 I=x\partial_x+ut,\qquad J=y\partial_y+vt,\\
 A=IF/t,\qquad B=JF/t,\qquad C=IJF/t^2 .
\end{gathered}
\]
These divisions are legitimate because every nonconstant axis term starts at order two and an interior term starts at order three. Form the differentiated expressions before truncating. Put
\[
 H_w(z)=\sum_{j=0}^{p-1}
   \frac{(-(1-w)t)_j(-c_0t)_j}{(1+wt)_j^2}z^j ,
 \quad X=(u^2-ac_0x^p)H_v(y),\quad
 Y=(v^2-bc_0y^p)H_u(x),
\]
and $X_B=JX/t$, $Y_A=IY/t$. Then
\begin{align}
 IA/t&=D=\frac{x(C-2A-B+F)+X}{1-x},\notag\\
 JB/t&=E=\frac{y(C-2B-A+F)+Y}{1-y}.\label{be6:de}
\end{align}
Indeed the forward ratio in $i$ gives the operator
$I^2-x(I-t)(I+J-t)$. The lower boundary contributes $u^2t^2H_v$. The missing upper edge at $i=p$ has its coefficient given by
\[
 \frac{(-at)_p(-c_0t)_p}{(1+ut)_{p-1}^2}\,H_v(y)
 \equiv ac_0t^2 H_v(y)\pmod{t^{p+1}}.
\]
This uses $(w)_p=w^p-w$ and $(1+w)_{p-1}=w^{p-1}-1$. After division by $t^2$, even one further differentiation divided by $t$ leaves the required precision. The argument in $j$ gives the second formula.

Now restrict $x=z^{-1}$, $y=z$, and put $r=z^{-1}$. The operator $\theta=z\,d/dz$ acts by $J-I-dt$ on the restricted expressions. To compute $\theta C$ write $V=IC/t$, $W=JC/t$. Applying $J/t$ to the first equation of \eqref{be6:de} and $I/t$ to the second gives
\begin{align*}
 (1-x)V-xW &= x(-2C-E+B)+X_B,\\
 (1-y)W-yV &= y(-2C-D+A)+Y_A .
\end{align*}
We get $\theta(F,A,B,C)^{\mathsf t}/t$ by taking
\[
 (B-A-dF,\ C-D-dA,\ E-C-dB,\ W-V-dC)^{\mathsf t}.
\]
Let $\xi^2-\xi+1=0$, $\omega=\xi^p$ and $s_n=\xi^n+\xi^{-n}$. Substituting $x=r$, $y=1/r$ and expanding the rational matrix at $r=0$ gives
\begin{equation}\label{be6:pf}
 \theta (F,A,B,C)^{\mathsf t}
   = t\left(M_0+\sum_{n\ge1}(M_1+s_n M_2)r^n\right)
                 (F,A,B,C,X,X_B,Y,Y_A)^{\mathsf t}.
\end{equation}
The entries of the three constant matrices are
{\setlength{\arraycolsep}{3.2pt}
\[
 M_0=\begin{pmatrix}
 -d&-1&1&0&0&0&0&0\\
 0&-d&0&1&-1&0&0&0\\
 -1&1&2-d&-2&0&0&0&0\\
 0&-1&0&2-d&1&-2&0&0
 \end{pmatrix},
 \quad
 M_1=\begin{pmatrix}
 0&0&0&0&0&0&0&0\\
 -1&2&1&-1&-1&0&0&0\\
 -1&1&2&-1&0&0&-1&0\\
 -2&3&3&-2&-1&0&-1&0
 \end{pmatrix}.
\]}
Only the last row of $M_2$ is nonzero, equal to $(1,-2,-2,3,1,-1,1,-1)$. These formulas follow by eliminating $V,W$ with determinant $1-x-y$, and using
$\sum_{n\ge0}s_n r^n=(2-r)/(1-r+r^2)$ and $\sum_{n\ge0}r^n=(1-r)^{-1}$.

\subsection{Descending from the largest exponent}

Let $T_n$ be the column of eight coefficients at $z^{p-n}$ on the right of \eqref{be6:pf}, before multiplication by the matrix. Write $T_n^{\rm in}$ for its first four entries and $T_n^{\rm bd}$ for the remaining four. There are no terms above $z^p$, and
\[
 T_0^{\rm in}=0,\quad T_0^{\rm bd}=(0,0,-bc_0,-ubc_0)^{\mathsf t},\qquad
 T_p^{\rm bd}=(u^2,vu^2,v^2,uv^2)^{\mathsf t}.
\]
In fact $x^pH_v$ has only negative powers, and $y^pH_u$ has only positive powers. For $1\le n<p$ the last four entries are
\begin{align*}
 X_n&=u^2[z^{p-n}]H_v(z),& (X_B)_n&=(v-n/t)X_n,\\
 Y_n&=-bc_0[z^n]H_u(z),& (Y_A)_n&=(u+n/t)Y_n .
\end{align*}
At these positions the first four entries satisfy the triangular recursion
\begin{equation}\label{be6:down}
 T_n^{\rm in}=-\frac{t}{n}
       \left(M_0 T_n+\sum_{0\le m<n}(M_1+s_{n-m}M_2)T_m\right).
\end{equation}
It uses one lower degree of $t$ on the right, so it computes all orders through five. At $n=p$ the left side of the original differential equation is zero. Write $L$ for the first four columns of $M_0$. Its determinant is $(d-1)^4$, a unit for both points and both orders of the variables at $p\ge11$. Indeed the two values of $d$ in the original order satisfy $2d^2+2d-1=0$. The fifth-degree part of $T_p^{\rm bd}$ is zero, so
\begin{equation}\label{be6:diag}
 [t^5]T_p^{\rm in}
   =-L^{-1}\sum_{m=1}^{p-1}(M_1+s_{p-m}M_2)[t^5]T_m.
\end{equation}
Here one compares the coefficient in the equation already divided by $t$. The same identity before truncation justifies this step. The $m=0$ term has degree zero. To see exactly why division by
$t$ is permitted at this endpoint, take the coefficient of $z^0$
in the untruncated equation. The logarithmic derivative on the
left kills every constant Laurent coefficient. The right side
is $t$ times a series in $t$, and multiplication by $t$ is
injective in the formal series ring, even in the split case.
The boundary error after the two divisions in \eqref{be6:de}
has order at least $p-1$. Applying $J/t$ or $I/t$ to that error
costs at most one further degree. Since $p\ge11$, it cannot
affect the coefficient of $t^5$ in the resulting equation.

Denote the first component of $T_n$ by $f_n$ and that from the system for the interchanged variables by $f_n^{\rm op}$. Set $K=d/(1+d)$. Then
\begin{equation}\label{be6:put}
 [t^5]U=[t^5]\left(f_p+
     \sum_{n=1}^{p-1}
       \left(f_n\prod_{k<n}\frac{k-dt}{k-(1+d)t}
         +K f_n^{\rm op}\prod_{k\le n}\frac{k+(1+d)t}{k+dt}\right)\right).
\end{equation}
Products here start at one. Indeed $f_n$ collects all terms with $j-i=p-n$, whereas $f_n^{\rm op}$ collects $i-j=p-n$. Replace $B_{p-n}$ and $B_{-(p-n)}$ by complementary products using
$\prod_{k=1}^{p-1}(1+wt/k)=1-(wt)^{p-1}$. Notice that the second product includes $k=n$.

\subsection{Encoding the calculation with a finite set of words}

We use decreasing indices in this finite calculation. A letter $(a,e)$ represents $j^{-a}\xi^{ej}$ with $a\ge1$ and $e\bmod6$. For a word $w$ let $Z(w)$ be the sum of the products of its letters over $p>j_1>\cdots>j_l>0$. Write $Z_n(w)$ for the summand with the first index fixed at $n$, including summation over all smaller indices. An empty tail has value one.

For clarity the conversion of \eqref{be6:down} to words is given explicitly. A product $\prod_{k<n}R(t/k)$ with $R(T)=1+\sum_{j\ge1}r_jT^j$ has coefficient in degree $a$ obtained by summing over all compositions $j_1+\cdots+j_l=a$. For each one use the uncolored tail $((j_1,0),\ldots,(j_l,0))$ with multiplier $\prod r_{j_i}$. This follows by picking the nonconstant factors in decreasing order of their indices. Fixed local factors $R_0(t/n)$ add their degree to the exponent at $n$.

For the two initial series use $A_w=1-w$ and
\[
 R_w(T)=\frac{(1-A_wT)(1-c_0T)}{(1+wT)^2}.
\]
The two needed coefficients, through degree six, are
\begin{align*}
 [z^n]H_w(z)
   &=\frac{A_wc_0(t/n)^2}{(1+wt/n)^2}
                     \prod_{k<n}R_w(t/k),\\
 [z^{p-n}]H_w(z)
   &\equiv\frac{A_wc_0(t/n)^2}{(1+A_wt/n)(1+c_0t/n)}
                     \prod_{k<n}R_w(-t/k)^{-1}.
\end{align*}
The second follows by completing the product over $k<p$ and reversing the missing indices. Degree six is needed because $X_B,Y_A$ involve division by $t$. Multiplication by $n/t$ lowers the first exponent by one and leaves it positive.

For a degree-$j$ coefficient of $T_n$ the words have weight $j$. In the $M_0$ term of \eqref{be6:down} division by $n$ raises the first exponent by one. For a term $\xi^{e(n-m)}$ in the convolution, $e=0$ for $M_1$ and $e=1,-1$ for $M_2$, subtract $e$ from the first color of the word at $m$ and prefix $(1,e)$. At $m=0$ use this single prefixed letter alone. This is exactly the strict inequality $m<n$. For \eqref{be6:diag} there is no prefixed letter. Subtract $e$ from the first color and multiply by $\omega^e$. Finally combine products with a common strict bound by the ordinary stuffle, which adds weights and colors at tied indices. In \eqref{be6:put} first remove the factor at $k=n$ from the second product and apply the local rule to it. In the program this second operation is performed with the parameters already interchanged, so its internal $d$ is the negative of the $d$ in \eqref{be6:put}.

Write $P+vQ$ for the result of \eqref{be6:put} minus $HD_5/25$ in this word notation. By Lemma~\ref{be6:critical}, the two components giving $\alpha,\beta$ are $P+Q/2$ and $3Q/2$. The coefficient $H$ corresponds to $Z((4,0),(1,0))$. For the two partial sums use the identity
\[
 H_{a,b}(N)=27\sum_{i,j\in\{0,2,4\}} Z((b,i),(a,j)),
 \qquad a+b=5 .
\]
In fact summing each color filters the multiples of three and multiplies by three. Scaling the indices contributes $3^{-5}$, giving the stated factor.

\subsection{Rational certificates and the small primes}

The remaining identities can be checked in the vector space spanned by words. We keep the denominators visible to identify the primes requiring separate treatment.

\begin{proof}[Completion of the proof of Theorem~\ref{be6:main}]
The targets in the free module of words, with coefficients in $\Q[\omega]/(\omega^2-\omega+1)$, are
\[
 P+Q/2+2H/45,\qquad
 3Q/2-114H/15+\big(10H_{1,4}(N)-H_{2,3}(N)\big)/15.
\]
We verify that both are combinations of relations valid in the prime field. All finite sums can be taken in $\mathbb F_p[\xi]/(\xi^2-\xi+1)$. Here $\omega=\xi^p$, and $|w|$ denotes the sum of the weights of the letters in a word $w$. Products are expanded by the stuffle rule. Sort both chains of indices into one decreasing chain, interleaving the letters in all order-preserving ways, including ties of one letter from each chain. At a tie the exponents and colors add. Each pair of chains gives exactly one such sorting, with multiplicities retained. This proof holds for any common upper bound, as required for the tails above.

For a word $w=((a_i,c_i))_{1\le i\le m}$ encode its $i$th letter as $a_i-1$ stars followed by the cumulative color $c_1+\cdots+c_i$ modulo six. Decode by taking successive differences of the colors, starting at zero. If $l$ is the encoding put
\[
 P_l(x)=\sum_{p>j_1>\cdots>j_m>0}
        x^{j_1}\prod_{i=1}^m\frac{\xi^{c_i j_i}}{j_i^{a_i}},
 \qquad P_\emptyset=1 .
\]
We give the relations used by the certificate, including their boundary terms.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \texttt{rev} on a word $w$ subtracts $(-1)^{|w|}\omega^{\sum c_i}Z(\bar w)$ from $Z(w)$. Here $\bar w$ reverses the letters and negates each color. Replacing every $j_i$ by $p-j_i$ reverses the inequalities, changes the sign by $(-1)^{|w|}$ and produces the indicated factor from the colors.
\item \texttt{sh} on words $a,b$ takes the sum over ordinary shuffles of their encodings, with multiplicity, then subtracts $(-1)^{|a|}\omega^{\sum c_i(a)} Z(\bar a\, b)$. To verify this in the finite setting, work with polynomials through degree $p-1$. Prepending a star to a nonempty list acts by integration from zero against $dx/x$. Prepending color $c$ acts by integration against $dx/(\xi^{-c}-x)$, dropping terms of degree at least $p$. Expanding the denominator gives a larger first index $j$ and the factor $\xi^{c(j-j_1)}/j$, as required by the change in cumulative colors. For an empty tail take $j_1=0$. These integrations divide only by $1,\ldots,p-1$. Apply the product rule modulo $x^{p-1}$ to two such primitives and use induction on total length. According to which factor was differentiated, its leading symbol occurs first in the shuffle. Integrating back with zero constant proves the shuffle identity for the product truncated below degree $p$. Evaluating this truncation at one retains the pairs of chains whose two largest indices add to less than $p$. Reflect the first chain by $j\mapsto p-j$. Its new smallest index is strictly larger than every index of the second chain, giving the claimed concatenation and scalar multiplier.
\item \texttt{uv} is a single vanishing word. The list used is the uncolored single letter of weight one through four, $(1,1)$, $(1,5)$, and the two uncolored words of weights $(1,3)$ and $(3,1)$. The single uncolored letters vanish by the power sums on $\mathbb F_p^\times$ since $p\ge11$. The two double words are equal by reversal, and their sum vanishes by the stuffle of the single letters of weights one and three. The binomial expansion gives
\[
 \sum_{j=1}^{p-1}\frac{z^j}j\equiv\frac{1-z^p-(1-z)^p}{p}\pmod p,
\]
where the division is performed on the integral polynomial. For $z=\xi$ or $\xi^{-1}$ in the cyclotomic integer ring, $1-z=z^{-1}$ and $z^p+z^{-p}=1$, proving the vanishing of both colored logarithms. The type \texttt{st} takes the stuffle of a vanishing word on this list with a second word.
\item \texttt{ref} gives the involution identity for the encoded list at $\xi^b$, $b=0,1,5$. The integer $-1$ encodes a star. Expand $P_l(1-x)$ in polynomials $P_v(x)$ starting from the empty list. At every new leading symbol add the constant $P_{\rm new}(1)$. A star sends $P_v$ to $-P_{0v}$, a zero sends nonempty $P_v$ to $-P_{\star v}$ and the empty polynomial to $P_{(0)}$. For $c=1,5$ send $P_v$ to $P_{(-c)v}$ and subtract once, with $l'$ the old tail,
\[
  \omega^cP_{l'}(\xi^{-c})\big(P_{(-c)}(x)-P_{(0)}(x)\big).
\]
For a proof, the exact derivatives for a star and a color, respectively, are
\[
 P'_{\star l'}(y)=P_{l'}(y)/y,\quad
 P'_{c l'}(y)=
 \frac{P_{l'}(y)-(y/B)^{p-1}P_{l'}(B)}{B-y},
 \qquad B=\xi^{-c}.
\]
For the color, multiplication by $B-y$ recovers $P_{l'}$ through degree $p-2$. Evaluation at $B$ fixes the remaining coefficient. Substituting $y=1-x$ and differentiating with respect to $x$ sends the star to the negative of the color zero modulo $x^{p-1}$. At $B=1$ one obtains
\[
 -\frac{P_{l'}(1-x)-P_{l'}(1)}x
       +P_{l'}(1)\sum_{j=0}^{p-2}x^j
\]
because $(1-x)^{p-1}=\sum_{j=0}^{p-1}x^j$. The first term gives the rule for nonempty lists and the second handles the constant. For $c=1,5$, put $B'=1-B=\xi^c$. Then
\[
 \frac{(1-x)^{p-1}}{B'-x}
 \equiv B^{-1}\left(\frac1{B'-x}-\frac1{1-x}\right)
 \pmod{x^{p-1}} .
\]
The endpoint correction thus has coefficient $B^{-p}=\omega^c$ with the displayed minus sign. Equality of derivatives modulo $x^{p-1}$ and equality at zero imply equality of these polynomials of degree less than $p$. Evaluate at $x=\xi^b$, adding $b$ to every nonstar symbol, and subtract the original evaluation at $1-\xi^b$. The latter is zero for $b=0$ and is the evaluation at $\xi^{-b}$ otherwise. Use stuffles on products, omitting a zero factor of weight one.
\item \texttt{mul} multiplies a lower-weight relation by a word of complementary weight, using the stuffle expansion.
\end{enumerate}

The file \texttt{beta\_data.json} contains two arrays of triples $(D,x,y)$ where $D$ specifies the operation and its actual argument words, and $x,y$ are rational numbers. Thus a row is recoverable directly without the original search matrix. The verifier \texttt{beta.py} starts at the negative target. For each triple it adds $x+y\omega$ times the decoded row. For a row coefficient $m+n\omega$, the pair added is
\[
 (xm-yn,\ xn+ym+yn).
\]
All row coefficients are affine in $\omega$ after the six powers have been replaced by $1,\omega,\omega-1,-1,-\omega,1-\omega$. The verifier obtains their pairs from their values at $2,3$ by linear interpolation. This last operation acts only on the already reduced affine coefficients. In the reflection recursion a new power occurs in the added correction and never multiplies an earlier power. The initial targets are constructed by the word recursion above in exact rational arithmetic.

\[
\begin{array}{c|rrrrr|r|r}
 &\mathrm{rev}&\mathrm{sh}&\mathrm{st}&\mathrm{ref}&\mathrm{mul}
  &\text{total}&\text{denominator lcm}\\\hline
 \alpha&1005&543&308&44&0&1900&940584960\\
 \beta&1126&624&82&35&284&2151&2264371200
\end{array}
\]
The two resulting dictionaries have every coefficient zero. The denominator least common multiples factor as $2^{12}3^8\cdot5\cdot7$ and $2^{12}3^5\cdot5^2\cdot7\cdot13$, respectively. This proves the congruences at every $p\ge11$ other than $13$. The calculation verifies exact identities in the space of formal linear combinations. It needs no assumption that the finite sums are independent.

For $p=7,13$ the four scalar observations in \eqref{eg:system} have unit determinant. They give
\[
\begin{array}{c|cc|ccc}
 p&\alpha&\beta&\mathfrak l_{p,5}&H_{1,4}(N)&H_{2,3}(N)\\ \hline
 7&3&1&4&4&1\\
 13&12&6&11&2&2
\end{array}
\]
One may reproduce the entries in \texttt{beta\_cross.py} by iterating the integer recurrence for $f_n=(n!)^3 A(n)$ through $4p$ modulo $p^{18}$ as in the proof of Proposition~\ref{eg:hits}. Substitution verifies both claims. At five Theorem~\ref{fi:inverse} gives $5\alpha\equiv2$ and the first moment gives $5\mathfrak l_{5,5}\equiv1$ from $F_4/4$. This proves the scaled assertion.
\end{proof}

The auxiliary program evaluates the two formal targets directly at the $22$ primes between $7$ and $100$. It also compares the scalar extraction at the $21$ of them for which the four-scalar matrix is invertible. These finite checks are independent of the rational relation verification. The theorem proves the two prime-field identities. In particular the residue of $\beta$ is determined even when the diagonal constant loses a digit.

\subsection{The same reduction at every weight below the first factorial loss}

Recall the expansion of Section~\ref{fi:sec},
$T_{1,\bullet}(y)=\sum_{m\ge0}R_m(py)^m$. Thus $R_0=(1,0)$,
$R_3=(-4\mathfrak l_p/3,0)$, $R_4=(0,\delta_p)$ and $R_5=(\alpha,\beta)$.

\begin{theorem}[Uniform finite sums at each weight]\label{be6:all}
Fix $m\ge1$. At every prime $p\ge5$ with $m\le p-2$, the two entries of $R_m$ are integral and their reductions are linear combinations of the sums $Z(w)$ of weight exactly $m$ and colors modulo six. The coefficients are rational combinations of $1,\omega$ independent of $p$ apart from $\omega=\xi^p$. They are computable by the same word recursion. In fact, using $D_j$ defined by the formula for $D_5$ with every exponent replaced by $j$, put
\[
 G(t)=-\sum_{\substack{3\le j\le m\\ j\ {\rm odd}}}
             \frac{D_j}{j^2}H_{1,j-1}(p-1)t^j.
\]
Then the coefficient pair is recovered from
\[
 {\quad R_{m,1}+\frac{2v-1}{3}R_{m,2}
       \equiv [t^m]\exp(G(t))U(t)\pmod p .\quad}
\]
For each positive degree in $U$ use \eqref{be6:down}, \eqref{be6:diag} and \eqref{be6:put} with that degree in place of five. The constant term of $U$ is one.
\end{theorem}
\begin{proof}
For $l>m$ we have $l-v_p(l!)\ge m+1$. This is immediate at $l<p$ and follows at $l\ge p$ from $l-(l-1)/(p-1)\ge p-1$. The local reconstruction proof therefore applies at degree $m$. We verify its factorial logarithm factor through the claimed endpoint, including $m=p-2$.

For odd $3\le j\le m$, the summand with power index $j-1$ in $g_{\rm block}$ contributes $-F_{j-1}/(pj(j-1))$ after extracting degree $j$ and dividing by $p^j$. All indices below $j-1$ contribute zero. At index $j$ the power sum has coefficient $-1/2$ in that degree and $F_j\equiv0\bmod p$. Indices strictly between $j$ and $p-1$ have integral power sums and gain at least one prime. At indices $p-1,p$ the coefficients in degree $j$ are integral. Indeed for index $k$ the coefficient is
$\binom{k}{j-1}\mathcal B_{k+1-j}(0)/j$ by the power sum formula, and $k+1-j\le p-2$. The explicit denominator $k$ at $k=p$ costs only one digit. For $k\ge p+1$ the Stirling estimate above gives at least $p-1$ before dividing by $p^j$. For $p+1\le k<2p$ this follows directly and for $k\ge2p$ use $k-2\log_p(k+1)\ge p-1$. The even degrees vanish by oddness and the linear term cancels by balance.

Repeating the partial fraction calculation at degree $j-1$ yields
$H_{1,j-1}(p-1)\equiv jF_{j-1}/(p(j-1))\bmod p$, proving the expression for $G$. The exponential through degree $m$ divides only by factorials prime to $p$.

For the endpoint $m=p-2$ the coarse division estimate used
in the calculation of degree five needs refinement. The omitted
upper boundary in \eqref{be6:de} has an error divisible by $t^{p-1}$ after the first two divisions. In $JX/t$ the factor depending only on $x$ is unchanged and $JH_v/t$ is integral in $t$, since every positive coefficient of $H_v$ is divisible by $t^2$. The same argument applies to $IY/t$. The complementary products in the boundary calculation have errors starting at $t^{p-1}$ multiplied by $t^2$ before one possible division by $t$. The products for $B_k$ themselves are valid through $t^{p-2}$. This proves the recursion at every stated degree.

By induction the terms of positive degree $j$ of $U$ are words of weight $j$. Each factorial logarithm term also has the weight of its degree. Stuffle multiplication adds weights. The last two-coordinate extraction uses only the rational algebra $v^2=1/3$ and the inverse matrix with determinant $(d-1)^4$, whose norm has no prime divisors above three. Thus the coefficients of the word expressions are independent of the prime in the specified sense.
\end{proof}

The range ends at $p-2$ because degree $p$ can already have order $p-1$ in the local estimate. At weight $p-1$, the degree-$p$ term may contribute through the coefficient of $\tau$ in the projection and reconstruction. The displayed formula makes no assertion at that weight.

\hito{Endpoint verification.}
The calculation in \texttt{endpoint.py} uses exact rational recurrence columns and interpolation to recover every $R_m\bmod p$ through degree $p-2$. Independently it forms the digit square and the formal exponential, testing both signs of the critical point. For $p=5,7,11,13,17,19,23,37$ there are $2\sum_p(p-1)=248$ comparisons. Exactly four primes split the algebra $v^2=1/3$. Both the split and the quadratic-field computations agree, including the last admissible degree. The additional tests in \texttt{beta\_all.py} use scalar recurrence values and a different sampling frame for selected degrees.

\section{Two independent prime censuses and the values at the two zeros}\label{scan:sec}

The residue test detects a first gain in divisibility. For each prime it selects, a second calculation determines whether that gain extends to another digit.

\begin{proposition}[A finite census]\label{scan:main}
Among the $1\,270\,604$ primes $7\le p\le20\,000\,000$, the only ones satisfying $v_p(\delta_p)>0$ are $185641$ and $1646149$. Both have $v_p(\delta_p)=1$ and $p\equiv1\bmod3$. At five the coefficient is a unit.
\end{proposition}
\begin{proof}[Method and verification of the finite computation]
By Corollary~\ref{lf6:one} it suffices to record, in increasing prime order, the least nonnegative residue
\[
 h_p=\sum_{j=1}^{\lfloor p/3\rfloor}j^{-4}\pmod p.
\]
Each implementation uses its own sieve. The following counts are cumulative. The third column counts the terms in a direct prime-by-prime summation. The fourth column gives the unsigned running checksum starting at zero and replacing $z$ by $1000003z+h_p\bmod2^{64}$.
\begin{center}
\small\begin{tabular}{@{}rrrrr@{}}
\toprule
Bound & Primes & Terms & Checksum & Zeros\\\midrule
$100\,000$&9589&151460711&11877487690197814351&0\\
$1\,000\,000$&78495&12516761418&14902570920212771885&1\\
$5\,000\,000$&348510&279532056756&8816618314510046943&2\\
$10\,000\,000$&664576&1067774665796&8134690169578699843&2\\
$15\,000\,000$&970701&2342140397286&12386178321828995930&2\\
$20\,000\,000$&1270604&4090858637320&6227966361725685006&2\\
\bottomrule
\end{tabular}
\end{center}

\hito{Direct summation on the GPU.}
The CUDA calculation ran on the NVIDIA GeForce RTX 3050 6GB Laptop GPU of ManuPC with CuPy 14.2.0. In \texttt{cuda\_census.py}, one block of 256 threads handles a prime. Thread $i$ takes the indices $j=i+1+256l$ up to the prescribed bound. With $a=0,b=1$ update simultaneously
\[
             (a,b)\longleftarrow(j^4a+b,j^4b)\pmod p.
\]
Then $a/b$ acquires exactly $j^{-4}$ and $b$ never vanishes. At the end compute $ab^{p-2}$ and sum the 256 outputs by binary reduction. Empty threads contribute zero.

Let $R=2^{32}$ and represent $x$ by $xR\bmod p$. To multiply representatives let $ab=HR+L$ and $m=Lr\bmod R$, where $r=-1/p\bmod R$. Starting with $r=1$, five replacements $r\gets r(2+pr)$ suffice since $1+pr$ is squared at each step. The low words of $ab$ and $mp$ cancel, producing carry one exactly if $L\ne0$. The high word of the quotient is therefore computed as
\[
 H+\lfloor mp/R\rfloor+\mathbf1_{L\ne0}.
\]
This is less than $2p$, so at most one subtraction is needed. Even a sum of two reduced words fits easily in a word at this bound. Multiplying by the ordinary integer one converts out of this representation. The recorded cumulative time was $66.87$ seconds from the start of the batched loop, including transfers and checksum work in that loop. This time refers to the recorded run on that configuration.

\hito{The independent integer computation.}
The C++ program \texttt{tree.cpp} uses GMP for exact integer arithmetic. Let $p_i$ be the primes and $a_i=\lfloor p_i/3\rfloor$, with previous endpoint zero at the start. Represent the exact rational sum on $(a_{i-1},a_i]$ by numerator and denominator, allowing unreduced fractions. Join consecutive blocks by
\[
             (x,y)\oplus(u,v)=(xv+yu,yv).
\]
A binary tree stores products of primes below a node and the needed sums for left subtrees. Descend with the prefix before that node reduced modulo its prime product. The left child inherits the prefix and the right child inherits the prefix plus the left sum, in each case reduced to the child's product. At a leaf add its block and invert the denominator modulo $p_i$. Every index in that prefix is less than $p_i$. Denominator inversion is therefore legal. This computation shares neither the modular multiplication nor the assignment of summation ranges with CUDA.

The file \texttt{residues.raw} stores the entire CPU output in little-endian unsigned 32-bit words without a header. The six SHA-256 prefix digests recorded on the GPU agree with those computed from this vector. The final digest is
\begin{center}\footnotesize\ttfamily
24c2b0cc315dc554ab7b1add72c9077be4f20a903ef4f2816f17aa9e9803ae99
\end{center}
The checks in \texttt{crosshash.py} independently reconstruct the prime order, bounds, zeros and checksums. Digests help detect discrepancies in the recorded results. Correctness of the summation rests on the algorithms above.

\hito{Determining the order of the zeros.}
At either zero write $\delta_p=\sum_{i\ge0}e_i p^i$ with $0\le e_i<p$. Both primes have $e_0=0$. Computing the harmonic side of Corollary~\ref{lf6:one} at $h=6$ by the power-sum recursion in Section~\ref{lf6:sec} gives
\[
\begin{array}{r|rrrrr}
p&e_1&e_2&e_3&e_4&e_5\\\hline
185641&155087&81383&179767&116227&175606\\
1646149&395910&504114&1290837&498714&883082
\end{array}
\]
In particular $e_1\ne0$ at both primes. The script \texttt{hits.py} computes these numbers and uses Theorem~\ref{be6:main} to recover $(\alpha,\beta)$ modulo $p$ as $(2541,28915)$ and $(261911,1552390)$ respectively. For the latter sums the running values of $\sum_{i<j}i^{-1}$ and $\sum_{i<j}i^{-2}$ are multiplied by $j^{-4}$ and $j^{-3}$ before adding the new index. This enforces strict order. The coefficient $e_1$ and both fifth-order residues also follow directly from the four scalar observations in \eqref{eg:system}, reproduced by \texttt{edge\_hit.py}. The higher four digits reported here use the period evaluation.
\end{proof}

\section{A weight variable and the two exceptional branches}\label{br:sec}

Until now the exponent four has been fixed while the height of the
tower varied. We now fix the prime and vary the exponent on a single
weight disc. Passing to a higher tower improves the precision of a
finite sum. Moving on the weight disc changes the function being
summed. To relate these operations we first construct a bounded
functional on units, then vary its integrand. The comparison with
Theorem~\ref{pe:closed} identifies its value at the central weight.
The slope there will decide whether the divisibility found by the
census comes from a simple zero. The interpolation and the root
lifting are classical. The recurrence determines which value and
normalization enter the test.

\subsection{A bounded functional on even functions}

Write $\psi$ for the odd nontrivial Dirichlet character of conductor three, $\chi=\psi(p)$, and $\omega_p$ for the Teichmüller character. Let $q=p^h$ with $h\ge1$. On even continuous functions $f:\Zp^\times\to\Zp$ put
\begin{equation}\label{br:measure}
 I_h(f)=\chi^{h-1}\left(\sum_{\substack{1\le j\le\lfloor q/3\rfloor\\p\nmid j}}f(j)
              -\frac13\sum_{\substack{1\le j<q\\p\nmid j}}f(j)\right).
\end{equation}
\begin{lemma}\label{br:coherent}
The limit $I(f)$ exists and has operator norm at most one. If the reduction of $f$ modulo $p^d$ factors through the unit classes modulo $p^h$, then $I(f)\equiv I_h(f)\bmod p^d$.
\end{lemma}
\begin{proof}
First let $f$ be constant on those classes and write $S,U$ for the partial and full sums at $q$. Under $q\mapsto pq$ the full sum becomes $pU$. If $p=3a+1$, the new partial sum is $aU+S$. If $p=3a+2$ it is $(a+1)U-S$, by evenness and complementation of the last block. Subtracting $pU/3$ gives $\chi(S-U/3)$ in either case. The outside sign cancels this factor. The same computation works modulo $p^d$ for the indicated reductions. The coefficients are integral. Uniform continuity on the compact domain now gives the limit and the asserted norm.
\end{proof}

For any even integer $b\ge2$ define
\[
 u(j)=\frac{\log(j^{p-1})}{\log(1+p)}\in\Zp,\qquad
 \mathcal F_b(T)=\sum_{n\ge0}I\left(j^{-b}\binom{u(j)}{n}\right)T^n
 \in\Zp[[T]] .
\]
The functions being integrated are even and integer-valued, by continuity from ordinary nonnegative integers in the binomial variable. For $z\in\Zp$ the uniform binomial expansion gives
\[
 F_b(z)=\mathcal F_b((1+p)^z-1)
       =I\left(j^{-b}(j^{p-1})^z\right).
\]
In particular $F_4(0)=3\delta_p$. Indeed the full sum in \eqref{br:measure} tends to zero by Lemma~\ref{lf6:small}. For $p=5$ the compensation $1/3$ differs from $27$ in \eqref{pe:finite} by a multiple of five, exactly enough because the full sum has valuation $h-1$.

\subsection{Classical interpolation and a normalized Bernoulli test}

We use $B_n(x)$ for Bernoulli polynomials with $B_1(x)=x-1/2$. For odd positive $k$ define
\[
 B_{k,\psi}=3^{k-1}\big(B_k(1/3)-B_k(2/3)\big)=2\cdot3^{k-1}B_k(1/3).
\]
The $p$-adic $L$-function convention is the one with the Euler factor at $p$ removed at interpolation points. Thus on a branch with $k\equiv 1-b\bmod p-1$ the interpolation values are
\[
 L_p(1-k,\psi\omega_p^{1-b})=-(1-\chi p^{k-1})B_{k,\psi}/k.
\]
After untwisting we take the primitive character $\psi$ before removal of the Euler factor. See Zhao \cite[Section 1]{Zhao}. The next proof also constructs this continuous interpolation directly.

\begin{theorem}\label{br:KL}
Let $k(z)=1-b+(p-1)z$. For all $z\in\Zp$,
\[
 F_b(z)=\frac{\chi}{2}3^b(3^{p-1})^{-z}
                 L_p\big(b-(p-1)z,\psi\omega_p^{1-b}\big).
\]
In particular
\begin{equation}\label{br:delta}
 {\displaystyle\delta_p=\frac{27\chi}{2}\,
                  L_p(4,\psi\omega_p^{-3}).}
\end{equation}
For $p\ge7$ and $d\ge1$, set $k_d=(p-1)p^{d-1}-3$. Then
\begin{equation}\label{br:bern}
 \delta_p\equiv-\frac{27\chi}{2}\,\frac{B_{k_d,\psi}}{k_d}
                  \pmod{p^d}.
\end{equation}
All quotients here are taken in the $p$-adic field before reduction.
\end{theorem}
\begin{proof}
First take integer $z$ with $k=k(z)>0$, necessarily odd. For $k>1$ put
$P_h=\sum_{1\le j\le\lfloor q/3\rfloor}j^{k-1}$, without removal of multiples. Faulhaber's identity gives
\[
 P_h=\frac{B_k(q/3+1-\{q/3\})-B_k(1)}k
     =-\chi^h B_k(1/3)/k+o(1)
\]
in $\Q_p$. Indeed the fractional part is either $1/3$ or $2/3$, $B_k(1)=0$, and $q\to0$ in $\Q_p$. The full sums without the unit restriction tend to zero by the same polynomial identity. Removing multiples of $p$ subtracts $p^{k-1}P_{h-1}$ from $P_h$. With the outside sign the result is
\[
       F_b(z)=-\chi(1-\chi p^{k-1})\, B_k(1/3)/k.
\]
At $k=1$ the exact count gives $\chi^{h-1}(\{q/(3p)\}-\{q/3\})=(\chi-1)/6$ for $h\ge2$, the same formula. Substitution of $B_{k,\psi}$ proves the claimed expression at a dense set of $z$. The branch is even and nontrivial because of its conductor-three part. The multiplier $3^b(3^{p-1})^{-z}$ is analytic and invertible. Continuity proves the formula everywhere.

At $b=4$ and $z=0$ divide by three. For the congruence put $z=p^{d-1}$. Then $(1+p)^z-1$ is divisible by $p^d$, so $F_4(z)\equiv F_4(0)\bmod p^d$. Also $k_d-1\ge d$ and $3^{1-k_d}\equiv81\bmod p^d$. The quotient $B_{k_d,\psi}/k_d$ is integral by the positive-weight evaluation and invertibility of its other factors. This proves \eqref{br:bern}.
\end{proof}

\subsection{The first derivative requires two digits of the argument}

Write $\mathcal F_4(T)=\sum_{i\ge0}c_iT^i$. We have
\[
 c_0=3\delta_p,\qquad
 c_1\equiv F'_4(0)/p\equiv \big(F_4(1)-F_4(0)\big)/p\bmod p.
\]
The logarithm has $\log(1+p)/p\equiv1\bmod p$, and $T=p$ exactly at $z=1$. At $p\ge7$ the two full sums at level two vanish modulo $p^2$ by multiplication by a unit with fourth power distinct from one modulo $p$. For $Q_p(a)=(a^{p-1}-1)/p$ one therefore obtains
\begin{align}
 c_1&\equiv\chi\sum_{\substack{1\le j\le\lfloor p^2/3\rfloor\\p\nmid j}}
                          j^{-4} Q_p(j)\pmod p\notag\\
 &\equiv\chi\sum_{a=1}^{p-1}a^{-4}
 \left(m_aQ_p(a)-\binom{m_a}2 a^{-1}\right)\pmod p,
 \qquad
 m_a=\#\{t\ge0:a+pt\le\lfloor p^2/3\rfloor\}.\label{br:slope}
\end{align}
Indeed $Q_p(a+pt)\equiv Q_p(a)-t/a\bmod p$. Truncating the first sum at $p/3$ would lose this dependence on the second digit. The second line requires only $O(p)$ modular powers. For the two split primes considered below $m_a=(p-1)/3+\mathbf1_{a\le(p-1)/3}$.

\subsection{One residue class at each higher precision}

For a nonzero integral series $G(T)=\sum g_iT^i$ define $\mu=\min_i v_p(g_i)$ and $\lambda=\min\{i:v_p(g_i)=\mu\}$. In this subsection these are analytic Iwasawa invariants in the indicated power series coordinate. The symbol $\lambda$ here is unrelated to the exponent of a scalar supercongruence.

\begin{theorem}[Exact valuations on the weight branch]\label{br:zeros}
At every prime $5\le p\le20\,000\,000$ the series $\mathcal F_4$ has $\mu=0$. For $p$ other than the two primes in Proposition~\ref{scan:main}, it has $\lambda=0$ and $F_4(z)$ is a unit at every $z\in\Zp$. At those two primes it has $\lambda=1$ and there exists a unique $z_p\in\Zp$ satisfying $F_4(z_p)=0$. The zero is simple and
\begin{equation}\label{br:law}
       v_p(F_4(z))=1+v_p(z-z_p)\qquad(z\in\Zp).
\end{equation}
Here are the digits $z_p=\sum_{i\ge0}a_i p^i$ and the residues of the linear coefficients.
\[
\begin{array}{r|r|rrrrr}
 p&c_1\bmod p&a_0&a_1&a_2&a_3&a_4\\\hline
 185641 &31289&164528&55322&97182&14263&12169\\
 1646149&749915&519549&208911&1437596&683261&1380006
\end{array}
\]
The same invariants hold for the corresponding branch of $L_p(s,\psi\omega_p^{-3})$ in the coordinate $(1+p)^s-1$. Its zero in the two exceptional cases is $s_p=4-(p-1)z_p$.

For all positive integers $z$ with $k=(p-1)z-3>1$ the valuation of $B_{k,\psi}/k$ is equal to the valuation of $F_4(z)$. Thus at each exceptional prime and each $d\ge1$, the weights with $v_p(B_{k,\psi}/k)\ge d$ correspond to exactly one class $z\equiv z_p\bmod p^{d-1}$. This statement runs through infinitely many weights at each fixed prime.
\end{theorem}
\begin{proof}
The constant term is a unit off the two primes, so reduction at $T\in p\Zp$ settles these cases. At the two exceptions \eqref{br:slope} gives the displayed units by direct summation. The constant term is in $p\Zp$ by Proposition~\ref{scan:main}. For $T,U\in p\Zp$,
\[
 \mathcal F_4(T)-\mathcal F_4(U)
  =(T-U)\left(c_1+\sum_{i\ge2}c_i\sum_{j=0}^{i-1}T^jU^{i-1-j}\right).
\]
The parenthesis is a unit. Hensel lifting from $T=0\bmod p$ gives a root in $p\Zp$, unique by this identity. The map $z\mapsto(1+p)^z-1$ is a bijection onto $p\Zp$ by logarithm and exponential. Differences have valuation $1+v_p(z-z')$ by the same series. This proves \eqref{br:law}, and the derivative has order one at the root. Since $v_p(F_4(0))=1$, both $z_p$ are units.

To pass to $S=(1+p)^s-1$ substitute
\[
       T=(1+p)^{4/(p-1)}(1+S)^{-1/(p-1)}-1 .
\]
This is an invertible substitution in the $(p,S)$-adic topology with zero constant modulo $p$ and unit linear term. The multiplier $(3^{p-1})^{-z}$ is itself $(1+T)^{-\log(3^{p-1})/\log(1+p)}$, an integral power series unit. Thus after substitution and division by the multiplier the order of reduction modulo $p$ is unchanged. The interpolation formula identifies the resulting analytic function. For positive $k>1$ all factors other than $B_{k,\psi}/k$ in the integer-weight formula are units. This proves the last assertion.
\end{proof}

\hito{Reproducing five root digits.}
Use $h=6$ and evaluate $F_4(t)$ for $t=0,\ldots,5$ by \eqref{br:measure} at level $h$. The integrands depend only on the unit residue modulo $p^h$ at that precision. The full sums vanish at the two primes as before. In a residue class $j=a+pm$ use
\[
 j^e\equiv a^e\sum_{l=0}^{h-1}\binom el (p/a)^l m^l\pmod{p^h},
 \qquad e=(p-1)t-4 .
\]
This includes the negative exponent. Use the power sums of Section~\ref{lf6:sec} for each of the two possible lengths. Let $D_i=\Delta^i F_4(0)$. The formula
\[
 D_i= I\big(j^{-4}(j^{p-1}-1)^i\big)\in p^i\Zp,\qquad
 F_4(x)\equiv\sum_{i=0}^{5}\binom xi D_i\pmod{p^6}
\]
follows by uniform convergence of the binomial expansion. Starting with $x=0$ and $l=1$, when $F_4(x)\equiv0\bmod p^l$ update
\[
 x\longleftarrow x+p^{l-1}\left(-\frac{F_4(x)}{p^l}\,c_1^{-1}\bmod p\right).
\]
Indeed the change in $T$ is the new digit times $p^l$ modulo $p^{l+1}$. Five updates give the table. The script \texttt{branches.py} compares the finite-difference slope with \eqref{br:slope}, checks the constant term to six digits and verifies neighboring lifts. The script \texttt{measure.py} separately tests the character and Euler factor by rational Bernoulli polynomials on 93 choices of prime, initial exponent and integer argument, including $k=1$.

\hito{What is varying.}
The argument $z$ changes a power in the harmonic period. It does not change the digital seed or the height in the recurrence. The equality with the fourth transfer coefficient is at $z=0$. We have no identification of the other weights of this branch with the other Taylor coefficients $R_m$.

\subsection{A finite test beyond the simple-root case}

The construction also yields a test for any prescribed initial segment of the Iwasawa series at any prime. No assumption on the simplicity of the zero is needed.

\begin{proposition}\label{br:all}
For $n\ge1$, $d\ge1$, put $r=d+\lfloor\log_p n\rfloor$. For any even $b\ge2$,
\[
 [T^n]\mathcal F_b\equiv I_{r+1}\left(j^{-b}
                       \binom{u(j)}{n}\right)\pmod{p^d}.
\]
One can use an ordinary integer representative of $u(j)$ modulo $p^r$ inside the binomial coefficient. For $n=0$ level $d$ suffices. If the first unit coefficient occurs at $n$, this finite test through $n$ at $d=1$ proves $\mu=0,\lambda=n$. It does not require constructing a Bernoulli polynomial of high degree.
\end{proposition}
\begin{proof}
If $j'\equiv j\bmod p^{r+1}$, logarithms give $u(j')-u(j)\in p^r\Zp$ because $v_p(\log(1+p))=1$. For $w\in p^r\Zp$ and $1\le i\le n$,
\[
 \binom wi=\frac wi\binom{w-1}{i-1}\in p^{r-v_p(i)}\Zp\subset p^d\Zp.
\]
Vandermonde's identity, extended by continuity, proves that $\binom{u+w}n\equiv\binom un\bmod p^d$. The factor $j^{-b}$ also has the required precision. Apply Lemma~\ref{br:coherent}. The constant case is immediate.
\end{proof}

\begin{example}[Two explicit higher divisibilities]
Taking $z=a_0$ in Theorem~\ref{br:zeros} gives $v_p(z-z_p)=1$ since both $a_1$ are nonzero. The corresponding positive Bernoulli indices $k$ are prime to their respective $p$, with residues $21110$ and $1126597$. Thus
\[
 v_{185641}(B_{30542977917,\psi})=2,\qquad
 v_{1646149}(B_{855254547249,\psi})=2.
\]
At either prime the natural density among positive integers $z$ of weights with valuation of $B_{k,\psi}/k$ exactly $d\ge1$ is $(p-1)/p^d$. Indeed one subtracts the unique class modulo $p^d$ from the unique class modulo $p^{d-1}$. This is a density in the weight variable at a fixed prime.
\end{example}

\section{Other conductors and several roots on a weight disc}\label{ex:sec}

The factor $1/3$ in \eqref{br:measure} subtracts the mean length of an interval. The same subtraction works for every rational endpoint whose denominator is prime to $p$. We give a uniform construction to separate three issues. They are the conductor of the character, the first unit coefficient of the integral series and the number of zeros visible to integral weights. Only the conductor-three specialization at $b=4$ has been identified here with the fourth coefficient of the recurrence.

\subsection{An integral functional at a prime-to-\texorpdfstring{$p$}{p} conductor}

Let $\psi$ be a primitive nontrivial Dirichlet character of conductor $M$ prime to $p$, with values in the integers $\mathcal O$ of a finite extension of $\mathbb Q_p$. For $q=p^h$, $1\le a<M$, let a star denote omission of multiples of $p$. Put
\begin{align*}
 S_{h,a}(f)&=\sum_{1\le j<aq/M}^{*} f(j)
                 -\frac aM\sum_{1\le j<q}^{*}f(j),\\
 I^\psi_h(f)&=\psi(p)^h\sum_{a=1}^{M-1}\psi(a)S_{h,a}(f).
\end{align*}
For $b\ge1$ choose the parity $\psi(-1)=(-1)^{1-b}$. As in Section~\ref{br:sec}, write $u(j)=\log(j^{p-1})/\log(1+p)$. Define the functions
\[
 G_b^\psi(T)=\sum_{i\ge0}c_iT^i,\qquad
 c_i=I^\psi\left(j^{-b}\binom{u(j)}i\right),\qquad
 F_b^\psi(z)=G_b^\psi((1+p)^z-1),
\]
where $I^\psi$ denotes the limit of the functionals. We use $B_{k,\psi}=M^{k-1}\sum_{a=1}^{M-1}\psi(a)B_k(a/M)$.

\begin{theorem}\label{ex:inter}
The limit exists on continuous $\mathcal O$-valued functions on $\mathbb Z_p^\times$ and has norm at most one. The coefficients of $G_b^\psi$ belong to $\mathcal O$. For $z\in\mathbb Z_p$,
\begin{equation}\label{ex:KL}
 F_b^\psi(z)=-\psi(-1)M^b(M^{p-1})^{-z}
                L_p\big(b-(p-1)z,\psi\omega_p^{1-b}\big).
\end{equation}
For $i\ge1$, the coefficient $c_i$ modulo $p^d\mathcal O$ is given by the defining finite functional at level $1+d+\lfloor\log_p i\rfloor$. For $c_0$ level $d$ suffices.
\end{theorem}
\begin{proof}
If $f$ factors through units modulo $q$, write $pa=lM+a'$ with $1\le a'<M$. Splitting the longer interval at $lq$ gives $S_{h+1,a}(f)=S_{h,a'}(f)$. The $l$ copies of the full sum are cancelled by the change in the subtracted term. The change of index $a\mapsto a'$ permutes the nonzero residue classes and replaces $\psi(a)$ by $\psi(p)^{-1}\psi(a')$. Thus $I_{h+1}^\psi=I_h^\psi$ on this subspace. Every finite functional has norm at most one. Approximation by locally constant functions proves convergence and the norm bound. Applying the binomial estimate of Proposition~\ref{br:all} proves the finite-level assertions also over $\mathcal O$.

Take $z$ a nonnegative integer with $k=1-b+(p-1)z\ge1$. The integrand becomes $j^{k-1}$. First allow multiples of $p$ and denote the resulting expressions by $\widetilde S_{h,a}$ and $\widetilde I_h^\psi$. With $r_a$ the least positive residue of $aq$ modulo $M$, the uncentered partial sum is
\[
 \frac{B_k(1+aq/M-r_a/M)-B_k(1)}k .
\]
The complete sum is $(B_k(q)-B_k(1))/k$. Upon summing against $\psi(a)$, the constant $B_k(1)$ in the partial sum disappears because the character is nontrivial. Replacing $aq/M$ by zero in the argument costs a term tending to zero, uniformly over the finite set of endpoints. Reflection gives $B_k(1-r_a/M)=(-1)^k B_k(r_a/M)$, and $\psi(p)^h\psi(a)=\psi(r_a)$. For $k>1$ the full sum tends to zero, so
\[
 \lim_h\widetilde I_h^\psi(j^{k-1})
   =\psi(-1)M^{1-k}B_{k,\psi}/k .
\]
Removing multiples amounts to subtracting $\psi(p)p^{k-1}\widetilde I_{h-1}^\psi$. For $k=1$ perform this subtraction before passing to the limit. The centered full-sum contribution is proportional to
$\psi(p)^h((q-1)-(q/p-1))$, which tends to zero. The partial-sum argument is unchanged. Thus in every case
\[
 F_b^\psi(z)=\psi(-1)(1-\psi(p)p^{k-1})M^{1-k}B_{k,\psi}/k.
\]
This is \eqref{ex:KL} in the convention of Theorem~\ref{br:KL}. These integers $z$ are dense in $\mathbb Z_p$. The binomial series converges uniformly on substituting $(1+p)^z-1$, giving the identity by continuity.
\end{proof}

For $M=3$ and the nontrivial character we have $G_b^\psi=2\chi\mathcal F_b$ for even $b$. Indeed the two centered intervals are negatives of one another for even functions on the finite group of units, by $j\mapsto q-j$. Passage to the limit gives the same assertion on continuous even functions. The multiplier $2\chi$ comes from the character sum and the one-level difference in normalization.

\subsection{Reading the valuation from the integral weight disc}

Here suppose the $c_i$ are in $\mathbb Z_p$, for example for a quadratic character. Write $G=G_b^\psi$, $F=F_b^\psi$ and assume $G\ne0$. The next result works for every such integral power series. The distinction between the two coordinates matters even when the first unit coefficient is known.
\begin{theorem}\label{ex:roots}
Put
\[
 d=\min_{i\ge0}\{i+v_p(c_i)\},\qquad
 P(Z)=\sum_{i=0}^d\overline{p^{i-d}c_i}Z^i\in\mathbb F_p[Z].
\]
Then $p^{-d}F(Z)$ belongs to $\mathbb Z_p\langle Z\rangle$ and reduces to $P\ne0$. If all roots of $P$ in $\mathbb F_p$ are simple, each such root $a$ lifts to a unique zero $z_a\in a+p\mathbb Z_p$ and
\begin{equation}\label{ex:law}
 v_p(F(z))=d+\sum_{a\in\mathbb F_p:\,P(a)=0} v_p(z-z_a).
\end{equation}
If there are $t$ such roots, the normalized Haar measure of the set with valuation at least $d+j$ is $t/p^j$ for every $j\ge1$. The same frequency holds among positive integers ordered by size. In particular if $c_r$ is a unit and $v_p(c_i)\ge r-i$ for $i<r$, then $d=r$, $\deg P=r$ and the Iwasawa invariants of $G$ are $\mu=0$ and $\lambda=r$.
\end{theorem}
\begin{proof}
The series $V(Z)=((1+p)^Z-1)/p$ is restricted and reduces to $Z$. Indeed the coefficient of $Z$ is $\log(1+p)/p\equiv1$, while those of degree $j\ge2$ have valuation $j-1-v_p(j!)\ge1$ tending to infinity. Now
\[
 p^{-d}F(Z)=\sum_{i\ge0}p^{i-d}c_i V(Z)^i .
\]
The series converges in Gauss norm and at least one coefficient survives reduction. Distinct surviving powers of $V$ give distinct monomials. Off the roots of $P$ the normalized value is a unit. At a simple root, successively choosing the next base-$p$ digit gives a unique lift, because the derivative is a unit throughout that residue disc. For $z$ in that disc the divided difference at $z,z_a$ reduces to $P'(a)$ by expanding monomials and taking limits. This gives \eqref{ex:law}. The $t$ classes modulo $p^j$ are disjoint, proving the measures and frequencies. The last assertion follows from the coefficient conditions and the definition of the Iwasawa invariants.
\end{proof}

\begin{corollary}[Multiple roots]\label{ex:multiple}
For nonzero $G$, without a simplicity assumption, write $z_1,\ldots,z_t$ for the distinct zeros in $\mathbb Z_p$ of $F$ and $m_i$ for their multiplicities. There are integers $a_i$ such that for every sufficiently large integer $H$,
\[
 \operatorname{meas}\{z:v_p(F(z))\ge H\}
    =\sum_{i=1}^t p^{-\lceil(H-a_i)/m_i\rceil}.
\]
The generating function in $H\ge0$ of these measures is rational with denominator dividing $\prod_i(1-p^{-1}X^{m_i})$.
\end{corollary}
\begin{proof}
The normalized series is nonzero and restricted by the first part of Theorem~\ref{ex:roots}. Weierstrass preparation gives finitely many zeros. Near $z_i$ factor $F(Z)=(Z-z_i)^{m_i}H_i(Z)$ with $H_i(z_i)\ne0$. Shrink disjoint residue discs so that $v_p(H_i)$ is constant there, equal to $a_i=v_p(H_i(z_i))$. On the compact complement the valuation of $F$ is bounded. For large $H$ the event in question therefore consists of exactly the indicated smaller discs. Increasing $H$ by $m_i$ divides its $i$-th summand by $p$. Finitely many initial terms add only a polynomial. This proof does not supply a finite certificate of the exact multiplicity of a suspected repeated zero.
\end{proof}

\subsection{Two quadratic characters at weight four}

Take $b=4$ and $\psi(a)=(a/M)$ for the prime conductors below. In each row $\mu=0$ and $\lambda=2$. The two integral weight zeros and their first six digits as residues are as follows. The entries in the fourth column are $F(z)/p^2\bmod p$ at $z=0,1,2$.
\begin{center}\small
\begin{tabular}{rrcccc}
\toprule
$M$&$p$&$(c_0,c_1,c_2,c_3)\bmod p$&values&roots mod $p$&roots mod $p^6$\\
\midrule
11&5&$(0,0,3,3)$&$(4,0,2)$&$1,3$&$1,883$\\
1879&19&$(0,0,8,0)$&$(5,8,8)$&$9,13$&$4153675,11882955$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\label{ex:two}
For each row of this table and all $z\in\mathbb Z_p$, writing $\rho,\rho'$ for the two indicated lifts,
\[
 v_p(F_4^\psi(z))=2+v_p(z-\rho)+v_p(z-\rho').
\]
For $M=11$ the root represented by $1$ equals $1$ exactly. For $M=1879$ neither zero comes from an interpolation point with a vanishing Euler factor.
\end{proposition}
\begin{proof}
Here are reproducible integer calculations for the finite inputs. Precompute the suffix sums $D_t=\sum_{a=t}^{M-1}\psi(a)$, $D_M=0$, and $C=M^{-1}\sum_{a=1}^{M-1}a\psi(a)$. Interchanging the two finite sums gives the weight
\[
 w_h(j)=\psi(p)^h\big(D_{1+\lfloor Mj/p^h\rfloor}-C\big)
 \qquad(0<j<p^h,\ p\nmid j).
\]
With $Q_p(j)=(j^{p-1}-1)/p$ we have $u(j)\equiv Q_p(j)\bmod p$. Therefore the third and fourth columns of the table are computed, respectively, by
\[
 \sum_{j<p^2}^{*} w_2(j) j^{-4}\binom{Q_p(j)}i\bmod p,\qquad
 \frac{1}{p^2}\left(\sum_{j<p^3}^{*}w_3(j)j^{(p-1)z-4}\bmod p^3\right).
\]
The sums start at one. The representatives in the second calculation are divisible by $p^2$. In particular $c_0$ is divisible by $p^2$, and $c_1$ by $p$. Thus $d=2$ in Theorem~\ref{ex:roots}. Interpolation at the three consecutive points gives $3(Z-1)(Z-3)$ over $\mathbb F_5$ and $8(Z-9)(Z-13)$ over $\mathbb F_{19}$. Both have distinct roots. When $p=5$ the point $z=1$ gives $k=1$ and $\psi(5)=1$, so the Euler factor vanishes. At $p=19$, $k=1$ would require $18z=4$ at a classical integral interpolation point.

For independent verification of the first three values and computation of the final column, set $H=8$. At $z=1,\ldots,H$, with $k=(p-1)z-3$, calculate the rational numbers
\[
 -\frac{1-\psi(p)p^{k-1}}{k M^k}
 \sum_{i=0}^k\binom ki B_i M^i
             \sum_{a=1}^{M-1}\psi(a)a^{k-i}.
\]
These are the interpolation values just proved. Take each rational number in lowest terms before reduction modulo $p^H$. For every integer $j\ge0$,
\[
 \Delta^j F(z)=I^\psi\big(t^{-4}(t^{p-1})^z(t^{p-1}-1)^j\big)
        \in p^j\mathbb Z_p.
\]
Hence, first at positive integers by Newton's formula and then by continuity,
\[
 F(z)\equiv\sum_{j=0}^{H-1}\binom{z-1}j\Delta^j F(1)\pmod{p^H}.
\]
At a zero known modulo $p^l$ test the $p$ next digits in this formula modulo $p^{l+3}$. Exactly one succeeds by simplicity after division by $p^2$. This proves the last column using five successive tests, with no root estimate beyond the computed precision. The integer loops and both evaluations are in \texttt{conductors.py}.
\end{proof}

\subsection{The conductor-three branch at \texorpdfstring{$b=p-1$}{b=p-1}}

Return to the original normalization $\mathcal F_{p-1}$ of Section~\ref{br:sec}. When $p\equiv1\bmod3$, $F_{p-1}(1)=0$ by the Euler factor. The question is whether a second zero can be detected on the same disc. For the following four primes the answer is affirmative. The primes themselves occur in \cite{OEIS}. See also \cite{St} for the relation of factorial congruences with Iwasawa theory. We use these as tests of the weight calculation and make no claim of priority for the primes.
\begin{center}\small
\begin{tabular}{rrrc}
\toprule
$p$&$[T^2]\mathcal F_{p-1}\bmod p$&$p^{-2}F_{p-1}(0)\bmod p$&
digits of the second zero, lowest first\\
\midrule
13&8&6&$4,8,2,11,1,1$\\
181&180&150&$31,27,89,44,140,92$\\
2521&2107&1687&$1500,668,2508,72,1239,2407$\\
76543&29417&28359&$13586,24093,20867,44776,33568,41230$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\label{ex:second}
For each prime in the table the first unit coefficient of $\mathcal F_{p-1}$ occurs at index two and, with $\rho$ the second zero,
\[
 v_p(F_{p-1}(z))=2+v_p(z-1)+v_p(z-\rho)
 \qquad (z\in\mathbb Z_p).
\]
\end{proposition}
\begin{proof}
For $1\le a<p$ set $m_a=\lfloor p/3\rfloor+\mathbf1_{\{a\le\lfloor p/3\rfloor\}}$. In the interval $j<p^2/3$ the residue $a$ occurs at $j=a+pl$ for $0\le l<m_a$. Reduction gives
\[
 u(a+pl)\equiv Q_p(a)-l/a\pmod p,\qquad (a+pl)^{1-p}\equiv1\pmod p.
\]
The complete sum over $l=0,\ldots,p-1$ of any polynomial of degree at most two vanishes modulo $p$ for $p\ge5$. Thus for $i=1,2$ the coefficient is given modulo $p$ by
\[
 \sum_{a=1}^{p-1}\sum_{l=0}^{m_a-1}\binom{Q_p(a)-l/a}i .
\]
Use $\sum l=\binom{m_a}2$ and $\sum l^2=m_a(m_a-1)(2m_a-1)/6$. This gives zero for $i=1$ and the second column for $i=2$. Since $F_{p-1}(1)=\mathcal F_{p-1}(p)=0$, the constant term is divisible by $p^2$. The reduced quadratic has one root $1$ and the other is the third column divided by the second modulo $p$, distinct from $1$ in all four cases.

For clarity, the remaining arithmetic can be done in time linear in $p$ for fixed precision. For $q=p^H$, $H=8$, set $e=(z-1)(p-1)$ at $0\le z<H$. In the interval $1\le j\le\lfloor q/3\rfloor$ let $L_a$ count the integers in class $a$. Sum
\[
 (a+pl)^e\equiv\sum_{i=0}^{H-1}\binom ei p^i a^{e-i}l^i\pmod q
\]
over $0\le l<L_a$ and subtract one third of the same expression with length $q/p$. The binomial expansion is valid also for $z=0$. The power sums $S_i(L)=\sum_{l=0}^{L-1}l^i$ are computed over the integers from
\[
 (i+1)S_i(L)=L^{i+1}-\sum_{j=0}^{i-1}\binom{i+1}j S_j(L).
\]
This yields the third column and the other values required for Newton interpolation at $0$. The difference bound used above holds verbatim with exponent $1-p$ and $I$ in place of $I^\psi$. Lifting the second root gives the six displayed digits. The program \texttt{second.py} implements these formulas and also checks the second difference independently against the quadratic coefficient.
\end{proof}

The preceding examples change either the conductor or the weight exponent. They give no further primes satisfying $p\mid\delta_p$ in the original row.

\subsection{One arithmetic weight on several branches}

Even when there are several possible lifts at one prime, the compatibility of integral weights can be decided without a search up to a common period. The characterization below includes different initial exponents. The local variables have the sign of \eqref{ex:KL}.

\begin{theorem}\label{ex:joint}
Let $S$ be a nonempty finite set of distinct primes $p\ge5$. For each $p$ fix an exponent $b_p$ and a function $F_p$ satisfying \eqref{ex:law} with base order $d_p$ and lifted roots $\mathcal R_p$ distinct modulo $p$. Require a common integer $s$ on the branches
\[
 s\equiv b_p\bmod (p-1),\qquad
 v_p\left(F_p\left(\frac{b_p-s}{p-1}\right)\right)\ge d_p+j_p,
 \quad j_p\ge1.
\]
First, the exponents must agree pairwise modulo $\gcd(p-1,p'-1)$. If so, choose any solution $s_0$ of the branch congruences, put $M=\operatorname{lcm}_{p\in S}(p-1)$ and write
\[
 a_p=(b_p-s_0)/(p-1),\quad c_p=M/(p-1),\quad t_p=v_p(c_p).
\]
For each $p$ keep precisely the roots $\rho\in\mathcal R_p$ satisfying
\[
             \rho\equiv a_p\pmod{p^{\min(j_p,t_p)}} .
\]
If the numbers retained are $r_p$, the admissible weights form exactly $\prod_p r_p$ distinct classes modulo
\[
                M\prod_{p\in S}p^{\max(0,j_p-t_p)}.
\]
Arbitrarily large simultaneous orders are possible if and only if the branch congruences are compatible and every prime admits a root congruent to $a_p$ modulo $p^{t_p}$.
\end{theorem}
\begin{proof}
The first assertion is the generalized Chinese remainder theorem. To see sufficiency choose, for each prime power exactly dividing $M$, an exponent whose modulus contains that power. The pairwise hypothesis makes this choice consistent, and the chosen prime powers are coprime. Write all resulting weights as $s=s_0+My$. Since two distinct roots at a prime have unit difference, the local condition is precisely $c_py\equiv a_p-\rho\bmod p^{j_p}$ for some root. Divisibility by the common prime power in this congruence is exactly the retention test. If $j_p\le t_p$, there is at most one retained root and it imposes no further constraint on $y$. Otherwise dividing by $p^{t_p}$ leaves a unit multiplier, hence one class modulo $p^{j_p-t_p}$ for each retained root. These classes are distinct because a common solution would make the roots equal modulo $p$. Combine the conditions on $y$ by the ordinary Chinese remainder theorem and return to $s$. Each nonempty class has arbitrarily large positive representatives. Taking all $j_p$ larger than $t_p$ gives the last assertion.
\end{proof}

\begin{example}\label{ex:weightnumber}
For the two primes of Theorem~\ref{br:zeros} take $b_p=4$, $s_0=4$. The least common multiple is $3637987080$ and the multipliers are $19597$ and $2210$. Both are local units. Consequently every pair of prescribed lower bounds on the orders can be attained on this common weight branch. For orders at least two at both primes the least representative $s\ge4$ and the period are
\[
       889312060705680895924,\qquad
       1111742463541457103720 .
\]
Indeed solving $-c_p y\equiv z_p\bmod p$ gives $y=244451681974$ in the least nonnegative class. The distinguished weight four itself retains order one at both primes.

Adjoin the character of conductor $1879$ at $19$, requiring order at least three there. Now $M=10913961240$ and the multipliers reduce respectively to $58791,6630,7$. The residues $9$ and $13$ give the two weights
\[
 19788933940910451659164,\qquad 49805980456529793459604
\]
modulo $63369320421863054912040$. Adding the conductor-eleven character at five with order at least three is impossible. Its multiplier is divisible by five while neither $1$ nor $3$ is zero modulo five. The calculations use only the first digits of the lifted roots, with the sign of $z$ fixed above. The program \texttt{joint\_weights.py} recomputes the progressions. These statements vary arithmetic weights of the $L$-functions and imply no simultaneous increase in the fixed fourth Taylor coefficient.
\end{example}
\section{Limits of the computations}
For the two primes in Theorem C, an extra factor of $p$ belongs to
the quartic coefficient itself. Whether that gain is visible in a
given tower still depends on the adjacent term and on the competing
quintic contribution. The position of the weight zero measures the first effect.
The endpoint calculation describes the second.

The quintic calculation here gives congruences. For instance,
$9\alpha+2\mathfrak l_{p,5}\equiv0\bmod p$ for $p\ge7$ leaves all
higher digits undetermined. A separate argument in \cite{VIII},
Theorem A, obtains the equality in $\mathbb Q_p$ from the two
normalized local solutions and gives a different formula for $\beta$.
No part of the census or the weight argument above uses that equality.
At five the finite calculation uses the scaled coefficients.
Extending the finite word calculation past the range of degrees
below $p-1$ requires new error estimates.

There are also three independent questions in the prime variable. Can the original exponent-four branch at conductor three have a nonunit constant at $p\equiv2\bmod3$? Can the constant have valuation at least two? Can a nonunit constant occur together with a nonunit linear coefficient? The examples in Section~\ref{ex:sec} answer related questions for different branches. They leave these three questions and the infinitude of exceptional primes for the given recurrence unresolved.
\section*{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{Which calculations can be repeated.}
In \nolinkurl{software/I_III/Verification/} the command
\texttt{python verify.py --only endpoint fifth branches measure}
recomputes the finite sums and compares the output line by line.
The endpoint calculation compares a recurrence frame with a direct
sum for both signs of the critical point. The quintic calculation
uses both a shifted step and four scalars. The remaining two files
recover the initial digits of the weight zero and test the character,
Euler factor and weight coordinate. The inputs and reference outputs
are paired by basename in \nolinkurl{tests/}.

\paragraph{The finite search.}
The file \nolinkurl{residues.raw} in that same directory contains
$1\,270\,604$ little-endian unsigned $32$-bit entries, ordered by
primes from seven through twenty million. The separate CUDA source
\nolinkurl{revision/height_checks/censusR4.cu} and its log allow
a bytewise comparison by digest. This is a fixed prime interval.
The calculation does not give a distribution law or prove the
Coleman comparison.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. This manuscript is available for review.
Independent human verification remains outstanding.

\clearpage
\section*{Guide to the results}
The period identity needs two computations of the same coefficient. Its reduction selects candidate primes, while the derivative decides what happens near the selected weight.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{ct:main}, \ref{cta:main}, \ref{pe:closed}, \ref{br:KL}\\[3pt]
Theorem B & \ref{fi:law}, \ref{fi:inverse}, \ref{fi:sharp}, \ref{be6:main}, \ref{be6:all}\\[3pt]
Theorem C & \ref{scan:main}, \ref{ht:main}, \ref{br:zeros}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Exact triangular projection & \ref{tr:main}, \ref{tr:binom}, \ref{z3:red}, \ref{z3:frame}, \ref{z3:precision}\\[3pt]
The cubic coefficient & \ref{ct:main}, \ref{ct:mom}, \ref{ct:edge}, \ref{ct:depleted}\\[3pt]
First contribution of the preceding entry & \ref{cta:main}, \ref{cta:mom}, \ref{cta:value}, \ref{cta:square}, \ref{cta:leading}\\[3pt]
Shifted products and the inverse calculation & \ref{fi:block}, \ref{fi:law}, \ref{fi:inverse}, \ref{fi:Y}, \ref{fi:top}, \ref{fi:ind}, \ref{fi:sharp}\\[3pt]
Propagation of exceptional digits & \ref{eg:hits}, \ref{ht:main}, \ref{ht:mix}, \ref{ht:uniformhits}, \ref{ht:fast}\\[3pt]
A fourth-order period & \ref{pe:main}, \ref{pe:distance}, \ref{pe:fourth}, \ref{pe:rational}, \ref{pe:closed}\\[3pt]
The prime five and lifted comparisons & \ref{lf6:small}, \ref{lf6:coleman}, \ref{lf6:one}, \ref{lf6:checks}\\[3pt]
Uniform formulas in the weight & \ref{be6:main}, \ref{be6:critical}, \ref{be6:all}\\[3pt]
Prime census and the completed branch & \ref{scan:main}, \ref{br:coherent}, \ref{br:KL}, \ref{br:zeros}, \ref{br:all}\\[3pt]
Other conductors and root multiplicities & \ref{ex:inter}, \ref{ex:roots}, \ref{ex:multiple}, \ref{ex:two}, \ref{ex:second}, \ref{ex:joint}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}